%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{e76de73049421a74b1d4ce433d52a6317c7b29cf469ef7943b2c182b59bf1729}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\cf}[1]{\mathrel{\sim_{#1}}}
\newcommand{\sep}[1]{\mathrel{\perp_{#1}}}
\newcommand{\Ed}[1]{E_{#1}}
\newcommand{\sprod}{\mathbin{\boxtimes}}
\newcommand{\rcl}{\mathrm{cl}}
\newcommand{\rI}{\mathrm{I}}
\newcommand{\rqu}{\mathrm{q}}
\newcommand{\rqc}{\mathrm{qc}}
\newcommand{\rME}{\mathrm{ME}}
\newcommand{\ras}{*}
\newcommand{\coh}[1]{\le_{#1}}
\newcommand{\Rel}[1]{R_{#1}}
\newcommand{\ncoh}[1]{\not\le_{#1}}
\newcommand{\MEd}[1]{\le_{\mathrm{ME}}^{#1}}
\newcommand{\al}[1]{\alpha_{#1}}
\newcommand{\Th}[1]{\Theta_{#1}}
\newcommand{\fK}[1]{f_{#1}}
\newcommand{\xif}{\bar\xi_{f}}
\newcommand{\ptr}{p_{\mathrm{tr}}}
\newcommand{\Spec}[1]{X_{#1}}
\newcommand{\Dom}[3]{V_{#1}(#2,#3)}
\newcommand{\crel}[3]{c(#1,#2,#3)}
\newcommand{\Dg}[4]{D_{#1}(#2,#3,#4)}
\newcommand{\bE}[1]{b_{#1}}
\newcommand{\Rs}[2]{\mathcal R_{#1}(#2)}
\newcommand{\Ur}[1]{\mathcal U(#1)}
\newcommand{\AG}[1]{A_{#1}}
\newcommand{\Ffour}[2]{F_4(#1,#2)}
\newcommand{\Mat}[2]{M_{#1}(#2)}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\dgn}{\rightsquigarrow}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\title{Entanglement-Assisted Shannon Capacity Can Exceed the Complex Haemers Bound}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Entanglement-assisted capacity beyond the complex Haemers bound}

\hypersetup{
  pdftitle={Entanglement-Assisted Shannon Capacity Can Exceed the Complex Haemers Bound},
  pdfauthor={Yifeng Li},
  pdfsubject={We construct a finite graph whose one-use zero-error message count with a maximally entangled state and general encoding measurements exceeds its complex minrank. Consequently its entanglement-assisted Shannon capacity exceeds its commuting quantum Shannon capacity, disproving Conjecture 26 of Li and Zuiddam. The complex fractional Haemers number belongs to the quantum asymptotic spectrum of graphs and fails to belong to the entanglement-assisted spectrum. On a separate graph with 23028 vertices, 7487 messages are transmitted with zero error in one use by maximal entanglement in dimension six with one nonprojective encoding measurement, whereas the quantum and commuting quantum independence numbers are 7486. For every nonempty graph, the rate of unrestricted fitting pencil degenerations equals the least faithful Sylvester matrix rank of a unit-diagonal fitting matrix over a von Neumann regular complex algebra, and for every nonempty set of allowed exponents the rooted rates on strong powers converge to the relative Shannon capacity with the complex minrank as price. The results are formalised in Lean 4.},
  pdfkeywords={zero-error capacity, Shannon capacity of graphs, entanglement-assisted communication, Haemers bound, asymptotic spectrum of graphs, Sylvester rank functions, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We construct a finite graph whose one-use zero-error message count with a maximally entangled
state and general encoding measurements exceeds its complex minrank. Consequently its
entanglement-assisted Shannon capacity exceeds its commuting quantum Shannon capacity, disproving
Conjecture~26 of Li and Zuiddam. The complex fractional Haemers number belongs to the quantum
asymptotic spectrum of graphs and fails to belong to the entanglement-assisted spectrum. On a
separate graph with $23028$ vertices, $7487$ messages are transmitted with zero error in one use by
maximal entanglement in dimension six with one nonprojective encoding measurement, whereas the
quantum and commuting quantum independence numbers are $7486$. For every nonempty graph, the rate of
unrestricted fitting pencil degenerations equals the least faithful Sylvester matrix rank of a
unit-diagonal fitting matrix over a von Neumann regular complex algebra, and for every nonempty set
of allowed exponents the rooted rates on strong powers converge to the relative Shannon capacity
with the complex minrank as price. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Codes, graph spectra and fitting matrices}\label{sec:defs}

\input{sections/defs}

\section{The Haemers bound with one exceptional row}\label{sec:bounds}

\input{sections/bounds}

\section{From a polynomial degeneration to a code}\label{sec:transfer}

\input{sections/transfer}

\section{Why the fitting rate is attained as a rank}\label{sec:rank}

\input{sections/rank}

\section{The graph construction}\label{sec:graphs}

\input{sections/graphs}

\section{The obstruction in five coordinates}\label{sec:incidence}

\input{sections/incidence}

\section{Six-dimensional measurements satisfying the tests}\label{sec:rows}

\input{sections/rows}

\section{Proofs of the main theorems and the one-use optimum}\label{sec:packing}

\input{sections/packing}

\section{Relative capacity below a spectral point}\label{sec:relative}

\input{sections/relative}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item What is the least order of a graph $G$ with $h(G)<\al{\rME}(G)$? What is the least $d$ such
that some graph $G$ has a measurement family from $\Ed m$ to $G$ in dimension $d$ with $m>h(G)$?
\item Is there a graph $G$ with $\Th{\rME}(G)<\Th{\ras}(G)$?
\item Is $b(G)=c(G)$ for every graph $G$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{The separating functional}\label{app:separation}

\input{sections/separation}

\section{Measurement rows and counts}\label{app:tables}

\input{sections/tables}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, with the files that
contain them. They are declarations of batch \texttt{B0189} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, the commit of the tag \texttt{B0189}, and, in the rows that name a file
\texttt{P0068/\dots}, declarations of the Lake project \texttt{papers/P0068/lean} of
\cite{li2026math}. For \cref{thm:regular-minimum} they include the algebra component of
\texttt{R0453}, the declaration \path{Criteria.AlgebraRankRegular} of the library \texttt{B0177}
shipped with batch \texttt{B0189}, and its proof \path{algebraRankRegular}. A path such as
\texttt{B0189/Statements/Main.lean} denotes the file
\path{batches/B0189/B0189/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}. A path such as
\texttt{B0177/Criteria.lean} denotes the file \path{batches/B0189/B0177/Criteria.lean} of
\cite{clarelab2026math} at the same commit; the batch \texttt{B0189} contains, in its directory
\texttt{batches/B0189/B0177}, unchanged copies of those files of batch \texttt{B0177} on which its
proofs depend, and the copies are not listed separately where they are imported only indirectly. A
path such as \texttt{P0068/Theorems.lean} denotes the file
\path{papers/P0068/lean/P0068/Theorems.lean} of \cite{li2026math}. A printed name is the full name
of the declaration with an initial segment of a namespace declared in its file removed: for
instance \path{CapacityGap} in \texttt{B0189/Statements/Main.lean} is
\path{B0189.Statements.CapacityGap}, \path{Incidence.MeasurementRow.ProjectionFamily.configuration}
in \path{B0189/Incidence/FiniteConfiguration.lean} is
\path{B0189.Incidence.MeasurementRow.ProjectionFamily.configuration},
\path{Criteria.AlgebraRankRegular} in \texttt{B0177/Criteria.lean} is
\path{B0177.Criteria.AlgebraRankRegular}, and the names in the files \texttt{P0068/\dots} lie in the
namespace \texttt{P0068}. The Lake project \texttt{papers/P0068/lean} requires Mathlib and batch
\texttt{B0189}; a declaration marked private is written with the file that contains it.

\input{leanmap}

\end{document}

%% file: sections/intro.tex

A channel whose inputs are the vertices of a graph $G$, two inputs being confusable when they are
equal or adjacent, sends $m$ messages with zero error in one use exactly when $G$ has $m$ pairwise
separated vertices, and the Shannon capacity is $\Theta(G)=\sup_{k\ge1}\al{}(G^k)^{1/k}$, where
powers are strong powers. Li and Zuiddam treat the quantum and the entanglement-assisted versions
through preorders on graphs given by homomorphisms of complements: $G\coh\rqu H$ by projective
measurements on a maximally entangled state, and $G\coh\ras H$ by positive semidefinite rows with a
common positive semidefinite sum, which they note may be taken positive definite
\cite[Definitions~5 and~7, Remarks~6 and~8, \S\S2.5.1--2.5.2, pp.~11--12]{LiZuiddam2018}. Mghirbi
and Douglas \cite[Lemma~B.2, p.~32]{MghirbiDouglas2026} state the relation with a state and note
that a nonzero sum is implicit in the definition, since the zero sum would relate every pair of
graphs. \Cref{def:models} takes the common sum positive definite. Li and Zuiddam prove
$\Th\rqu(G)=\min_{\phi\in\Spec\rqu}\phi(G)$ for the quantum asymptotic spectrum
\cite[Theorem~21, p.~17]{LiZuiddam2018}, the quantum version of Zuiddam's theorem
$\Theta(G)=\min_{\phi\in\Spec\rcl}\phi(G)$ \cite[Theorem~1.1(ii), p.~2]{Zuiddam2018}, show that
the complex fractional Haemers number $f$ lies in $\Spec\rqu$ \cite[Theorem~22, p.~18]{LiZuiddam2018},
and print \cite[p.~20]{LiZuiddam2018}
\begin{center}
Conjecture~26. $\Th\rqu(G)=\Th\ras(G)$ for all graphs $G$.
\end{center}
Gao, Gribling and Li add the commuting quantum model $\rqc$ of projections in a C*-algebra with a
tracial state, prove $\Th\rqc=\min\Spec\rqc$ \cite[Theorem~3.5, p.~13]{GGL} and place the tracial
Haemers bound, which is at most $f$ \cite[before Proposition~4.6, p.~17]{GGL}, in $\Spec\rqc$
\cite[Corollary~4.24, p.~27]{GGL}. The models of this paper are those of \cref{def:models}, $\Th R$
is the capacity of \cref{def:counts} for the relation $R$, and the complex minrank $h$, the
fractional Haemers number $\fK K$ over a field $K$ and $\xif$ are those of \cref{def:fits}.

\subsection{Main results}

\begin{theorem}\label{thm:gap}
\begin{enumerate}[label=(\alph*)]
\item There are a graph $Z$ with $\card Z>0$ and integers $k>0$ and $s\in\N$ with
$\Ed s\MEd{6^k}Z$ such that
\begin{equation}\label{eq:gap-chain}
\Th\rqu(Z)\le\Th\rqc(Z)\le f(Z)\le h(Z)<s\le\Th\rME(Z)\le\Th\ras(Z),\qquad s\le\al\rME(Z),
\end{equation}
and for every $B\in\R$ some $\ell>0$ has $B<\al\rME(Z^\ell)/h(Z^\ell)$ and
$B<\Th\ras(Z^\ell)/\Th\rqc(Z^\ell)$.
\item For every graph $Z$ with $\card Z>0$ and all $s,d\in\N$ with $\Ed s\MEd dZ$, and for every
$\ell\in\N$,
\begin{equation}\label{eq:gap-powers}
\Bigl(\frac{s}{h(Z)}\Bigr)^\ell\le\frac{\al\rME(Z^\ell)}{h(Z^\ell)},\qquad
\Bigl(\frac{s}{h(Z)}\Bigr)^\ell\le\frac{\Th\ras(Z^\ell)}{\Th\rqc(Z^\ell)}.
\end{equation}
\end{enumerate}
\end{theorem}

Part (a) is proved in \cref{sec:packing}; part (b) is \cref{cor:code-powers}(c). At $\ell=0$ the
inequalities~\eqref{eq:gap-powers} state only that both quotients at $Z^0=\Ed1$ are at least $1$.
In particular some graph $Z$ with $\card Z>0$ has $\Th\rqu(Z)<\Th\ras(Z)$ and
$\Th\rqc(Z)<\al\rME(Z)$, so the formula of Conjecture~26 is false.
The counterexample uses maximal entanglement throughout: the code of (a) has a maximally entangled
state of dimension $6^k$ and general encoding measurements. The explicit orders below concern the
comparison pair and the separate one-use example.

The second theorem places $f$ outside the assisted spectrum. Cubitt, Mančinska, Roberson,
Severini, Stahlke and Winter \cite[\S V, p.~9]{Cubitt2014}, and Li and Zuiddam after Remark~8
\cite[p.~12]{LiZuiddam2018}, ask whether $G\coh\ras H$ implies $G\coh\rqu H$; Li and Zuiddam ask on
p.~20 whether the real fractional Haemers number lies in the assisted spectrum, after recording
$\Theta\le\fK F$ \cite[after~(12), p.~8]{LiZuiddam2018}, $f\le\fK\R\le\xif$ \cite[(18),
p.~9]{LiZuiddam2018} and $\fK\R=f$ \cite[Proposition~24, p.~19]{LiZuiddam2018}. Here $\al\rI$,
$\Ffour GH$, the fitting rates $\bE E$ and $b$, and the relative capacity $c(G)=\crel\rcl hG$ are
those of \cref{def:counts,def:fouroutcome,def:degeneration,def:relcap}.

\begin{theorem}\label{thm:spectrum}
$\fK\R=f$, $f\in\Spec\rqu$, $f\notin\Spec\ras$ and $\Spec\ras\subsetneq\Spec\rqu$. There are graphs
$G,H$ with $\card G=7487$ and $\card H=23028$ such that $\Ffour GH$, $G\coh\ras H$, $G\ncoh\rqu H$,
$G\ncoh\rqc H$, $5<b(G)\le f(G)\le17/3$, $5<c(G)$, $f(H)=h(H)=\al{}(H)=\al\rI(H)=b(H)=c(H)=5$,
$\bE E(H)=5$ for every nonempty $E\subseteq\N$, and $(f(G)/5)^\ell\le j$ for all $\ell,j\in\N$ with
$G^\ell\coh\rI H^\ell\sprod\Ed j$.
\end{theorem}

So $\ras$ does not imply $\rqu$, nor $\rqc$, already in dimension six with one nonprojective row,
and the answer to the question of p.~20 for the fractional Haemers number is negative.

The third theorem concerns one use of a channel. Mančinska and Roberson conjecture that $\al\rqu$
equals the entanglement-assisted one-use count on every graph \cite[Conjecture~5.2,
p.~22]{MancinskaRoberson2016}; Mančinska gives a graph with $50$ vertices and $\al\ras=10$,
attained with a nonmaximally entangled state, and at most $9$ messages with a maximally entangled
state \cite[Corollary~8, p.~16]{Mancinska2026}. Below, $\ptr$ is the tracial packing number of
\cref{def:packing}.

\begin{theorem}\label{thm:oneshot}
There is a graph $L$ with $\card L=23028$ such that $\Ffour{\Ed{7487}}L$,
$\al\rME(L)=\al\ras(L)=\Th\rME(L)=\Th\ras(L)=\xif(L)=h(L)=f(L)=7487$, $\al\rqu(L)=\al\rqc(L)=7486$
and $7486+1/3\le\ptr(L)<7487$, and there are graphs $G,H$ with $\card G=7487$, $\card H=23028$,
$\Ffour GH$, $h(H)=5<c(G)$ and $\ptr(L)\le7486+5/c(G)$.
\end{theorem}

Here the larger count $7487$ is attained by maximal entanglement in dimension six, with every
encoding measurement projective except one with four nonzero effects $P$, $P^2=\frac34P$, and
$7487=f(L)$ is also the bound of \cref{thm:qc-bound}(a) for codes with at most one nonprojective
row. The proofs pad the rows of \cref{prop:finite-rows} to $7487$ rows and $23028$ outcomes; with
$9630$ rows and $27494$ outcomes, \cref{thm:spectrum} holds with $9630$ and $27494$ in place of
$7487$ and $23028$, and \cref{thm:oneshot} holds with $9630$, $9629$ and $27494$ in place of
$7487$, $7486$ and $23028$.

\subsection{Comparison with earlier work}

Conjecture~26 compares $\rqu$, projective measurements in finite dimension, with $\ras$, positive
semidefinite rows with a common positive definite sum. The strict step of~\eqref{eq:gap-chain} uses
the model $\rME$ in between, a maximally entangled state with general measurements, and gives
$\Th\rqc(Z)<\al\rME(Z)$; the model $\rqc$ consists of projections in a C*-algebra with a tracial
state. For \cref{thm:gap} the direct predecessors are the upper bounds of Li and Zuiddam and of Gao,
Gribling and Li quoted above; \cref{thm:gap} compares them with $\rME$ and $\ras$, using the bound
$\Th\rqc\le f$ of \cref{thm:qc-bound}(b). For \cref{thm:oneshot} the bound of \cref{lem:trace}
for a tracial resolution with one exempt row and its consequence \cref{thm:qc-bound}(a) for codes
with one nonprojective row give $7487\le f(L)$, and the comparison
with Mančinska's Corollary~8 is between the same two models $\rME$ and $\ras$: there the counts
differ, here they agree at $7487$, one above the common value of $\al\rqu$ and $\al\rqc$. Li proves
$\Th\ras\le O$ for a parameter $O$ defined there, and $O<\vartheta$ on the McLaughlin graph \cite[Theorems~7
and~10, pp.~12 and 15]{Li2026}, a question separate from Conjecture~26; Correia states
$\limsup_{p\to0}O_p\le f$ for parameters $O_p$, $0<p<1$, defined there, and discusses their assisted
monotonicity \cite[Corollary~5.1, p.~10, and p.~11]{Correia2026}.

\subsection{Outline}

Four graphs play distinct roles. The comparison $G\to H$ produces the obstruction, its labelled
outcomes give $L$, and an auxiliary strong product gives the capacity witness $Z$:
\[
\begin{array}{l@{\qquad}l}
G\xrightarrow{\ \text{\cref{lem:construction}}\ }H\longrightarrow L & \text{\cref{thm:oneshot}},\\[3pt]
G\xrightarrow{\ \text{\cref{lem:construction}}\ }H\xrightarrow{\ \text{\cref{thm:transfer}}\ }H^k\sprod C=Z
& \text{\cref{thm:gap}}.
\end{array}
\]
The proof converts a fitting degeneration into an assisted code. A separate relative-capacity
theorem identifies the regularised conversion rate and yields the packing obstruction. A polynomial
identity $\Dg Gnmt$ turns, pivot by pivot, into a classical code on $G^k\sprod C$ for an auxiliary
$C$ with $h(C)\le(tk+1)n^k$ (\cref{thm:transfer}); the rates satisfy $\bE{\{0\}}\le b\le c\le f$
(\cref{prop:rate-chain}). For $\card G>0$ the rate $b(G)$ is attained as a minimum of Sylvester
matrix ranks (\cref{thm:rank-minimum}) and, by the algebra component of \texttt{R0453} of
\cite{clarelab2026math} (every Sylvester matrix rank on a unital algebra over a field $k$ is
induced, through a $k$-algebra map, by a faithful Sylvester matrix rank on a von Neumann regular
$k$-algebra), as a faithful rank on a regular algebra (\cref{thm:regular-minimum}).
\Cref{sec:graphs} builds $G$ and $H$ from finite sets of measurement rows, \cref{sec:incidence}
proves the incidence obstruction that gives $5<b(G)$ through \cref{thm:regular-minimum}, and
\cref{sec:rows} supplies the rows. \Cref{thm:spectrum,prop:rate-chain} give $G\MEd6H$ with
$h(H)=5<b(G)\le c(G)$, and a classical code on $G^k\sprod C$ of size $\al{}(G^k\sprod C)>5^kh(C)$,
which exists as $5<c(G)$, is carried by the measurement family to $Z=H^k\sprod C$, where $h(Z)\le h(H)^kh(C)$ is smaller than the code; this is the proof
of \cref{thm:gap}(a) in \cref{sec:packing}. The relative capacity $c(G)$ prices an auxiliary graph
by its minrank; it is the same for every relation $R$ that holds wherever $\coh\rcl$ holds and
holds only where $\coh\rI$ holds, and for every price between $f$ and $h$ (\cref{thm:relative-equality}), it is the minimum of $\phi(G)$ over
the classical spectral points $\phi\le f$ (\cref{prop:limits}(a)), and the rooted fitting
rates converge to $c(G)$ (\cref{prop:limits}(b)); \cref{sec:relative} proves these statements.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0189}{\texttt{B0189}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0068/lean}{\texttt{papers/P0068/lean}} of
\cite{li2026math}. \Cref{thm:gap}(b) is a component of \texttt{R0500}, and \cref{thm:gap}(a) is
proved in the Lake project from another component of \texttt{R0500}; \cref{thm:spectrum,thm:oneshot}
state the separation components of \texttt{R0501} and \texttt{R0502} with the orders and the
further values proved in the Lake project, and \texttt{R0501} and \texttt{R0502} carry the orders
$9630$ and $27494$. The remaining components of \texttt{R0500} to
\texttt{R0502} appear as \cref{lem:trace,thm:qc-bound,rem:exponent,prop:spectral-point}, \cref{lem:facts} and the
paragraph before \cref{prop:spectral-point}. The relative-capacity and fitting-rank results of
\cref{sec:transfer,sec:rank,sec:relative} are contained in \texttt{R0506} and its auxiliary
declarations, with the consequences proved in the Lake project in the rows that name a file
\texttt{P0068/\dots}, and \cref{thm:regular-minimum} uses the algebra component of \texttt{R0453} in the
copy of batch \texttt{B0177} shipped with \texttt{B0189}. \Cref{app:lean} lists the declarations of
every numbered statement.

%% file: sections/defs.tex

Throughout, $\N=\{0,1,\dots\}$ and $\nset n=\{0,\dots,n-1\}$; natural numbers are cast to real
numbers before division. Subtraction of natural numbers is truncated at $0$, division is real
division with $a/0=0$, $0^0=1$, and for real $x<0$ and real $y$ the power $x^y$ is
$\card x^y\cos(\pi y)$, the convention of the real power of Mathlib. A supremum of natural or real
numbers over a set that is empty or not bounded above is $0$.

\begin{definition}\label{def:graph}
A \emph{graph} $G$ is its \emph{order} $\card G\in\N$ with a reflexive symmetric relation $\cf G$ on
$\nset{\card G}$; vertices $v,w$ are \emph{confusable} if $v\cf Gw$ and \emph{separated}, $v\sep Gw$,
otherwise. We fix a chosen enumeration of each finite set; a reflexive symmetric relation on a
finite set $\iota$ gives the graph on $\nset{\card\iota}$ obtained through the enumeration of $\iota$. The graph $\Ed m$ has
order $m$ and the relation of equality; $G+H$ is the graph of the relation on
$\nset{\card G}\sqcup\nset{\card H}$ which is $\cf G$ and $\cf H$ on the two summands and relates no
elements of different summands; $G\sprod H$ is the graph of the relation on
$\nset{\card G}\times\nset{\card H}$ with $(v,y)\sim(w,z)$ if and only if $v\cf Gw$ and $y\cf Hz$;
$G^0=\Ed1$ and $G^{k+1}=G^k\sprod G$. We write $G\coh{\rcl}H$ if some map
$\phi\colon\nset{\card G}\to\nset{\card H}$ has $\phi(v)\sep H\phi(w)$ whenever $v\sep Gw$.
\end{definition}

A family $(P_{vy})$ in a ring, indexed by $v\in\nset{\card G}$ and $y\in\nset{\card H}$, has the
\emph{forbidden products} if
\begin{equation}\label{eq:forbidden}
P_{vy}P_{wz}=0\qquad\text{whenever } v\sep G w\text{ and } y\cf H z ,
\end{equation}
and is a \emph{resolution} from $G$ to $H$ if moreover $\sum_yP_{vy}=1$ and
$P_{vy}P_{vz}=\delta_{yz}P_{vy}$. As $y\cf Hy$, separated inputs have no nonzero product of effects at
a common output. For $G=\Ed m$ these are the cross-message zero-product conditions.

\begin{definition}\label{def:models}
A \emph{tracial state} on a unital C*-algebra $A$ is a complex linear $\tau\colon A\to\C$ with
$\tau(1)=1$, $\tau(a^*a)\ge0$ and $\tau(ab)=\tau(ba)$. For graphs $G,H$ the relation $G\coh RH$
means that there is a family with the forbidden products~\eqref{eq:forbidden} as follows, $d$ being
a positive integer.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
$R$ & family \\
\midrule
$\rI$ & a resolution in $\Mat d\C$ \\
$\rqu$ & a resolution in $\Mat d\C$ with self-adjoint entries \\
$\rqc$ & a resolution with self-adjoint entries in a unital C*-algebra that has a tracial state \\
$\rME$ & positive semidefinite $P_{vy}\in\Mat d\C$ with $\sum_yP_{vy}=1$ \\
$\ras$ & positive semidefinite $P_{vy}\in\Mat d\C$ with $\sum_yP_{vy}=W$ for a positive definite $W$ \\
\bottomrule
\end{tabular}
\end{center}
A family as in the row $\rME$ is a \emph{measurement family} in dimension $d$, and $G\MEd dH$ means
that one exists in dimension $d>0$.
\end{definition}

\begin{definition}\label{def:fouroutcome}
$\Ffour GH$ means that there are a measurement family $P$ from $G$ to $H$ in dimension $6$, an input
$x$ and an injective $e\colon\nset4\to\nset{\card H}$ such that $P_{vy}$ is idempotent whenever
$v\ne x$, $P_{xy}\ne0$ if and only if $y\in e(\nset4)$, and $P_{x\,e(i)}^2=\tfrac34P_{x\,e(i)}$ for
all $i$.
\end{definition}

\begin{definition}\label{def:counts}
For a relation $R$ between graphs, $\al R(G)\in\N$ is the supremum of the $m\in\N$ with
$\Ed m\coh RG$, $\al{}=\al{\rcl}$, and $\Th R(G)$ is the real supremum of the numbers
$\al R(G^k)^{1/k}$ with $k\ge1$. The \emph{asymptotic spectrum} $\Spec R$ is the set of maps $\phi$
from graphs to $\R$ with $\phi(\Ed1)=1$, $\phi(G+H)=\phi(G)+\phi(H)$,
$\phi(G\sprod H)=\phi(G)\phi(H)$, and $\phi(G)\le\phi(H)$ whenever $G\coh RH$.
\end{definition}

\begin{definition}\label{def:fits}
Let $K$ be a field and $t\in\N$. A \emph{$t$-fit} of $G$ over $K$ is a matrix over $K$ indexed by
$(\nset{\card G}\times\nset t)^2$ with $M_{(v,i),(v,j)}=\delta_{ij}$, and $M_{(v,i),(w,j)}=0$
whenever $v\sep Gw$. The \emph{fractional Haemers number} $\fK K(G)$ is the infimum of $\rank_K(M)/t$
over $t>0$ and $t$-fits $M$, and $f=\fK\C$; the \emph{complex minrank} $h(G)$ is the infimum of
$\rank_\C(M)$ over $1$-fits $M$ over $\C$. The number $\xif(G)$ is the infimum of $d/r$ over
$d,r\in\N$, $r>0$, such that some self-adjoint idempotents $P_v\in\Mat d\C$ of rank $r$ have
$P_vP_w=0$ whenever $v\sep Gw$.
\end{definition}

The number $\fK K$ is the fractional Haemers bound of Bukh and Cox \cite[Section~2,
Theorem~1]{BukhCox2019}, who note that it appeared earlier in Blasiak's thesis \cite{Blasiak2013}.

\begin{lemma}\label{lem:facts}
Let $K$ be a field and $G,H$ graphs.
\begin{enumerate}[label=(\alph*)]
\item\label{facts:factor} A $t$-fit of $G$ over $K$ of rank $r$ gives $X_v\in K^{t\times r}$,
$Y_v\in K^{r\times t}$ with $X_vY_v=I_t$, and $X_vY_w=0$ whenever $v\sep Gw$. Conversely, if $t>0$
and $X_v\in K^{t\times d}$, $Y_v\in K^{d\times t}$ satisfy these identities, then
$\fK K(G)\le d/t$.
\item\label{facts:laws} $\fK K(G+H)=\fK K(G)+\fK K(H)$ and $\fK K(G\sprod H)=\fK K(G)\fK K(H)$.
\item\label{facts:bounds} $0\le f(G)\le h(G)$ and $f(G)\le\xif(G)$.
\item\label{facts:minrank} $h(G\sprod H)\le h(G)h(H)$, $h(G^k)\le h(G)^k$ for $k\in\N$, and
$h(G)\ge1$ if $\card G>0$.
\item\label{facts:xi} $\xif\in\Spec\ras$.
\item\label{facts:min} If $R$ is $\rcl$ or $\rqu$, some $\psi\in\Spec R$ has $\psi(G)\le\Th R(G)$.
\item\label{facts:upper} For every relation $R$ and $\phi\in\Spec R\cap\Spec\rcl$,
$\Th R(G)\le\phi(G)$; and $\Spec\rqu\subseteq\Spec\rcl$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{facts:factor} Factor through a basis of the column space; conversely stack the blocks.
\ref{facts:laws} Additivity is \path{fractionalHaemersBound_disjointUnion}; multiplicativity under
the strong product is \cite[Theorem~3]{BukhCox2019}, proved in Lean as
\path{fractionalHaemersBound_strongProduct}. \ref{facts:bounds} A $1$-fit is a fit, and orthonormal
bases of the ranges of the $P_v$ give a fit through $d$ coordinates. \ref{facts:minrank} Tensor
$1$-fits; if $\card G>0$ then $\Ed1\coh{\rcl}G$, and $f\in\Spec\rcl$
(\cref{prop:spectral-point}(a) and \ref{facts:upper}) gives $h(G)\ge f(G)\ge1$. \ref{facts:xi} This
is the first conjunct of \path{complementProjectiveRankSpectrum}. \ref{facts:min} This is the batch
theorem \path{capacity_minimum}. \ref{facts:upper} A code on $G^k$ gives
$\al R(G^k)\le\phi(G)^k$; deterministic rows give the inclusion.
\end{proof}

%% file: sections/bounds.tex

A resolution and a fit form a block factorisation, so $f$ is monotone for $\rI$; over a
tracial algebra the same blocks give a one-sided inverse whose trace counts messages, even when one
left row is exempt from the forbidden products.

For all fields $K,L$ such that $L$ is a $K$-algebra of finite dimension, $\fK K=\fK L$; in
particular $\fK\R=f$ (\path{fractionalHaemersBound_eq_of_finite_extension} and
\path{real_fractionalHaemersBound_eq_complex} in \path{B0189/Haemers/Scalars.lean}). For all fields
$K,L$, every integer $d>0$ and every unital ring homomorphism $\varphi\colon L\to\Mat dK$,
$\fK K(G)\le\fK L(G)$ for every graph $G$ (\path{fractionalHaemersBound_le_of_representation} in the
same file). Ganz~\cite[Lemma~3.2]{GanzF} shows $\fK F=\fK K$ for the prime subfield $K$ of a field $F$, and Nunley~\cite[\S2.1]{Nunley}
descends fits along field extensions.

\begin{proposition}\label{prop:spectral-point}
\begin{enumerate}[label=(\alph*)]
\item $f\in\Spec\rI$ and $f\in\Spec\rqu$.
\item $\Spec\ras\subseteq\Spec\rqu$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The only fit of $\Ed m$ is the identity, so $f(\Ed m)=m$; \cref{lem:facts}\ref{facts:laws}
gives the laws. For a resolution $P$ from $G$ to $H$ in $\Mat d\C$, $d>0$, and a factorisation
$X_y\in\C^{t\times r}$, $Y_y\in\C^{r\times t}$ of a $t$-fit of $H$ of rank $r$, $t>0$
(\cref{lem:facts}\ref{facts:factor}) put
\[
B_v=\sum_yX_y\otimes P_{vy},\qquad C_v=\sum_zY_z\otimes P_{vz}.
\]
The row identities give $B_vC_v=\sum_yX_yY_y\otimes P_{vy}=I$, and for $v\sep Gw$ each term of
$B_vC_w=\sum_{y,z}X_yY_z\otimes P_{vy}P_{wz}$ vanishes by~\eqref{eq:forbidden} or by $X_yY_z=0$.
Read as $td\times rd$ and $rd\times td$ complex matrices, the $B_v,C_v$ satisfy the identities of
\cref{lem:facts}\ref{facts:factor}, so $f(G)\le rd/(td)=r/t$; take the infimum over fits. A
$\rqu$-resolution is an $\rI$-resolution. (b) A self-adjoint idempotent $P=P^*P$ is positive
semidefinite, so a $\rqu$-resolution is a family of the row $\ras$ with $W=1$.
\end{proof}

With \cref{lem:facts}\ref{facts:upper}, (a) gives $f\in\Spec\rcl$.

\begin{lemma}\label{lem:trace}
Let $A$ be a unital C*-algebra with a tracial state $\tau$.
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$ and every idempotent $E\in\Mat dA$, $\Re\sum_{i}\tau(E_{ii})\le d$.
\item Let $\iota$ be a finite set, $S\subseteq\iota$, $d\in\N$, and let $X\in A^{\iota\times d}$,
$Y\in A^{d\times\iota}$ satisfy $(XY)_{ij}=\delta_{ij}$ whenever $i\notin S$ or $j\in S$. Then
$\card\iota\le d$.
\item Let $G$ be a graph, $m\in\N$ and $P_{vy}\in A$ for $v\in\nset m$, $y\in\nset{\card G}$, with
$\sum_yP_{vy}=1$ and $P_{vy}P_{vz}=\delta_{yz}P_{vy}$. If $P$ is a resolution from $\Ed m$ to $G$,
or if some $x\in\nset m$ has $P_{vy}P_{wz}=0$ whenever $v\ne x$, $v\ne w$ and $y\cf Gz$, then
$m\le f(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $e$ be an idempotent in a unital C*-algebra with tracial state $\sigma$. The self-adjoint
element $u=1+(e-e^*)^*(e-e^*)=1+e^*e+ee^*-e-e^*$ is invertible, and $e^2=e$ gives
$eu=ue=ee^*e$ and $e^*u=ue^*=e^*ee^*$, so $u^{-1}$ commutes with $e$ and $ee^*$. Hence
$p=ee^*u^{-1}$ is self-adjoint with $pe=e$ and $ep=p$, so $p^2=(pe)p=p$, and
$\sigma(e)=\sigma(pe)=\sigma(ep)=\sigma(p)$ has real part $1-\Re\sigma\bigl((1-p)^*(1-p)\bigr)\le1$.
For $d=0$ the sum is empty and the assertion is $0\le0$. For $d>0$ apply this in $\Mat dA$ to $\sigma(Y)=d^{-1}\sum_i\tau(Y_{ii})$, a tracial state since
$\sigma(Y^*Y)=d^{-1}\sum_{i,k}\tau(Y_{ki}^*Y_{ki})\ge0$ and $\tau(ab)=\tau(ba)$.

(b) The defect $N=XY-I$ has $N_{ij}=0$ unless $i\in S$ and $j\notin S$, so each term of
$(N^2)_{ij}=\sum_kN_{ik}N_{kj}$ vanishes. Hence $(I-N)XY=(I-N)(I+N)=I$, the matrix $YX'$ with
$X'=(I-N)X$ is idempotent, and $\sum_i\tau((YX')_{ii})=\sum_j\tau((X'Y)_{jj})=\card\iota$ by
$\tau(ab)=\tau(ba)$; apply (a).

(c) Factor a $t$-fit of $G$ over $\C$, $t>0$, of rank $r$ through $X_y\in\C^{t\times r}$,
$Y_y\in\C^{r\times t}$ and stack, over $v\in\nset m$, the blocks
$(B_v)_{ik}=\sum_y(X_y)_{ik}P_{vy}$ and $(C_w)_{kj}=\sum_z(Y_z)_{kj}P_{wz}$ over $A$. Then
\[
(B_vC_w)_{ij}=\sum_{y,z}(X_yY_z)_{ij}\,P_{vy}P_{wz},
\]
which is $\delta_{ij}$ for $v=w$ by the row identities. For $v\ne w$, in the first case or with
$v\ne x$, each term vanishes by hypothesis or by $X_yY_z=0$. So (b) applies with $S=\emptyset$ in
the first case and $S=\{x\}\times\nset t$ in the second, where $v\ne x$ or $w=x$ together with
$v\ne w$ forces $v\ne x$. Thus $mt\le r$; take the infimum.
\end{proof}

The exempt row needs no projectivity: an oblique resolution annihilated by every left annihilator
of the original effects suffices.

\begin{theorem}\label{thm:qc-bound}
\begin{enumerate}[label=(\alph*)]
\item Let $G$ be a graph, $m,d\in\N$ with $d>0$, and $P$ a measurement family from $\Ed m$ to $G$
in dimension $d$. If $m=0$, or if some $x\in\nset m$ has $P_{vy}$ idempotent for all $v\ne x$ and
all $y$, then $m\le f(G)$.
\item For every graph $G$, $\Th\rqu(G)\le\Th\rqc(G)\le f(G)$, and $m\le f(G)$ for every $m\in\N$,
every unital C*-algebra $A$ with a tracial state and every resolution from $\Ed m$ to $G$ in $A$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $m=0$ use $f(G)\ge0$. For $v\ne x$ and $y\ne z$, the numbers $\Re\tr(P_{vi}P_{vy})\ge0$
(positive semidefinite factors) sum over $i\ne y$ to
$\Re\tr((1-P_{vy})P_{vy})=0$; so $0=\tr(P_{vz}P_{vy})=\tr((P_{vy}P_{vz})^*P_{vy}P_{vz})$ and
$P_{vy}P_{vz}=0$. The ranges of the $P_{xy}$ span $\C^d$ as $\sum_yP_{xy}=1$; choose a basis $b_i$
and outputs $\gamma(i)$ with $b_i$ in the range of $P_{x\,\gamma(i)}$, let $S$ have columns $b_i$,
$D_y$ be diagonal with entries $[\gamma(i)=y]$, and $Q_y=SD_yS^{-1}$. Then $\sum_yQ_y=1$,
$Q_yQ_z=\delta_{yz}Q_y$, and $TP_{xy}=0$ implies $Tb_i=0$ for $\gamma(i)=y$, hence $TQ_y=0$. Replace the row $x$ by $Q$: for $v\ne x$, $v\ne w$,
$y\cf Gz$ the product $P_{vy}P_{wz}$ vanishes by~\eqref{eq:forbidden}, and so does $P_{vy}Q_z$ if
$w=x$ (take $T=P_{vy}$). Apply \cref{lem:trace}(c) in $\Mat d\C$ with the tracial state
$d^{-1}\tr$.

(b) The last clause is \cref{lem:trace}(c). With $d^{-1}\tr$, a $\rqu$-resolution is a
$\rqc$-resolution. For every graph $H$, by \cref{lem:trace}(c) the set of $m$ with
$\Ed m\coh\rqc H$ is bounded by $f(H)$, and it contains the set for $\rqu$, which contains $0$.
So $\al\rqu(H)\le\al\rqc(H)\le f(H)$. For $k>0$,
$\al\rqc(G^k)\le f(G^k)\le f(G)^k$ (\cref{lem:facts}\ref{facts:laws}); take roots and suprema.
\end{proof}

\begin{corollary}\label{cor:code-powers}
Let $G,G',H,H'$ be graphs and $d,d',s\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $G\MEd dH$ and $G'\coh\rcl G$, then $G'\MEd dH$. If $G\MEd dH$ and $G'\MEd{d'}H'$, then
$G\sprod G'\MEd{dd'}H\sprod H'$; hence $G\MEd dH$ implies $G^n\MEd{d^n}H^n$ for $n\in\N$. Moreover
$\Ed{s^n}\coh\rcl(\Ed s)^n$.
\item $\al\rME(G)\le\al\ras(G)\le\Th\ras(G)$, and $s\le\al\rME(G)$ if $\Ed s\MEd dG$.
\item If $\card G>0$ and $\Ed s\MEd dG$, then for every $\ell\in\N$
\[
\Bigl(\frac{s}{h(G)}\Bigr)^\ell\le\frac{\al\rME(G^\ell)}{h(G^\ell)},\qquad
\Bigl(\frac{s}{h(G)}\Bigr)^\ell\le\frac{\Th\ras(G^\ell)}{\Th\rqc(G^\ell)}.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Precompose rows with the classical map. For two measurement families the products
$P_{vy}\otimes Q_{v'y'}$ are positive semidefinite with row sums $I\otimes I$, and for separated
inputs and confusable outputs a factor of $P_{vy}P_{wz}\otimes Q_{v'y'}Q_{w'z'}$ vanishes. Induct
from $G^0=\Ed1$; distinct words over $\nset s$ differ in a letter. (b) A measurement family is a
family of the row $\ras$ with $W=1$, and the empty family gives $0$. By
\cref{lem:facts}\ref{facts:xi},\ref{facts:upper} and \cref{prop:spectral-point}(b),
$\xif\in\Spec\ras\cap\Spec\rcl$, so $\Ed m\coh\ras G$ gives $m=\xif(\Ed m)\le\xif(G)\le\card G$ and
$\al\ras(G^k)^{1/k}\le\xif(G)$; the sets are bounded, and $v\mapsto(0,v)$ gives
$\al\ras(G)\le\al\ras(G^1)\le\Th\ras(G)$. (c) As $\card{G^\ell}=\card G^\ell>0$, (a), (b),
\cref{thm:qc-bound}(b), \cref{lem:facts}\ref{facts:bounds},\ref{facts:minrank} and the one-message
code $\Ed1\coh\rcl(G^\ell)^1$ give, for every $\ell\in\N$,
\[
s^\ell\le\al\rME(G^\ell)\le\Th\ras(G^\ell),\qquad 1\le\Th\rqc(G^\ell)\le h(G^\ell)\le h(G)^\ell,
\]
and both inequalities follow by division.
\end{proof}

Part (c) is \cref{thm:gap}(b).

%% file: sections/transfer.tex

This section turns a polynomial identity on the vertices of $G$ into a classical code on $G^k\sprod C$
for an auxiliary graph $C$ of small minrank and transfers the code along a measurement family
(\cref{thm:transfer}). It then proves the inequalities between the rates that the construction
needs (\cref{prop:rate-chain}) and records an explicit exponent (\cref{rem:exponent}).

\begin{definition}\label{def:degeneration}
Let $G$ be a graph and $n,m,t\in\N$. We write $\Dg Gnmt$ if there are $m\times n$ matrices
$U_v,V_v$ over $\C[X]$, $v\in\nset{\card G}$, and an $m\times m$ matrix $W$ over $\C[X]$ such that
$W(0)=I_m$, $\sum_vU_vV_v\tp=X^tW$, and $X^{t+1}$ divides every entry of $U_vV_w\tp$ whenever
$v\ne w$ and $v\cf Gw$. For $E\subseteq\N$ the \emph{fitting rate} $\bE E(G)$ is the supremum of the
set of real numbers consisting of $0$ and the ratios $m/n$ with $n,m>0$, $t\in E$ and $\Dg Gnmt$;
$b=\bE\N$.
\end{definition}

\begin{definition}\label{def:relcap}
For a relation $R$ between graphs and a map $g$ from graphs to $\R$, the \emph{relative capacity}
$\crel RgG$ is the supremum of the numbers $(\al R(G^k\sprod C)/g(C))^{1/k}$ over $k>0$ and graphs $C$
with $\card C>0$, and $c(G)=\crel\rcl hG$.
\end{definition}

For the Lov\'asz number $\vartheta$, Ac\'in, Duan, Roberson, Sainz and Winter
\cite[Theorem~2]{ADRSW2017} state $\sup_H\al{}(G\sprod H)/\vartheta(H)=\vartheta(G)$ for every
graph $G$.

Chen et al.~\cite[Theorem~25.1, p.~40]{CCLMZ} characterise an upper bound on
$\sup_{\card D>0}\Th{}(G\sprod D)/\Th{}(D)$ by lists of words, with the graph on list indices
joining words separated in some coordinate; in the proof of their Lemma~26.2 (p.~42) a unit-diagonal
fitting matrix with integer vertex scores in $[0,B]$ loses a factor at most $nB+1$ in rank.

\begin{theorem}\label{thm:transfer}
Let $G$ be a graph and $n,m,t\in\N$ with $\Dg Gnmt$, $n>0$ and $m>0$. Then $m/n\le c(G)$, and for
every $k\in\N$ there is a graph $C$ with $\card C=m^k$, $h(C)\le(tk+1)n^k$ and
$\Ed{m^k}\coh\rcl G^k\sprod C$, such that $\Ed{m^k}\MEd{d^k}H^k\sprod C$ for every graph $H$ and
every $d\in\N$ with $G\MEd dH$.
\end{theorem}

\begin{proof}
Write $x\cdot y=\sum_lx_ly_l$ for rows $x,y\in\C[X]^n$, and $U_{v,i}$, $V_{v,i}$ for the rows of
$U_v$, $V_v$; thus $(U_vV_w\tp)_{ij}=U_{v,i}\cdot V_{w,j}$. Let $q(0)$ be the constant coefficient
of $q\in\C[X]$.

The pivots. We show at the end of the proof that there are $p\colon\nset m\to\nset{\card G}$ and
rows $A_i,B_i\in\C[X]^n$ such that for all $i,j$ with $p_i\cf Gp_j$
\begin{equation}\label{eq:pivots}
A_i\cdot B_j=X^tq_{ij},\qquad q_{ij}(0)=\delta_{ij}.
\end{equation}

The auxiliary graph. Fix $k\in\N$ and identify $\nset{m^k}$ with the words $a\in\nset m^k$. Let
$C$ be the graph of order $m^k$ in which $a\cf Cb$ if and only if $a=b$ or $p_{a_l}\sep Gp_{b_l}$ for
some $l$. For $a,b\in\nset m^k$ and $j\in\nset n^k$ put $\bar A_a(j)=\prod_lA_{a_l}(j_l)$ and
$\bar B_b(j)=\prod_lB_{b_l}(j_l)$. Expanding the product of sums,
\[
\textstyle\sum_j\bar A_a(j)\bar B_b(j)=\prod_l\,(A_{a_l}\cdot B_{b_l}).
\]
If $p_{a_l}\cf Gp_{b_l}$ for every $l$, then by \eqref{eq:pivots} this is $X^{tk}\prod_lq_{a_lb_l}$,
whose coefficient of $X^{tk}$ is $\prod_lq_{a_lb_l}(0)=\delta_{ab}$. Hence the coefficient of
$X^{tk}$ of $\sum_j\bar A_a(j)\bar B_b(j)$ is $1$ for $a=b$ and $0$ for $a\sep Cb$. By the product
rule this coefficient is $\sum_{j}\sum_{e+e'=tk}[X^e]\bar A_a(j)\,[X^{e'}]\bar B_b(j)$, a sum over
$(tk+1)n^k$ indices $(j,e)$. The scalar vectors $\xi_a=([X^e]\bar A_a(j))_{(j,e)}$ and
$\eta_b=([X^{tk-e}]\bar B_b(j))_{(j,e)}$ therefore form the $1$-fit $(\xi_a\cdot\eta_b)_{a,b}$ of $C$, of
rank at most $(tk+1)n^k$, and $h(C)\le(tk+1)n^k$.

The code. Every word $a$ gives the word $(p_{a_l})_l$, a vertex $\phi(a)$ of $G^k$ under the
identifications of \cref{def:graph}, such that $\phi(a)\cf{G^k}\phi(b)$ implies $p_{a_l}\cf Gp_{b_l}$
for all $l$ (induction on $k$). Map $a\mapsto(\phi(a),a)$ into $G^k\sprod C$. If $a\ne b$ have
confusable images, then all $p_{a_l}\cf Gp_{b_l}$, while $a\cf Cb$ and $a\ne b$ give some
$p_{a_l}\sep Gp_{b_l}$. Hence $\Ed{m^k}\coh\rcl G^k\sprod C$.

Transfer. Let $G\MEd dH$. By \cref{cor:code-powers}, $G^k\MEd{d^k}H^k$; deterministic rows give
$C\MEd1C$, and tensoring gives $G^k\sprod C\MEd{d^k}H^k\sprod C$. Precomposing with the code of the
previous step (\cref{cor:code-powers}) gives $\Ed{m^k}\MEd{d^k}H^k\sprod C$.

The rate. For every graph $D$ with $\card D>0$ and $j>0$, a code $\Ed a\coh\rcl G^j\sprod D$ gives
$a=f(\Ed a)\le f(G)^jf(D)\le f(G)^jh(D)$, as $f\in\Spec\rqu\subseteq\Spec\rcl$
(\cref{prop:spectral-point}(a), \cref{lem:facts}\ref{facts:upper}) and $f\le h$
(\cref{lem:facts}\ref{facts:bounds}); with $h(D)\ge1$ (\cref{lem:facts}\ref{facts:minrank}) every
number in \cref{def:relcap} for $\crel\rcl hG$ is at most $f(G)$, so the supremum $c(G)\ge0$ bounds
each of them. For $k>0$ the graph $C$ above is nonempty and
\[
m^k\le\al{}(G^k\sprod C)\le c(G)^kh(C)\le c(G)^k(tk+1)n^k\le(k+1)^t\,(c(G)n)^k,
\]
using $c(G)\ge0$ and $tk+1\le(k+1)^t$, which follows by induction on $t$ from
$(tk+1)(k+1)\ge(t+1)k+1$. Taking $k$-th roots, $m\le(k+1)^{t/k}c(G)n$ for all $k>0$, and
$(k+1)^{t/k}\to1$ gives $m/n\le c(G)$.

Proof of \eqref{eq:pivots}. For $r=0,\dots,m$ we construct residual rows $U_{v,i},V_{v,i}$
($v\in\nset{\card G}$, $i\in\nset m$), bookkeeping vectors $y_a,z_a\in\C[X]^m$, a polynomial matrix
$W$, a scalar $\kappa\ne0$ and selected $p_a\in\nset{\card G}$, $A_a,B_a\in\C[X]^n$ ($a<r$) with
\begin{enumerate}[label=(I\arabic*)]
\item $\sum_vU_{v,i}\cdot V_{v,j}+\sum_{a<r}y_{a,i}z_{a,j}=X^tW_{ij}$ and $W_{ij}(0)=\kappa\,\delta_{ij}$;
\item $X^{t+1}\mid U_{v,i}\cdot V_{w,j}$ whenever $v\ne w$ and $v\cf Gw$;
\item $X^{t+1}\mid A_a\cdot V_{w,j}$ whenever $p_a\cf Gw$, and $X^{t+1}\mid U_{v,i}\cdot B_a$
whenever $v\cf Gp_a$;
\item $A_a\cdot B_a=X^{\mu_a}q_a$ with $\mu_a\le t$ and $q_a(0)\ne0$;
\item $X^{t+1}\mid A_a\cdot B_b$ whenever $a\ne b$ and $p_a\cf Gp_b$.
\end{enumerate}
For $r=0$ take the rows of $\Dg Gnmt$, its $W$ and $\kappa=1$.

Let $r<m$. Some entry $U_{v,i}\cdot V_{v,j}$ is not divisible by $X^{t+1}$. Otherwise
$\sum_vU_{v,i}\cdot V_{v,j}=X^{t+1}T_{ij}$, and the $m\times r$ and $r\times m$ matrices
$M=(y_{a,i})_{i,a}$, $N=(z_{a,j})_{a,j}$ satisfy $MN=X^t(W-XT)$. The constant coefficient of
$\det(W-XT)$ is $\kappa^m\ne0$, so $\det(MN)\ne0$, and over the field of fractions of $\C[X]$ the rank
$m$ of $MN$ is at most $r$, a contradiction.

Fix such a vertex $v$ and let $\mu$ be the least integer such that some $U_{v,i}\cdot V_{v,j}$ is not
divisible by $X^{\mu+1}$. Then $\mu\le t$, $X^\mu$ divides $U_{v,i}\cdot V_{v,j}$ for all $i,j$, and there are
$i_0,j_0$ with $U_{v,i_0}\cdot V_{v,j_0}=X^\mu q$, $q(0)\ne0$. Write $U_{v,i}\cdot V_{v,j_0}=X^\mu l_i$ and
$U_{v,i_0}\cdot V_{v,j}=X^\mu s_j$. Put $p_r=v$, $A_r=U_{v,i_0}$, $B_r=V_{v,j_0}$, and replace the residual
rows by
\[
U'_{w,i}=qU_{w,i}-[w=v]\,l_iU_{v,i_0},\qquad V'_{w,j}=qV_{w,j}-[w=v]\,s_jV_{v,j_0}.
\]
Expanding, with $U_{v,i_0}\cdot V_{v,j_0}=X^\mu q$,
\[
U'_{v,i}\cdot V'_{v,j}+(ql_i)(X^\mu s_j)=q^2\,U_{v,i}\cdot V_{v,j},\qquad
U'_{w,i}\cdot V'_{w,j}=q^2\,U_{w,i}\cdot V_{w,j}\quad(w\ne v).
\]
Hence (I1) holds with $y_a,W,\kappa$ replaced by $q^2y_a,q^2W,q(0)^2\kappa$ and the new pair
$y_{r,i}=ql_i$, $z_{r,j}=X^\mu s_j$. Every new residual row is a $\C[X]$-combination of old rows of the
same vertex, so (I2) and the old clauses of (I3) persist. For the new pivot,
$U_{v,i_0}\cdot V'_{v,j}=qX^\mu s_j-s_jX^\mu q=0$ and $U'_{v,i}\cdot V_{v,j_0}=0$, while for $w\ne v$ with
$w\cf Gv$ the products $U_{v,i_0}\cdot V'_{w,j}$ and $U'_{w,i}\cdot V_{v,j_0}$ are combinations of
products divisible by $X^{t+1}$ by (I2); this is (I3) for $a=r$. (I4) holds for $a=r$ with $\mu_r=\mu$,
$q_r=q$. For (I5), $A_r\cdot B_a=U_{v,i_0}\cdot B_a$ and $A_a\cdot B_r=A_a\cdot V_{v,j_0}$ are divisible by
$X^{t+1}$ by the old (I3) when $v\cf Gp_a$.

After $m$ steps replace $A_a$ by $X^{t-\mu_a}q_a(0)^{-1}A_a$. By (I4),
$A_a\cdot B_a=X^t\,q_a(0)^{-1}q_a$, whose second factor has constant coefficient $1$, and for $a\ne b$
with $p_a\cf Gp_b$, (I5) gives $A_a\cdot B_b=X^t\cdot X(\cdots)$. This is \eqref{eq:pivots}.
\end{proof}

\begin{proposition}\label{prop:rate-chain}
Let $G,H$ be graphs.
\begin{enumerate}[label=(\alph*)]
\item For all $E\subseteq F\subseteq\N$, $0\le\bE E(G)\le\bE F(G)\le b(G)\le c(G)\le f(G)$.
\item For all $E,F\subseteq\N$, $\bE E(G)\,\bE F(H)\le\bE{E+F}(G\sprod H)$, where
$E+F=\{e+u:e\in E,\ u\in F\}$.
\item For every nonempty $E\subseteq\N$, $\al{\rI}(G)\le\bE E(G)\le f(G)$ and
$\al{\rI}(G\sprod H)\le\bE E(G)\,f(H)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Spectral points. Every $\phi\in\Spec\rcl$ has $\phi(\Ed n)=n$, and $0\le\phi(D)\le\card D$, with
$\phi(D)\ge1$ if $\card D>0$, by monotonicity along $\Ed0\to D$, $D\to\Ed{\card D}$ and
$\Ed1\to D$. This applies to $f$, which lies in $\Spec\rI\cap\Spec\rqu$ by
\cref{prop:spectral-point}(a) and in $\Spec\rcl$ by \cref{lem:facts}\ref{facts:upper}.

Upper bound by a spectral point. Let $R$ be a relation, $g$ a map from graphs to $\R$,
$\phi\in\Spec R\cap\Spec\rcl$ and $\phi\le g$. As $\Ed n\coh RD$ implies $n\le\phi(D)$, and
$\phi(D)\ge0$, we have $\al R(D)\le\phi(D)$; so $\al R(G^k\sprod C)\le\phi(G)^kg(C)$ with
$g(C)\ge\phi(C)\ge1$ for $\card C>0$, and roots give $\crel RgG\le\phi(G)$.

Constant fits. Let $d\ge1$, let $P$ be an idempotent resolution in $\Mat d\C$ from $\Ed m$ to
$G\sprod H$, and let $M$ be a $t$-fit of $H$ over $\C$ of rank $r$. Then $\Dg G{rd}{mtd}e$ holds for
every $e\in\N$, and if $E\ne\varnothing$ and $\card H>0$, then $m\le\bE E(G)f(H)$. Indeed
$Q_{avy}=P_{a,(v,y)}$ satisfies $\sum_{v,y}Q_{avy}=1$ and
$Q_{avy}Q_{bwz}=\delta_{ab}\delta_{vw}\delta_{yz}Q_{avy}$ for $v\cf Gw$, $y\cf Hz$. With the
factors $X_y,Y_y$ of $M$ (\cref{lem:facts}\ref{facts:factor}), $A_{va}=\sum_yX_y\otimes Q_{avy}$ and
$B_{wb}=\sum_zY_z\otimes Q_{bwz}$ satisfy $A_{va}B_{wb}=\delta_{ab}\delta_{vw}I_t\otimes\sum_yQ_{avy}$
for $v\cf Gw$, since the terms with $y\sep Hz$ vanish by $X_yY_z=0$. Stacking $A_{va}$ over $a$
into $U_v$ and $B_{va}$ into $V_v\tp$ gives a constant degeneration with $W=I$, and $X^eU_v$ shifts
the exponent to $e$. If $m=0$ the inequality holds, as $\bE E(G)\ge0$ by (a) and $f(H)\ge0$.
Otherwise take $t>0$; as $\card H>0$ the fit contains the block $I_t$, so $r\ge t>0$, and
$mt/r=mtd/(rd)$ is one of the ratios defining $\bE E(G)$, which are bounded by $c(G)$
(\cref{thm:transfer}). So $m\le\bE E(G)\,r/t$, and the infimum over fits gives the bound.

Proof of (a). The set defining $\bE E(G)$ contains $0$ and is bounded by $c(G)$
(\cref{thm:transfer}), and it grows with $E$; this gives the first three inequalities and
$b(G)\le c(G)$, as $c(G)\ge0$ (step ``The rate'' of the proof of \cref{thm:transfer}). The upper
bound with $R=\rcl$, $g=h$ and $\phi=f\le h$ (\cref{lem:facts}\ref{facts:bounds}) gives
$c(G)\le f(G)$.

Proof of (b). By \eqref{eq:pivots} in the proof of \cref{thm:transfer}, $\Dg Gnmt$ gives labels
$p\colon\nset m\to\nset{\card G}$ and $A_a,B_a\in\C[X]^n$ with $A_a\cdot B_b=X^tq_{ab}$,
$q_{ab}(0)=\delta_{ab}$, whenever $p_a\cf Gp_b$. Conversely such data give $\Dg Gnmt$: the row $i$
of $U_v$ (of $V_v$) is $A_i$ ($B_i$) if $p_i=v$ and $0$ otherwise, and $W_{ij}=q_{ij}$ if
$p_i=p_j$, $W_{ij}=0$ otherwise. If $v\ne w$ and $v\cf Gw$, an entry $(U_vV_w\tp)_{ij}$ is nonzero
only if $p_i=v$ and $p_j=w$; then $i\ne j$ and $p_i\cf Gp_j$, so $q_{ij}(0)=0$ and $X^{t+1}$
divides $A_i\cdot B_j=X^tq_{ij}$. Given such data for $\Dg Gnmt$ and $\Dg H{n'}{m'}{t'}$, the
labels $(p_a,p'_c)$ and the vectors $A_a\otimes A'_c$, $B_a\otimes B'_c$ satisfy the condition for
$G\sprod H$ with exponent $t+t'$, since
$(A_a\otimes A'_c)\cdot(B_b\otimes B'_e)=(A_a\cdot B_b)(A'_c\cdot B'_e)$; hence
$\Dg{G\sprod H}{nn'}{mm'}{t+t'}$. So products of ratios of $\bE E(G)$ and $\bE F(H)$ are ratios of
$\bE{E+F}(G\sprod H)$, and successive suprema give the inequality, as all three rates are
nonnegative by (a).

Proof of (c). The set of $n$ with $\Ed n\coh\rI D$ contains $0$ and is bounded by $f(D)$, as
$f\in\Spec\rI$; so $\Ed{\al\rI(D)}\coh\rI D$. A resolution from $\Ed{\al{\rI}(G)}$ to $G$ is one to
$G\sprod\Ed1$ after relabelling, and constant fits with $H=\Ed1$ give
$\al{\rI}(G)\le\bE E(G)f(\Ed1)=\bE E(G)$; and $\bE E(G)\le f(G)$ by (a). For
$\al{\rI}(G\sprod H)$ with $\card H>0$ apply constant fits to a resolution of that size; if
$\card H=0$, then $f(H)=0$ and $f\in\Spec\rI$ gives $\al{\rI}(G\sprod H)\le f(G)f(H)=0$.
\end{proof}

\begin{remark}\label{rem:exponent}
Let $G,H$ be graphs and $n,m,t\in\N$ with $n>0$, $5n<m$ and $\Dg Gnmt$, and let $h(H)\le5$ and
$G\MEd6H$. For every $k\in\N$ with
\begin{equation}\label{eq:exponent}
tk+1<\Bigl(\frac m{5n}\Bigr)^k
\end{equation}
some graph $C$ with $\card C=m^k$ has $\Ed{m^k}\MEd{6^k}H^k\sprod C$ and $h(H^k\sprod C)<m^k$. The
integer $k=2t(5n)^2+1$ satisfies~\eqref{eq:exponent}, so there is a least $k>0$
satisfying~\eqref{eq:exponent}. If moreover $\card H>0$, there are a graph $Z$ with $\card Z>0$ and
integers $k'>0$ and $s$ with $\Ed s\MEd{6^{k'}}Z$,
$\Th\rqu(Z)\le\Th\rqc(Z)\le f(Z)\le h(Z)<s\le\al\rME(Z)\le\al\ras(Z)\le\Th\ras(Z)$, and
\eqref{eq:gap-powers} for every $\ell\in\N$.
\end{remark}

\begin{proof}
Let $C$ be the graph of \cref{thm:transfer} for this $k$ and $Z=H^k\sprod C$, so that
$\Ed{m^k}\MEd{6^k}Z$. By \cref{lem:facts}\ref{facts:minrank} and~\eqref{eq:exponent},
$h(Z)\le h(H)^kh(C)\le5^k(tk+1)n^k<m^k$. Put $w=5n$, so that $m/w\ge1+1/w$, and let
$k=2tw^2+1$. The inequality $(1+x)^k\ge1+kx+\frac{k(k-1)}2x^2$ for $x\ge0$ (induction on $k$) at
$x=1/w$ gives
\[
(m/w)^k\ge1+\frac kw+\frac{k(k-1)}{2w^2}=1+\frac kw+tk>tk+1 .
\]
If $\card H>0$, take this $k$, $k'=k$ and $s=m^k$; then $\card Z=\card H^km^k>0$,
$\Th\rqu(Z)\le\Th\rqc(Z)\le f(Z)$ by \cref{thm:qc-bound}(b), $f(Z)\le h(Z)$ by
\cref{lem:facts}\ref{facts:bounds}, $s\le\al\rME(Z)\le\al\ras(Z)\le\Th\ras(Z)$ by
\cref{cor:code-powers}(b), and \cref{cor:code-powers}(c) gives \eqref{eq:gap-powers}.
\end{proof}

The hypotheses of \cref{rem:exponent} are what remains to be constructed: $n>0$ and $m>5n$ with
$\Dg Gnmt$, that is a ratio above five in the definition of $b(G)$, a nonempty graph $H$ with
$h(H)\le5$, and a measurement family from $G$ to $H$ in dimension six. \Cref{sec:rank,sec:incidence}
produce the ratio above five, \cref{lem:construction} and \cref{sec:rows} give the graphs and the
measurement family, and \cref{sec:packing} proves \cref{thm:gap}(a) from $h(H)=5<b(G)\le c(G)$, the
last inequality by \cref{prop:rate-chain}.

%% file: sections/rank.tex

For nonempty $G$ the supremum $b(G)$ of \cref{def:degeneration} is a minimum of Sylvester rank
ratios of fitting matrices (\cref{thm:rank-minimum}) and of faithful ranks of unit-diagonal fitting
matrices over von Neumann regular algebras (\cref{thm:regular-minimum}). For a graph with $k$ pairwise separated vertices the second minimum turns
$b(G)\le k$ into idempotents of dimension one in dimension $k$, which \cref{sec:incidence} excludes
for the graph of \cref{lem:construction} and $k=5$. A degeneration converts $n$ copies of the \emph{graph pencil}, a generic fitting
matrix, into $m$ copies of the \emph{scalar pencil}, its diagonal entry. The duality below concerns
the ratio $n/m$, with infimum $1/b(G)$, attained by a rank and inverted at the end. Rings and
algebras are unital, and the zero ring is permitted.

\begin{definition}\label{def:pencil}
Let $s\in\N$. A \emph{pencil} in $s$ variables of size $m\times n$, for finite sets $m,n$, is a
family $P=(P_a)_{a\in\nset s}$ of complex $m\times n$ matrices. For $k\in\N$ the pencil $kP$ has the
coefficients $\diag(P_a,\dots,P_a)$ with $k$ blocks, indexed by $(m\times\nset k)\times(n\times\nset k)$,
and $P\oplus Q$ has the coefficients $\diag(P_a,Q_a)$. A pencil $P$ \emph{degenerates} to a pencil $Q$
of size $m'\times n'$, written $P\dgn Q$, if there are $h\in\N$ and polynomial matrices
$U\in\C[X]^{m'\times m}$, $V\in\C[X]^{n\times n'}$ and $R_a\in\C[X]^{m'\times n'}$ with
\[
UP_aV=X^h(Q_a+XR_a)\qquad(a\in\nset s).
\]
$P$ \emph{spans} if the vectors $\bigl((P_a)_{ij}\bigr)_{a\in\nset s}$, $(i,j)\in m\times n$, span
$\C^s$. For a ring $R$ with a $\C$-algebra structure and $x\in R^s$, $P(x)$ is the matrix over $R$ with
entries $\sum_a(P_a)_{ij}x_a$. The \emph{square-zero algebra} is $A_s=\C[z_0,\dots,z_{s-1}]/I^2$,
where $I$ is the ideal generated by the variables, and $P(z)$ is $P$ evaluated at the classes of the
variables.
\end{definition}

\begin{definition}\label{def:sylvester}
A \emph{Sylvester rank} on a ring $R$ assigns to every matrix $A$ over $R$ of size $m\times n$,
$m,n\in\N$, a real number $\rho(A)$ such that $\rho(0)=0$, $\rho(1)=1$ for the identity of size
$1\times1$, $\rho(AB)\le\rho(A)$ and $\rho(AB)\le\rho(B)$, $\rho(\diag(A,B))=\rho(A)+\rho(B)$, and
\[
\rho(A)+\rho(B)\le\rho\begin{pmatrix}A&C\\0&B\end{pmatrix}
\]
for all matrices of compatible sizes. A matrix indexed by finite sets is ranked through chosen
enumerations of its index sets. $\rho$ is \emph{faithful} if $\rho(A)=0$ implies $A=0$ for matrices
of all sizes, and $R$ is \emph{von Neumann regular} if every $a\in R$ has some $b$ with $aba=a$. We
write $\rho(a)$ for $\rho$ of the $1\times1$ matrix $(a)$.
\end{definition}

Sylvester ranks are nonnegative, as $\rho(A)\ge\rho(0\cdot A)=0$. Selections and permutations of rows
and columns are products with $0/1$ matrices, so they do not increase $\rho$, and permutations
preserve it. $\rank_\C$ is a Sylvester rank on $\C$.

\begin{definition}\label{def:rank-sets}
Let $G$ be a graph and $s$ a proposition. $\Rs sG$ is the set of real numbers $\rho(M)/\rho(a)$, where
$R$ is a ring with a $\C$-algebra structure, $\rho$ a Sylvester rank on $R$, $a\in R$ with
$\rho(a)>0$, and $M$ a matrix over $R$ indexed by $\nset{\card G}^2$ with $M_{vv}=a$, $M_{vw}=0$
whenever $v\sep Gw$, and, if $s$ holds, $M_{ij}M_{kl}=0$ for all $i,j,k,l$. $\AG G$ is the
square-zero algebra $A_{s'}$ for $s'$ the number of ordered pairs $(v,w)$ with $v\ne w$, $v\cf Gw$, plus
one. $\Ur G$ is the set of the numbers $\rho(M)$, where $R$ is a von Neumann regular ring with a
$\C$-algebra structure, $\rho$ a faithful Sylvester rank on $R$ and $M$ as above with $a=1$ and $s$ false.
A \emph{dimension function} on a ring $R$ is a map $\delta\colon R\to\R$ such that for idempotents
$P,Q$, $\delta(P)=0$ implies $P=0$, and $PQ=QP=0$ implies $\delta(P+Q)=\delta(P)+\delta(Q)$, and
$\delta(XY)=\delta(YX)$ whenever $XYX=X$. $G$ has an \emph{idempotent representation in dimension
$k\in\N$} if some ring $R$ with a $\C$-algebra structure carries a dimension function $\delta$ with
$\delta(ab)\le\delta(a)$, $\delta(ab)\le\delta(b)$ for all $a,b$ and $\delta(1)=k$, and idempotents
$P_v\in R$, $v\in\nset{\card G}$, with $\delta(P_v)=1$ and $P_vP_w=0$ whenever $v\sep Gw$.
\end{definition}

\begin{lemma}\label{lem:pencil-rank}
Let $P,Q,T,P',Q'$ be pencils in $s$ variables.
\begin{enumerate}[label=(\alph*)]
\item If $Q_a=UP_aV$ for all $a$, with complex matrices $U,V$, then $P\dgn Q$.
\item If $P\dgn Q$ and $Q\dgn T$, then $P\dgn T$.
\item If $P\dgn Q$ and $P'\dgn Q'$, then $P\oplus P'\dgn Q\oplus Q'$.
\item For pencils $P_1,P_2,P_3$ of compatible sizes,
$\bigl(\begin{smallmatrix}P_{1,a}&P_{2,a}\\0&P_{3,a}\end{smallmatrix}\bigr)_a\dgn P_1\oplus P_3$.
\item For every ring $R$ with a $\C$-algebra structure, every Sylvester rank $\rho$ on $R$ and every
$x\in R^s$, $P\dgn Q$ implies $\rho(Q(x))\le\rho(P(x))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take $h=0$, $R_a=0$. (b) Substitute $X^{h'+1}$ for $X$ in the first conversion and compose; the
exponent is $(h'+1)h+h'$. (c) Use block diagonal multipliers, the first multiplied by
$\diag(X^{h'},X^h)$. (d) Use $\diag(X,1)$ and $\diag(1,X)$ with $h=1$. (e) Let $UP_aV=X^h(Q_a+XR_a)$.
For $N\in\N$ let $T_N(W)$ be the block lower triangular complex matrix whose block $(p,q)$,
$p,q\in\nset N$, is the coefficient of $X^{p-q}$ in $W$ for $q\le p$. Then $T_N$ is multiplicative,
sends a constant to the block diagonal of $N$ copies, and, complex scalars being central in $R$,
$T_N(U)\,(NP)(x)\,T_N(V)=(T_N(UP_aV))_a(x)$, a matrix of rank at most $N\rho(P(x))$. For $N=L+h$ keep
the block rows $h+r$ and the block columns $r'$, $r,r'\in\nset L$. If $r+h<r'$, the block
$(r+h,r')$ is zero by lower triangularity. Otherwise it is the coefficient of degree $r+h-r'$ in
$X^h(Q_a+XR_a)$, which vanishes for $r<r'$ and equals $Q_a$ for $r=r'$.
Induction with the triangular axiom gives $L\rho(Q(x))\le(L+h)\rho(P(x))$ for all $L$, hence
$\rho(Q(x))\le\rho(P(x))$.
\end{proof}

\begin{theorem}\label{thm:rank-minimum}
\begin{enumerate}[label=(\alph*)]
\item Let $s\ge1$ and $p,q,p',q'\in\N$, let $P$ be a spanning pencil of size $p\times q$ and $Q$ a
pencil of size $p'\times q'$ in $s$ variables. Some $\gamma\in\R$ is the greatest lower bound of the
numbers $m/\beta$ with $m,\beta\ge1$ and $mP\dgn \beta Q$, the greatest lower bound of the numbers $m/\beta$ with
$m,\beta\ge1$ and $mP\oplus Z\dgn \beta Q\oplus Z$ for some pencil $Z$ of size $k\times l$, $k,l\in\N$, and the
greatest element of the set of the numbers $\rho(Q(z))/\rho(P(z))$ over the Sylvester ranks $\rho$ on
$A_s$ with $\rho(P(z))>0$.
\item Let $\card G>0$. For every proposition $s$, $b(G)$ is the least element of $\Rs sG$. Moreover
there are a Sylvester rank $\rho$ on $\AG G$, a matrix $M$ over $\AG G$ indexed by $\nset{\card G}^2$
and $x\in\AG G$ with $M_{vv}=x$, $M_{vw}=0$ whenever $v\sep Gw$, $M_{ij}M_{kl}=0$ for all $i,j,k,l$,
$\rho(x)>0$ and $b(G)=\rho(M)/\rho(x)$.
\end{enumerate}
\end{theorem}

The proof of (a) is in \cref{app:separation}.

\begin{proof}[Proof of (b)]
Let $s'=\card{\{(v,w):v\ne w,\ v\cf Gw\}}+1$, index the variables of $\AG G=A_{s'}$ by a symbol
$0$ and the ordered pairs $(v,w)$, and let the graph pencil $P$ have the coefficient $I$ at $z_0$ and the
matrix unit $e_ve_w\tp$ at $z_{vw}$, and the scalar pencil $Q$ of size $1\times1$ have the coefficient
$1$ at $z_0$ and $0$ elsewhere. As $\card G>0$, the diagonal entries and the entries $(v,w)$ show that
$P$ spans. A degeneration $nP\dgn mQ$ is the same as $\Dg Gnmt$ for some $t$: splitting the
multipliers by vertices into $m\times n$ blocks $U_v$ and $V_v\tp$, the coefficient of $z_0$ reads
$\sum_vU_vV_v\tp=X^t(I+XR)$, which is $X^tW$ with $W(0)=I$, and the coefficient of $z_{vw}$ reads
$U_vV_w\tp=X^{t+1}R_{vw}$; conversely put $R=(W-I)/X$ and let $R_{vw}$ be the quotients.

Let $\rho(M)/\rho(a)\in\Rs sG$. The tuple $y$ with $y_0=a$ and $y_{vw}=M_{vw}$ has $P(y)=M$, as $M$
vanishes on separated pairs, and $Q(y)=(a)$. For a degeneration with $n,m>0$,
\cref{lem:pencil-rank}(e) and additivity give $m\rho(a)\le n\rho(M)$, so $m/n\le\rho(M)/\rho(a)$; as
the ratio is also nonnegative, $b(G)\le\rho(M)/\rho(a)$. The identity matrix over $\C$ with $\rank_\C$
puts $\card G$ in $\Rs{\mathrm{False}}G$, so the set defining $b(G)$ is bounded and $m/n\le b(G)$ for
every degeneration with $n,m>0$. By (i) in Stage~1 of the proof of (a) in \cref{app:separation} there is one, so $b(G)>0$, and every $n/m$ in
the first set of (a) is at least $1/b(G)$, so $\gamma\ge1/b(G)$. Let $\rho$ attain $\gamma$ in (a), with
$p=\rho(P(z))>0$ and $q=\rho(z_0)$. Then $q/p\ge1/b(G)>0$, so $q>0$ and $p/q\le b(G)$. The matrix
$P(z)$ has the diagonal $z_0$ and zeros on separated pairs, and its entries lie in $I$, so all products
of two entries vanish. Hence $p/q\in\Rs sG$ for every $s$, so $b(G)=p/q$ is its least element,
attained with $M=P(z)$ and $x=z_0$.
\end{proof}

\begin{theorem}\label{thm:regular-minimum}
\begin{enumerate}[label=(\alph*)]
\item If $\card G>0$, then $b(G)$ is the least element of $\Ur G$.
\item Let $k\in\N$, let $x\in\Ur G$ with $x\le k$, and let $u_0,\dots,u_{k-1}$ be vertices of $G$
with $u_i\sep Gu_j$ for $i\ne j$. Then $G$ has an idempotent representation in dimension $k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) As Sylvester ranks are nonnegative, they are ranks in the sense of the algebra component of
R0453 of~\cite{clarelab2026math} (batch B0177, shipped unchanged with B0189), which states: for
every field $K$, every ring $A$ with a $K$-algebra structure and every Sylvester rank $r$ on $A$
there are a von Neumann regular ring $U$ with a $K$-algebra structure, a faithful Sylvester rank
$\sigma$ on $U$ and a $K$-algebra homomorphism $\pi\colon A\to U$ with $\sigma(\pi(T))=r(T)$ for every
matrix $T$ over $A$ of every size $m\times n$.

Let $\rho(M)/\rho(a)\in\Rs sG$. Apply the algebra component of R0453 with $K=\C$. Then $\pi(M)$ has the diagonal $\pi(a)$, zeros on
separated pairs, $\sigma(\pi(M))=\rho(M)$ and $\sigma(\pi(a))=\rho(a)>0$; write $M,a$ for the images. Choose $a'$ with $aa'a=a$ and put $e=aa'$, an idempotent. From $\sigma(aa')\le\sigma(a)$ and
$\sigma(a)=\sigma(aa'a)\le\sigma(aa')$ we get $\sigma(e)=\sigma(a)>0$. The corner $eUe$ is a ring with
unit $e$ and the $\C$-algebra structure $c\mapsto ce$; it is von Neumann regular, since $xyx=x$ for
$x\in eUe$ gives $x(eye)x=x$. On matrices over $eUe$ put $\sigma'(T)=\sigma(T)/\sigma(e)$, computed in
$U$; the axioms hold because the inclusion is additive and multiplicative and $\sigma'(e)=1$, and
$\sigma'$ is faithful because the inclusion is injective. Let $N_{vw}=eM_{vw}a'e$. Then
$N_{vv}=eaa'e=e$, $N_{vw}=0$ whenever $v\sep Gw$, and $N=\diag(e)\,M\,\diag(a'e)$, so
$\sigma'(N)\le\sigma(M)/\sigma(e)=\rho(M)/\rho(a)$. Thus every element of $\Rs sG$ is at least some
element of $\Ur G$. Conversely $\Ur G\subseteq\Rs{\mathrm{False}}G$ with $a=1$, so $b(G)$ is a lower
bound of $\Ur G$ by \cref{thm:rank-minimum}(b). Applied to $b(G)\in\Rs{\mathrm{True}}G$, the first
assertion gives $y\in\Ur G$ with $y\le b(G)$, hence $y=b(G)$.

(b) Let $x=\rho(M)$ with $R$, $\rho$, $M$ as in \cref{def:rank-sets}, and $J=(u_0,\dots,u_{k-1})$.
The submatrix $M_{JJ}$ is $I_k$, as the diagonal is $1$ and the $u_i$ are pairwise
separated. Write $A=M_{J,\cdot}$ and $B=M_{\cdot,J}$. Repeating the rows and columns $u_i$ before
all of $\nset{\card G}$ gives the matrix $\bigl(\begin{smallmatrix}I_k&A\\B&M\end{smallmatrix}\bigr)$,
and left multiplication by $\bigl(\begin{smallmatrix}1&0\\-B&1\end{smallmatrix}\bigr)$ makes it
$\bigl(\begin{smallmatrix}I_k&A\\0&M-BA\end{smallmatrix}\bigr)$. By the triangular axiom,
$\rho(I_k)=k$ and monotonicity under products and selections,
\[
k+\rho(M-BA)\le\rho(M)\le k,
\]
so $\rho(M-BA)=0$ and, by faithfulness, $M=BA$. Let $X_v\in R^{k\times1}$ be the column
$(M_{u_i v})_i$ and $Y_v\in R^{1\times k}$ the row $(M_{vu_i})_i$; then $Y_vX_w=M_{vw}$, so $Y_vX_v=1$
and $Y_vX_w=0$ whenever $v\sep Gw$. In $\Mat kR$ let
$\delta=\rho$ and $P_v=X_vY_v$. The product axioms give $\delta(ab)\le\delta(a),\delta(b)$, additivity
gives $\delta(1)=k$, and faithfulness of $\rho$ gives faithfulness of $\delta$. If $XYX=X$ for
rectangular $X,Y$, then $\rho(X)\le\rho(XY)\le\rho(X)$ and $\rho(X)\le\rho(YX)\le\rho(X)$, so
$\rho(XY)=\rho(YX)$. For idempotents $P,Q$ with $PQ=QP=0$ the matrices $(P\ Q)$ and
$\bigl(\begin{smallmatrix}P\\Q\end{smallmatrix}\bigr)$ satisfy this with products $P+Q$ and
$\diag(P,Q)$, so $\delta(P+Q)=\delta(P)+\delta(Q)$. Finally $P_v$ is idempotent as $Y_vX_v=1$,
$\delta(P_v)=\rho(Y_vX_v)=1$, and $P_vP_w=X_v(Y_vX_w)Y_w=0$ whenever $v\sep Gw$.
\end{proof}

%% file: sections/graphs.tex

This section states what a finite set of measurement rows carrying the configuration of
\cref{sec:incidence} yields, and builds the graphs $G,H$ from the rows. \Cref{sec:incidence,sec:rows}
discharge the hypotheses, and \cref{sec:packing} completes the proof and derives the main
theorems. The five axis rows serve twice: on $G$ they bring \cref{prop:exceptional} to bear and force
a rate above five, on $H$ they are an independent set on which a fit through five coordinates is
sharp.

\begin{lemma}\label{lem:construction}
Let $p,q\in\N$ and let $s$ be a finite set of rows (\cref{def:row}) with $\card s\le p+1$ and excess
$e$ with $e+p+1\le q$. Let $x\in s$ have four outcomes, let every other row of $s$ be projective,
let $s$ contain the axis rows $a_0,\dots,a_4$ of \cref{def:row}, and let $s$ with the relation of disjointness carry a configuration
(\cref{sec:incidence}) for some set $J$.
\begin{enumerate}[label=(\alph*)]
\item There are graphs $G,H$ with $\card G=p+1$ and $\card H=q$ such that $\Ffour GH$, $5<c(G)$,
$G\coh\ras H$, $G\ncoh\rqu H$, $5<b(G)\le f(G)$, $f(H)=h(H)=\al{}(H)=5$, and
$(f(G)/5)^\ell\le j$ for all $\ell,j\in\N$ with $G^\ell\coh\rI H^\ell\sprod\Ed j$.
\item There is a graph $L$ with $\card L=q$ such that $\Ffour{\Ed{p+1}}L$,
$\al\rME(L)=\al\ras(L)=f(L)=p+1$, $\al\rqu(L)=\al\rqc(L)=p$ and $p\le\ptr(L)<p+1$, and there are
graphs $G,H$ with $\card G=p+1$, $\card H=q$, $\Ffour GH$, $h(H)=5<c(G)$ and $\ptr(L)\le p+5/c(G)$.
\end{enumerate}
\end{lemma}

\subsection*{The construction}

Let $p,q,s,e,x,J$ be as in \cref{lem:construction}, $n_r$ the number of outcomes of $r\in s$, and
$a_i$ the axis row with the single effect $I_6$ and vectors $e_i,e_i\in\C^5$. The four effects of
$x$ are nonzero with $E^2=\frac34E$. Add $p+1-\card s$ new rows, indexed apart from $s$, each with
the single effect $I_6$, and $q-(e+p+1)$ new outcomes of $x$ with effect $0$; as
$\sum_{r\in s}n_r=e+\card s$, there are then $p+1$ rows and $q$ outcomes. Assign $(e_0,e_0)$ to every
newly added outcome, including the sole outcome of each new row. Let $V$ be the $p+1$ row indices
and $N$ the $q$ outcomes; $y\in N$ carries a positive semidefinite $E_y\in\Mat6\C$, vectors
$X_y,Y_y\in\C^5$ with $X_y\cdot Y_y\ne0$ (bilinear product), and its row $\lambda(y)\in V$. The
effects of a row sum to $I_6$, those off $x$ are idempotent, and the nonzero ones of $x$ are its
four original effects; as added outcomes of $x$ have effect $0$, disjoint rows of $s$ stay disjoint.

Let $G$ be the graph on $V$ in which $v\sep Gw$ if and only if $v\ne w$ and
$X_y\cdot Y_z=X_z\cdot Y_y=0$ whenever $\lambda(y)=v$, $\lambda(z)=w$ and $E_yE_z\ne0$ (a symmetric
condition, as $E_zE_y=(E_yE_z)^*$). Let $H$ be the graph on $N$ with
\begin{equation}\label{eq:pairing-relation}
y\cf Hz\iff y=z\ \text{ or }\ X_y\cdot Y_z\ne0\ \text{ or }\ X_z\cdot Y_y\ne0 ,
\end{equation}
and for $v\in V$, $y\in N$ put
\begin{equation}\label{eq:labelling}
P_{vy}=E_y\ \text{ if }\lambda(y)=v,\qquad P_{vy}=0\ \text{ otherwise};\qquad
P_{vy}\ne0\Rightarrow\lambda(y)=v .
\end{equation}
So $\card G=p+1$, $\card H=q$, and disjoint rows of $s$, being distinct (\cref{lem:row-calculus}),
are separated in $G$; so are any two names of the configuration that are required to be disjoint.

The family~\eqref{eq:labelling} is a measurement family from $G$ to $H$ in dimension $6$: its entries
are positive semidefinite, its row sums are $I_6$, and if $v\sep Gw$, $y\cf Hz$ and $P_{vy}P_{wz}\ne0$,
then $\lambda(y)=v$, $\lambda(z)=w$, $E_yE_z\ne0$, so both pairings vanish and~\eqref{eq:pairing-relation}
forces $y=z$, hence $v=w$, which is absurd. Its entries off row $x$ are idempotent and its nonzero
entries in row $x$ are the four effects with $P^2=\frac34P$. Hence $\Ffour GH$, with the support in
the fibres of $\lambda$.

With $U_y=(X_y\cdot Y_y)^{-1}X_y$, the matrix $(U_y\cdot Y_z)_{y,z}$ has unit diagonal, vanishes on
separated pairs of $H$ and factors through $\C^5$; so $h(H)\le5$. If $b_i$ is the outcome of $a_i$,
then $X_{b_i}\cdot Y_{b_j}=e_i\cdot e_j=0$ for $i\ne j$, so $b_i\ne b_j$ and $b_i\sep Hb_j$; thus
$\Ed5\coh\rcl H$. The proof of \cref{lem:construction} is completed in \cref{sec:packing}.

%% file: sections/incidence.tex

This section shows that one finite list of disjointness requirements has no solution by
idempotents of dimension one (\cref{prop:exceptional}). We work in a complex algebra carrying a
dimension function normalised by $\delta(1)=5$. \Cref{sec:rows} satisfies the same list by
six-dimensional measurements with one row of four effects, \cref{lem:construction} turns the two
facts into graphs and \cref{sec:packing} combines them with \cref{thm:regular-minimum}. The
requirements make the five axes into coordinates: the columns $x_i$ and rows $y_i$ of the first
four axes resolve an idempotent of dimension four, and the fifth
axis $x_4y_4$ is the rest of the identity. A point $X$ disjoint from the fifth axis is therefore
determined by its products with the first four, and four neighbour points $Z_i$ disjoint from $X$
force each product $Xw_i$ with a suitable column $w_i$ to factor through a ray of a tetrahedron in
three coordinates of total dimension one. No involution is assumed, so the column and row arguments
must be established separately; every test is imposed on both sides, and only the column
factorisation and the row factorisation together put $X$ through an idempotent of dimension
$\frac13$.

\begin{definition}\label{def:configuration}
Let $R$ be a ring and $\delta$ a dimension function on $R$ (\cref{def:rank-sets}). An idempotent $P$ \emph{carries} $(A,B)$ if $PA=A$
and $BP=B$; the column $A$ and the row $B$ are arbitrary elements of $R$. Let $\iota$ be a set of
\emph{names} with a relation $D$ (\emph{required disjointness}). A \emph{representation} of
$(\iota,D)$ in $R$ with dimension function $\delta$ is a family of idempotents $P_v$, $v\in\iota$,
with $\delta(1)=5$, $\delta(P_v)=1$ for all $v$, and $P_vP_w=P_wP_v=0$ whenever $D(v,w)$. A
\emph{context} is a family $(v_o)$ of names indexed by $o\in\{+,-\}^2$; for $o=(o_1,o_2)$ put
$o_3=o_1o_2$. A \emph{square triple} $(a,b,s)$ consists of a name $F$ and contexts
$r_0,r_1,r_2$ (rows) and $q_0,q_1,q_2$ (columns) such that:
\begin{enumerate}[label=(S\arabic*)]
\item $r_0(+,+)=a$, $r_0(-,+)=b$ and $q_1(+,+)=s$;
\item $D(v_o,v_{o'})$ for $o\ne o'$ in each context $(v_o)$, and $D(F,v_o)$ for all its members;
\item $D(r_i(o),q_j(o'))$ whenever the reading $o_{j+1}$ of $r_i(o)$ at the cell $(i,j)$ differs
from the reading $o'_{i+1}$ of $q_j(o')$, except that at the cell $(2,2)$ the column $q_2$ reads
$-o'_3$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:square}
Let $R$ be a complex algebra with a dimension function $\delta$, let $P$ be a representation of
$(\iota,D)$ and let $(a,b,s)$ be a square triple. There are $X,Y\in R$ with
\[
P_aX=X,\quad XP_b=X,\quad P_bY=Y,\quad YP_a=Y,\quad XY=P_a,\quad YX=P_b,\quad
(X+P_b)(Y+P_b)=2P_s .
\]
\end{lemma}

\begin{proof}
Put $L=1-P_F$. The four members of a context together with $F$ are pairwise annihilating
idempotents of dimension one, so their sum is an idempotent of dimension $5=\delta(1)$. If $e\le e'$
are idempotents ($ee'=e'e=e$) of equal dimension, then $e'-e$ is an idempotent annihilating $e$ on
both sides with $\delta(e'-e)=0$, so $e=e'$. Hence every context sums to $L$. For a context $r$ and
a set $f$ of indices put $r_f=\sum_{o\in f}P_{r(o)}$ and $\sigma(r,f)=1-2r_f$. Then
$\sigma(r,f)\sigma(r,g)=\sigma(r,f\triangle g)$, $\sigma(r,f)^2=1$, and $\sigma(r,f)$ commutes
with $L$. If two contexts $r,q$ have $P_{r(o)}P_{q(o')}=0$ whenever $o\in f$ and $o'\notin g$ or
$o\notin f$ and $o'\in g$, then $r_f=r_fL=\sum_{o\in f,\,o'\in g}P_{r(o)}P_{q(o')}=Lq_g=q_g$. The cross
requirements give this for the sets of negative readings at each cell, so each cell $(i,j)$ has
one sign $c_{ij}$, read from the row or from the column. In row order write
$A,B,C;D,E,F';G,H,I$ for the signs $c_{ij}$. The rows give $C=AB$, $F'=DE$, $I=GH$, the first two
columns give $G=DA$, $H=EB$, and the last column gives $I=\Omega F'C$ with $\Omega=1-2L$, because it reads
$-o'_3$ and replacing a set by its complement multiplies the sign by $\sigma(q_2,\text{all})=\Omega$.
Hence $DEAB=F'C=\Omega I=\Omega DAEB=D\Omega AEB$, and cancelling $D$ and $B$, which square to $1$, gives
$EA=\Omega AE$, that is $AE=\Omega EA$.

Recall $r_0(+,+)=a$ and $r_0(-,+)=b$. Then $P_a+P_b$ is the part of $r_0$ with second reading
$+$, which equals the part $P_s+P_{q_1(+,-)}$ of $q_1$ with first reading $+$; as $E$ is also the
sign of $q_1$ for its second reading, $E$ commutes with $P_a+P_b$ and
$E(P_a+P_b)=P_s-P_{q_1(+,-)}$, so $2P_s=P_a+P_b+E(P_a+P_b)$. Moreover $A(P_a+P_b)=P_a-P_b$.
Multiplying $AE=\Omega EA$ on the right by $P_a+P_b$ and using $L(P_a-P_b)=P_a-P_b$ gives
$(P_a-P_b)E=-E(P_a-P_b)$. Adding this to $(P_a+P_b)E=E(P_a+P_b)$ gives $2P_aE=2EP_b$, so
$P_aE=EP_b$ and, as $E^2=1$, $EP_a=P_bE$, $EP_aE=P_b$ and $EP_bE=P_a$. Put $X=EP_b$ and $Y=EP_a$. Then $XY=EP_bEP_a=P_a$,
$YX=P_b$, $P_aX=P_aEP_b=EP_bP_b=X$ by $P_aE=EP_b$, and similarly for the other three one-sided
identities, while $(X+P_b)(Y+P_b)=XY+P_bY+XP_b+P_b=P_a+EP_a+EP_b+P_b=2P_s$.
\end{proof}

The next lemma turns squares into a frame of columns and rows, and gives the two facts behind
every incidence argument below: a point of the right dimension through which a column factors
contains it, and a column in the span of a line is a combination of two columns of the line.

\begin{lemma}\label{lem:frame}
Let $\delta$ be a dimension function on a ring $R$.
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be a complex algebra and $P$ a representation of $(\iota,D)$.
Let $J$ be a set, $o\in J$ and $a_i,s_i\in\iota$ ($i\in J$) with $D(a_i,a_j)$ for $i\ne j$ and a
square triple $(a_i,a_o,s_i)$ for every $i\ne o$, and put $K=P_{a_o}$. There are
$x_i,y_i\in R$ with $x_iK=x_i$, $Ky_i=y_i$, $x_iy_i=P_{a_i}$, $y_ix_i=K$ for all $i$,
$x_o=y_o=K$, and $P_{s_i}$ carries $(x_i+K,y_i+K)$ for $i\ne o$.
\item If $P$ is a representation and $a_0,\dots,a_4\in\iota$ satisfy
$D(a_i,a_j)$ for $i\ne j$, then $\sum_iP_{a_i}=1$.
\item Let $E,K,A,U\in R$, $E^2=E$, $\delta(E)=\delta(K)$, $AK=A$, $UA=K$,
and $Aw=E$ for some $w$. Then $EA=A$.
\item Let $K,T,N,A,B,U,V,Z\in R$ with $T^2=T$, $N^2=N$, $TN=NT=N$,
$\delta(T)=3\delta(K)$, $\delta(N)=\delta(K)$, $AK=A$, $BK=B$, $UA=VB=K$, $VA=0$, $TA=A$,
$TB=B$, $TZ=Z$ and $NA=NB=NZ=0$. Then $Au+Bv=Z$ for some $u,v\in R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $x_o=y_o=K$, and for $i\ne o$ let $x_i=X$, $y_i=Y$ be given by
\cref{lem:square} for $(a_i,a_o,s_i)$; four of its identities are the stated ones. As
$KP_{a_i}=P_{a_i}K=0$, we get $KX=KP_{a_i}X=0$ and $YK=0$, so $(Y+K)(X+K)=YX+K=2K$. Hence
$2P_{s_i}(X+K)=(X+K)(Y+K)(X+K)=2(X+K)K=2(X+K)$, and similarly $(Y+K)P_{s_i}=Y+K$ after halving.

(b) The sum is an idempotent of dimension $5=\delta(1)$, hence equal to $1$ by the
argument at the start of the proof of \cref{lem:square}.

(c) First, if $E,e$ are idempotents with $eE=E$ and $\delta(E)=\delta(e)$, then
$Ee=e$: since $EeE=E$, the element $Ee$ is an idempotent with $e(Ee)=(Ee)e=Ee$ and
$\delta(Ee)=\delta(eE)=\delta(e)$, so $e-Ee$ is an idempotent of dimension zero. Now $e=AU$
satisfies $eA=AK=A$, so $e^2=e$; moreover $eE=AUAw=E$ and $\delta(e)=\delta(UA)=\delta(K)$.
Hence $Ee=e$ and $EA=EeA=eA=A$.

(d) Replace $U$ by $U'=U-UBV$, so that $U'A=K$ and $U'B=0$. Then $e=AU'+BV$ is an
idempotent of dimension $\delta(U'A)+\delta(VB)=2\delta(K)$, and $L=T-N$ is an idempotent with
$\delta(L)=\delta(T)-\delta(N)=2\delta(K)$ and $LA=A$, $LB=B$, hence $Le=e$. By the first step
of (c), $eL=L$, and since $LZ=Z$ we get $Z=eZ=A(U'Z)+B(VZ)$.
\end{proof}

The next two lemmas carry out arithmetic in three coordinates. Let $\delta$ be a dimension function
on a ring $R$ and $K\in R$. A \emph{triad} for $K$ consists of elements $x,y,z,a,b,c\in R$ with $xK=x$, $yK=y$,
$zK=z$, $ax=by=cz=K$ and $ay=az=bx=bz=cx=cy=0$. For a triad put $T_0=xa+yb+zc$,
$\operatorname{col}(X,Y)=xX+yY+z$ and $\operatorname{dir}(W)=xW-y$. An element $X$ is a
\emph{coordinate} for $K$ if $KX=X=XK$, and a \emph{point} for $K$ if $X^2=X$ and
$\delta(X)=\delta(K)$; in \cref{lem:axes,lem:transport} coordinates and points are for $K$. An
element $P$ is \emph{collinear} with $A,B\in R$ if $T_0P=P$ and some point $N$ with $T_0N=N=NT_0$
has $NA=NB=NP=0$.

\begin{lemma}\label{lem:axes}
Let $x,y,z,a,b,c$ be a triad for $K$, let $X,Y,W$ be coordinates and $P\in R$.
\begin{enumerate}[label=(\alph*)]
\item If $P$ is collinear with $\operatorname{col}(X,0)$ and $y$, then $aP=X\,cP$; if $P$ is
collinear with $\operatorname{col}(0,Y)$ and $x$, then $bP=Y\,cP$; if both hold and $P$ is a point,
then $P\operatorname{col}(X,Y)=\operatorname{col}(X,Y)$.
\item If $P$ is collinear with $\operatorname{col}(X,0)$ and $y$ and
$P\operatorname{col}(Y,0)=\operatorname{col}(Y,0)$, then $X=Y$.
\item If $P$ is a point collinear with $\operatorname{col}(X,0)$ and $\operatorname{col}(0,K)$ and
$cP=0$, then $P\operatorname{dir}(X)=\operatorname{dir}(X)$.
\item If $P$ is collinear with $\operatorname{dir}(W)$ and $\operatorname{col}(X,Y)$, then
$aP+W\,bP=(X+WY)\,cP$; if moreover $P$ is a point and $bP=0$, then
$P\operatorname{col}(X+WY,0)=\operatorname{col}(X+WY,0)$.
\item If $P$ is a point collinear with $\operatorname{dir}(K)$ and $\operatorname{col}(X,0)$ and
$aP=0$, then $P\operatorname{col}(0,X)=\operatorname{col}(0,X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $\operatorname{col}(X,Y)K=\operatorname{col}(X,Y)$, $\operatorname{dir}(W)K=\operatorname{dir}(W)$,
both are fixed by $T_0$ on the left, and $a\operatorname{col}(X,Y)=X$, $b\operatorname{col}(X,Y)=Y$,
$c\operatorname{col}(X,Y)=K$, $a\operatorname{dir}(W)=W$, $b\operatorname{dir}(W)=-K$,
$c\operatorname{dir}(W)=0$. The idempotents $xa,yb,zc$ annihilate each other and have dimension
$\delta(ax)=\delta(K)$ and so on by cyclicity, so $T_0^2=T_0$ and $\delta(T_0)=3\delta(K)$. Hence if $P$
is collinear with $A,B$, where $AK=A$, $BK=B$, $T_0A=A$, $T_0B=B$ and $UA=K=VB$, $VA=0$ for some
$U,V$, then $P=Au+Bv$ for some $u,v\in R$ by \cref{lem:frame}(d). The retractions used below are
$U=c$ for $A=\operatorname{col}(X,0)$ with $V=b$ for $B=y$ or $B=\operatorname{col}(0,K)$, $U=c$ for
$A=\operatorname{col}(0,Y)$ with $V=a$ for $B=x$, and $U=-b$ for $A=\operatorname{dir}(W)$ with $V=c$
for $B=\operatorname{col}(X,Y)$. Finally, if $P$ is a point with $T_0P=P$, $aP=X\,cP$ and $bP=Y\,cP$,
then $\operatorname{col}(X,Y)\,cP=xaP+ybP+zcP=T_0P=P$ and $c\operatorname{col}(X,Y)=K$, so
$P\operatorname{col}(X,Y)=\operatorname{col}(X,Y)$ by \cref{lem:frame}(c).

(a) From $P=\operatorname{col}(X,0)u+yv$ we get $aP=Xu$ and $cP=Ku$, so $aP=XKu=X\,cP$. The
second assertion is symmetric, and the third follows from the last remark.

(b) Multiplying $aP=X\,cP$ on the right by $\operatorname{col}(Y,0)$ gives
$Y=a\operatorname{col}(Y,0)=X\,c\operatorname{col}(Y,0)=XK=X$.

(c) Write $P=\operatorname{col}(X,0)u+\operatorname{col}(0,K)v$. Then $0=cP=Ku+Kv$, so, as $z=zK$,
$P=xXu+yKv+z(Ku+Kv)=xXu-yKu=\operatorname{dir}(X)Ku$; since $-b\operatorname{dir}(X)=K$,
\cref{lem:frame}(c) gives $P\operatorname{dir}(X)=\operatorname{dir}(X)$.

(d) Write $P=\operatorname{dir}(W)v+\operatorname{col}(X,Y)u$. Multiplication by $c,a,b$ gives
$cP=Ku$, $aP=Wv+Xu$ and $bP=-Kv+Yu$. Eliminating $v$ with $WK=W$ gives
$aP+W\,bP=Xu+WYu=(X+WY)\,cP$. If moreover $bP=0$, then $aP=(X+WY)\,cP$ and $bP=0\cdot cP$, and the
last remark applies.

(e) By (d) with $W=K$ and $Y=0$, $K\,bP=X\,cP$, as $aP=0$. Since $P=\operatorname{dir}(K)v+
\operatorname{col}(X,0)u$, $bP=-Kv$, so $K\,bP=bP$. Thus $aP=0\cdot cP$ and $bP=X\,cP$, and the last
remark gives $P\operatorname{col}(0,X)=\operatorname{col}(0,X)$.
\end{proof}

\begin{lemma}\label{lem:transport}
Let $x,y,z,a,b,c$ be a triad for $K$, let $N$ and $P$ be points with $T_0N=N=NT_0$, $T_0P=P$, $aP=0$,
$NP=0$ and $N(x-z)=0$, and let $A,U\in R$ with $AK=A$, $UA=K$, $T_0A=A$, $cA=0$ and $NA=0$. Then
$PC=C$ for $C=A-(x-z)aA$.
\end{lemma}

\begin{proof}
Put $B=x-z$. Then $BK=B$, $T_0B=B$, $aB=K$ and $-cB=K$, while $-cA=0$, so \cref{lem:frame}(d) gives
$P=Au+Bv$. From $aP=0$ we get $aAu+Kv=0$, hence $Bv=BKv=-B\,aAu$ and $P=Cu$. Moreover $CK=C$ and,
as $-cC=-K\,aA$, $C-B(-cC)=A$, so $(U-UB(-c))C=UA=K$. \Cref{lem:frame}(c) gives $PC=C$.
\end{proof}

The last two lemmas exclude a point disjoint from four neighbour points. In the next lemma let $R$
be a complex algebra with a dimension function $\delta$ such that $\delta(ab)\le\delta(a)$ and
$\delta(ab)\le\delta(b)$ for all $a,b\in R$, and let $K\in R$ with $\delta(1)=5\delta(K)$.
A \emph{coordinate frame} for $K$ consists of columns $x_0,\dots,x_4\in R$ and rows $y_0,\dots,y_4\in R$ with
$x_iK=x_i$, $Ky_i=y_i$, $y_ix_j=\delta_{ij}K$ for all $i,j\in\nset5$ and $\sum_{i\in\nset5}x_iy_i=1$.

\begin{lemma}\label{lem:exceptional-point}
Let $x_i,y_i$ be a coordinate frame for $K$, and let $u_0,u_1,u_2,v_0,v_1,v_2$ be a triad for some
$M\in R$ (columns $u_j$, rows $v_j$) with $\sum_ju_jv_j=K$. Put $(\epsilon_i)_{i\in\nset4}=(1,1,-1,-1)$
and $(\epsilon'_i)_{i\in\nset4}=(1,-1,1,-1)$. For $i\in\nset4$ let $\Pi_i$ be a coordinate for $K$
and a point for $M$, and let $V_i,W_i\in R$ with $V_i\Pi_i=\Pi_iV_i=W_i\Pi_i=\Pi_iW_i=0$,
$V_i(u_0-\epsilon_iu_1)=u_0-\epsilon_iu_1$, $(v_0-\epsilon_iv_1)V_i=v_0-\epsilon_iv_1$,
$W_i(u_0-\epsilon'_iu_2)=u_0-\epsilon'_iu_2$ and $(v_0-\epsilon'_iv_2)W_i=v_0-\epsilon'_iv_2$.
Let $Z_0,\dots,Z_3$ be points for $K$, $k\colon\nset4\to\nset4$ with $k_i\ne i$, and $U$ a
coordinate for $K$ with $U^2+K=6U$, such that for all $i\in\nset4$:
\begin{enumerate}[label=(N\arabic*)]
\item $(y_j-c_{ij}y_{k_i})Z_i=0=Z_i(x_j-x_{k_i}c'_{ij})$ for all $j\in\nset4\setminus\{k_i\}$, where
$c_{ii}=2U-13K$, $c'_{ii}=-2U-K$ and $c_{ij}=c'_{ij}=K$ for $j\ne i$;
\item $(\Pi_iy_{k_i}+(K-\Pi_i)y_4)Z_i=0=Z_i(x_{k_i}\Pi_i+x_4(K-\Pi_i))$.
\end{enumerate}
If $X\in R$ is an idempotent with $Xx_4=0$, $y_4X=0$ and $XZ_i=Z_iX=0$ for all $i$, then
$\delta(X)\le\delta(K)/3$.
\end{lemma}

\begin{proof}
The $u_jv_j$ are pairwise annihilating idempotents of dimension $\delta(v_ju_j)=\delta(M)$ with sum
$K$, so $\delta(K)=3\delta(M)$. Fix $i$ and write $\Pi=\Pi_i$. From
$(v_0-\epsilon_iv_1)\Pi=(v_0-\epsilon_iv_1)V_i\Pi=0$, $(v_0-\epsilon'_iv_2)\Pi=0$ and
$\Pi(u_0-\epsilon_iu_1)=\Pi(u_0-\epsilon'_iu_2)=0$ we get $\Pi=K\Pi=\tau_iv_0\Pi$ and
$\Pi=\Pi K=\Pi u_0\hat\tau_i$ with $\tau_i=u_0+\epsilon_iu_1+\epsilon'_iu_2$ and
$\hat\tau_i=v_0+\epsilon_iv_1+\epsilon'_iv_2$. As $\tau_iM=\tau_i$, $v_0\tau_i=M$ and
$\delta(\Pi)=\delta(M)$, \cref{lem:frame}(c) gives $\Pi\tau_i=\tau_i$. Hence $\Pi=\tau_i\lambda\hat\tau_i$
with $\lambda=v_0\Pi u_0$, where $M\lambda=\lambda$ since $v_0\Pi=v_0\tau_iv_0\Pi=Mv_0\Pi$, and
$\hat\tau_i\tau_i=3M$; multiplying $\tau_i=\Pi\tau_i=3\tau_i\lambda$ on the left by $v_0$ gives
$\lambda=\frac13M$. Let
\[
T=\begin{pmatrix}1&1&1\\-1&-1&1\\-1&1&-1\\1&-1&-1\end{pmatrix},
\]
so that $\epsilon_i=T_{i0}T_{i1}$ and $\epsilon'_i=T_{i0}T_{i2}$. With $t_i=T_{i0}\tau_i$ and
$\hat t_i=T_{i0}\hat\tau_i$ this gives
\begin{equation}\label{eq:tetrahedron}
3\Pi_i=t_i\hat t_i,\qquad t_i=\sum_jT_{ij}u_j,\quad \hat t_i=\sum_jT_{ij}v_j,\qquad
\hat t_it_{i'}=(TT\tp)_{ii'}M,
\end{equation}
where $(TT\tp)_{ii'}$ is $3$ for $i=i'$ and $-1$ otherwise.

Put $\mu=2U-14K$ and $\nu=-2U-2K$, so that $\mu+\nu=-16K$ and $\nu\mu=32K$ by $U^2=6U-K$, and
\[
w_i=\sum_{j<4}x_j+x_i\mu,\qquad r_i=\sum_{j<4}y_j+\nu y_i .
\]
Then $r_iw_{i'}=4K+\mu+\nu+\delta_{ii'}\nu\mu$ is $20K$ for $i=i'$ and $-12K$ otherwise,
$y_4w_i=0$ and $r_ix_4=0$. By (N1), $y_jZ_i=y_{k_i}Z_i+\delta_{ij}\mu y_{k_i}Z_i$ for all $j<4$, so
$\sum_{j<5}x_jy_j=1$ gives $Z_i=w_i(y_{k_i}Z_i)+x_4(y_4Z_i)$, and likewise
$Z_i=(Z_ix_{k_i})r_i+(Z_ix_4)y_4$. With $\zeta_i=y_{k_i}Z_i$ and $\zeta'_i=y_4Z_i$, (N2) reads
$\Pi_i\zeta_i+(K-\Pi_i)\zeta'_i=0$; multiplying by $\Pi_i$ gives $\Pi_i\zeta_i=0$, hence
$\Pi_i\zeta'_i=\zeta'_i$. So $W=w_i(K-\Pi_i)+x_4\Pi_i$ satisfies $(y_{k_i}+y_4)W=K$ and
$W(\zeta_i+\zeta'_i)=Z_i$, whence $Z_iW=W$ by \cref{lem:frame}(c), and $XW=XZ_iW=0$ gives
$Xw_i=Xw_i\Pi_i$. Dually $r_iX=\Pi_ir_iX$. By \eqref{eq:tetrahedron}, $Xw_i=\chi_i\hat t_i$ and
$r_iX=t_i\chi'_i$ with $\chi_i=\frac13Xw_it_i$ and $\chi'_i=\frac13\hat t_ir_iX$.

Let $N$ be the $4\times4$ matrix with diagonal entries $\frac1{128}$ and off-diagonal entries
$-\frac3{128}$; it inverts the matrix with diagonal $20$ and off-diagonal $-12$, so
$q_i=\sum_{i'}N_{ii'}r_{i'}$ satisfy $q_iw_{i'}=\delta_{ii'}K$. The $w_iq_i$ are pairwise
annihilating idempotents of dimension $\delta(K)$ that annihilate $x_4y_4$ on both sides, and
$\delta(1)=4\delta(K)+\delta(x_4y_4)$, so $\sum_iw_iq_i+x_4y_4=1$ as in \cref{lem:frame}(b).
Since $N_{ii'}(TT\tp)_{ii'}=\frac3{128}$ for all $i,i'$,
\[
X=X\Big(\sum_iw_iq_i+x_4y_4\Big)X=\sum_{i,i'}\chi_i\hat t_iN_{ii'}t_{i'}\chi'_{i'}
=\frac3{128}\Big(\sum_i\chi_i\Big)M\Big(\sum_{i'}\chi'_{i'}\Big),
\]
and the two product bounds give $\delta(X)\le\delta(M)=\delta(K)/3$.
\end{proof}

We now describe the configuration. Fix $(\iota,D)$. A \emph{plane configuration} consists of names
$a_0,\dots,a_4$ (the \emph{axes}) with $D(a_i,a_j)$ for $i\ne j$ and names $\omega$ (the
\emph{direction}) and $\eta$ (the \emph{unit}). A name $v$ lies \emph{on the axes} $S\subseteq\nset5$
if $D(a_i,v)$ for all $i\notin S$. For distinct $i,j,k$ a name $w$ lies \emph{on the line} through
$u,v$ in the axes $i,j,k$ if $w$ and some name $n$ lie on the axes $\{i,j,k\}$ and $D(n,u)$,
$D(n,v)$, $D(n,w)$; for the axes $0,1,2$ we write $w\in\ell(u,v)$. \emph{Frame data} are names
$a^+_i$, $i\in\nset5$, with a square triple $(a_i,a_2,a^+_i)$ for $i\ne2$, $a^+_1=\eta$,
$\omega\in\ell(a^+_0,\eta)$ and $D(a_2,\omega)$. Given them, the \emph{directions} form the least set
of quadruples $(i,j,\epsilon,v)$ with $i,j\in\nset5$ and $\epsilon=\pm$ containing
$(i,2,+,a^+_i)$ for $i\ne2$, containing $(j,i,\epsilon,v)$ with $(i,j,\epsilon,v)$, containing
$(i,j,-\epsilon,w)$ whenever $i\ne j$, $(i,j,\epsilon,v)$ is a direction, $w$ lies on the axes
$\{i,j\}$ and $D(v,w)$, and containing $(i,j,-,v)$ whenever $i,j,2$ are distinct, $v$ lies on the
line through $a^+_i,a^+_j$ in the axes $i,j,2$ and $D(a_2,v)$. The \emph{axis changes} form the least
reflexive transitive relation $(i,j,v)\to(k,l,w)$ that contains $(j,i,v)\to(l,k,w)$ with
$(i,j,v)\to(k,l,w)$, and contains $(i,j,v)\to(k,j,w)$ whenever $i,j,k$ are distinct,
$(i,k,-,n)$ is a direction, $w$ lies on the line through $v,n$ in the axes $i,j,k$, and
$D(a_i,w)$. A \emph{neighbour test} $(i,j;v,w)$, $i\ne j$, is a name on the axes $\{i,j\}$ in
relation $D$ with $v$ and with $w$.

Expressions over a set of inputs are built from the inputs by $+$ and $\cdot$; the \emph{reverse}
$\alpha^{\mathrm r}$ of $\alpha$ reverses every product. Given names of the inputs, names
\emph{represent} expressions: the name of an input represents it; if $A,B$ represent
$\alpha,\beta$ and $Y\in\ell(\omega,B)$ with $D(a_0,Y)$, then $M$ represents $\alpha+\beta$ if
some $T\in\ell(A,a_1)\cap\ell(Y,a_0)$ has $M\in\ell(\omega,T)$ and $D(a_1,M)$, and $M$ represents
$\alpha\beta$ if some $T\in\ell(A,\eta)$ with $D(a_2,T)$ has $M\in\ell(T,Y)$ and $D(a_1,M)$. An
equation $\alpha=\beta$ is \emph{imposed} if some names $A,B$ representing $\alpha,\beta$ have
$B\in\ell(A,a_1)$. An \emph{equation system} with variables in $V$ consists of frame data, a name
$m$ on the axes $\{0,2\}$ with $D(m,a^+_0)$, and names $v_j$ with a square triple
$(a_0,a_2,v_j)$, $j\in V$; its inputs are $0,1,-1$ and the variables, named $a_2,a^+_0,m,v_j$. We
write $1\cdot\alpha=\alpha$, $(n+1)\cdot\alpha=\alpha+n\cdot\alpha$ for $n\ge1$.

Let $V=J\sqcup\{\star\}$, write $\sigma_j$ for $j\in J$ and $\upsilon=\star$, and put
$\langle j\rangle=1+(-1)\sigma_j$, $[jkl]=(\sigma_j\sigma_k)\sigma_l$. The \emph{zero product}
$(j,k)$ is the equation $\langle j\rangle\langle k\rangle=0$; the \emph{split} $(j,k;l)$ is the
zero products $(j,k),(k,j)$ with $\langle j\rangle+\langle k\rangle=\langle l\rangle$; the
\emph{commutation} $(j,k)$ is $\sigma_j\sigma_k=\sigma_k\sigma_j$. The \emph{square equations}
$(p,a,e,l)$ are, for some $b,c,d,f,g,h,i\in J$, the split $(p,a;l)$,
$[abc]=[def]=[ghi]=[adg]=[beh]=1$, $[cfi]=\sigma_l$, the commutations
$(a,d),(b,e),(c,f),(l,d),(l,e)$ and $(1+\sigma_l)\sigma_e=1+\sigma_l$. For $\rho\colon\nset4\to J$
the \emph{tetrahedron equations} are, for some $a,b,e,s,u,v,w,l,m\in J$, the square equations
$(a,b,s,l)$ and $(a,e,v,m)$, the splits $(u,s;l)$ and $(w,v;m)$,
$(\langle a\rangle+\langle b\rangle)+\langle e\rangle=1+1$, the zero products $(b,e),(e,b)$, and
for each $i\in\nset4$ the square equations $(\rho_i,\phi_i,r,h)$ for some $r,h$ and the zero
products $(\psi_i,\rho_i),(\rho_i,\psi_i)$, where $(\phi_i)_i=(s,s,u,u)$ and
$(\psi_i)_i=(v,w,v,w)$. A \emph{complement direction} of $j\in J$ is a name $u$ with names
$a',b',u',t$ such that $a'$ represents $\langle j\rangle$, $b'$ represents $1+\sigma_j$,
$(0,2,b')\to(1,2,u')$, $t\in\ell(a',a_1)\cap\ell(u',a_0)$, $u\in\ell(a_2,t)$ and $D(a_2,u)$.

A \emph{configuration} consists of a plane configuration, an equation system with variables in
$J\sqcup\{\star\}$ imposing $\sigma_j\sigma_j=1$ for all $j\in J$ and
$\upsilon\upsilon+1=(6\cdot1)\upsilon$, a map $\rho\colon\nset4\to J$ whose tetrahedron equations
are imposed, a map $k\colon\nset4\to\nset4$ with $k_i\ne i$, a name $c$ representing
$\kappa=(2\cdot1)\upsilon+13\cdot(-1)$, and names $z_0,\dots,z_3,x$ with $D(a_4,x)$ and
$D(x,z_i)$, such that for every $i\in\nset4$:
\begin{enumerate}[label=(C\arabic*)]
\item some $v$ has $(0,2,c)\to(i,k_i,v)$ and a neighbour test $(i,k_i;v,z_i)$;
\item for every $j\in\nset4\setminus\{i,k_i\}$ some direction $(j,k_i,+,v)$ has a neighbour
test $(j,k_i;v,z_i)$;
\item some complement direction $u$ of $\rho_i$ and some $v$ have
$(0,1,u)\to(k_i,4,v)$ and $D(v,z_i)$.
\end{enumerate}

Let $R$ be a complex algebra and $K\in R$. An \emph{assignment} in $K$ of an equation system with
variables $J\sqcup\{\star\}$ consists of maps $\xi,\xi'$ from the variables to $R$ and elements
$p_j\in R$, $j\in J$, such that $K\xi_v=\xi_v=\xi_vK$, $K\xi'_v=\xi'_v=\xi'_vK$ and
$\xi_v\xi'_v=\xi'_v\xi_v=K$ for every variable $v$; $p_j^2=p_j$, $Kp_j=p_j=p_jK$,
$\xi_{\sigma_j}=\xi'_{\sigma_j}=K-2p_j$ and $\xi_{\sigma_j}^2=K$ for $j\in J$;
$\xi_\upsilon^2+K=6\xi_\upsilon$ and $\xi'_\upsilon=6K-\xi_\upsilon$; and every imposed equation
$\alpha=\beta$ has $\alpha(\xi)=\beta(\xi)$ and $\alpha^{\mathrm r}(\xi')=\beta^{\mathrm r}(\xi')$,
where the inputs $0,1,-1$ are evaluated as $0,K,-K$.

\begin{lemma}\label{lem:tetrahedron}
Let $R$, $\delta$ and $K$ be as in \cref{lem:exceptional-point} with $\delta(K)>0$, and let
$x_i,y_i$ be a coordinate frame for $K$. Let $\xi,\xi',(p_j)$ be an assignment in $K$ of an
equation system with variables $J\sqcup\{\star\}$ in which the tetrahedron equations of a map
$\rho\colon\nset4\to J$ are imposed. Let $Z_0,\dots,Z_3$ be points for $K$ and
$k\colon\nset4\to\nset4$ with $k_i\ne i$ such that (N1) holds with $U=\xi_\upsilon$ and (N2) holds
with $\Pi_i=p_{\rho_i}$. Then no point $X$ for $K$ satisfies $x_4y_4X=Xx_4y_4=0$ and
$XZ_i=Z_iX=0$ for all $i$.
\end{lemma}

\begin{proof}
Write $\theta_j=\xi_{\sigma_j}$. Both evaluations of $\langle j\rangle$ equal $2p_j$, so an imposed
zero product $(j,k)$ gives $p_jp_k=0$, an imposed split $(j,k;l)$ gives $p_j+p_k=p_l$, and the
imposed equation $(\langle a\rangle+\langle b\rangle)+\langle e\rangle=1+1$ gives $p_a+p_b+p_e=K$.

First we treat \emph{conditional squares}: let the square equations $(p',a,e,l)$ be imposed, with $b,\dots,i$ as in their definition,
and put $\pi_1=p_{p'}$, $\pi_2=p_a$, $\pi_3=p_e$ and $\pi=\pi_1+\pi_2=p_l$. Adding $1-K$ to the
signs $K-2\pi_2,\theta_b,\dots,\theta_i$ gives elements of $R$ squaring to $1$ that satisfy the
imposed products and commutations with $1$ in place of $K$, since
$(\alpha+1-K)(\beta+1-K)=\alpha\beta+1-K$ for $\alpha,\beta\in KRK$; call them $A,B,C;D,E,F';G,H,I$
in row order, as in the proof of \cref{lem:square}, and put $\Omega=1-2\pi$. The involution and
triple-product equations imply that the three entries of each row and of the first two columns
commute, so that each is the product of the other two. The last-column equation $[cfi]=\sigma_l$
and the commutation $(c,f)$ give $F'C=\Omega I$, and the commutation $(l,d)$ permits moving $\Omega$
through $D$ in the cancellation argument of that proof, which gives $AE=\Omega EA$. Hence
$EAE=\Omega A=1-2\pi_1$, that is $E\pi_2E=\pi_1$, and $E\pi_1E=\pi_2$. Moreover
$(1+\Omega)E=1+\Omega$ and the commutation $(l,e)$ give $2\pi_3=1-E=\pi-E\pi$. With $X'=E\pi_2$ and
$Y'=E\pi_1$ the identities of \cref{lem:square} hold for $(\pi_1,\pi_2,\pi-\pi_3,X',Y')$ and for
$(\pi_1,\pi_2,\pi_3,-X',-Y')$ in place of $(P_a,P_b,P_s,X,Y)$, and
$\delta(\pi_1)=\delta(\pi_2)=\delta(\pi_3)=\delta(\pi-\pi_3)$ by cyclicity, from $\pi_1=X'Y'$,
$\pi_2=Y'X'$, $\pi_1=(2\pi_1\pi_3)(\pi_3\pi_1)$, $\pi_3=(\pi_3\pi_1)(2\pi_1\pi_3)$ and the same with
$\pi-\pi_3$.

Now let $a,b,e,s,u,v,w,l,m$ be as in the imposed tetrahedron equations, and put $M=p_a$, $B=p_b$
and $C=p_e$, so that $M+B+C=K$ and $BC=CB=0$. By the first step, the square equations $(a,b,s,l)$
and $(a,e,v,m)$ with the splits $(u,s;l)$ and $(w,v;m)$ give $X_1,Y_1$ satisfying the identities
of \cref{lem:square} for $(M,B,p_u)$ and $X_2,Y_2$ for $(M,C,p_w)$, while $-X_1,-Y_1$ and
$-X_2,-Y_2$ satisfy them for $(M,B,p_s)$ and $(M,C,p_v)$, and $p_s,p_u,p_v,p_w$ have dimension
$\delta(M)$. The columns $u_0=M$, $u_1=Y_1$, $u_2=Y_2$ and the rows $v_0=M$, $v_1=X_1$, $v_2=X_2$
form a triad for $M$ with $\sum_ju_jv_j=M+B+C=K$. As in \cref{lem:frame}(a), $p_u$ carries
$(X_1+B,Y_1+B)$, hence $((X_1+B)Y_1,X_1(Y_1+B))=(u_0+u_1,v_0+v_1)$; likewise $p_s$ carries
$(u_0-u_1,v_0-v_1)$ and $p_v,p_w$ carry $(u_0\mp u_2,v_0\mp v_2)$. Put $\phi_i=s$ for $i\in\{0,1\}$,
$\phi_i=u$ for $i\in\{2,3\}$, $\psi_i=v$ for $i\in\{0,2\}$ and $\psi_i=w$ for $i\in\{1,3\}$, as in
the tetrahedron equations, so that $V_i=p_{\phi_i}$ carries $(u_0-\epsilon_iu_1,v_0-\epsilon_iv_1)$
and $W_i=p_{\psi_i}$ carries $(u_0-\epsilon'_iu_2,v_0-\epsilon'_iv_2)$. The square equations
$(\rho_i,\phi_i,r,h)$ make $\Pi_i$ and $V_i$ annihilate each other with
$\delta(\Pi_i)=\delta(V_i)=\delta(M)$, and the zero products do the same for $W_i$; each $\Pi_i$ is a
coordinate for $K$. Finally $Xx_4=Xx_4y_4x_4=0$ and $y_4X=0$, so \cref{lem:exceptional-point}
gives $\delta(K)=\delta(X)\le\delta(K)/3$, contrary to $\delta(K)>0$.
\end{proof}

\begin{proposition}\label{prop:exceptional}
Let $J$ be a set and let $(\iota,D)$ carry a configuration. Then $(\iota,D)$ has no
representation in a complex algebra $R$ with a dimension function $\delta$ such that
$\delta(ab)\le\delta(a)$ and $\delta(ab)\le\delta(b)$ for all $a,b\in R$.
\end{proposition}

\begin{proof}
Let $P$ be such a representation and $K=P_{a_2}$, so $\delta(K)=1$. \Cref{lem:frame}(a) with $o=2$
gives $x_i,y_i$ ($i\in\nset5$) with $x_iK=x_i$, $Ky_i=y_i$, $x_iy_i=P_{a_i}$ and $y_ix_i=K$. We
have $x_2=y_2=K$, and for $i\ne2$ the point $P_{a^+_i}$ carries $(x_i+K,y_i+K)$. Moreover
$y_ix_j=y_iP_{a_i}P_{a_j}x_j=0$ for $i\ne j$, and $\sum_ix_iy_i=1$ by \cref{lem:frame}(b), so the
$x_i,y_i$ form a coordinate frame for $K$. Every $P_v$ is a point for $K$, and if $D(a_i,v)$ then
$y_iP_v=y_iP_{a_i}P_v=0$ and $P_vx_i=0$.

\paragraph{Arithmetic on the axes.} For distinct $i,j,k\in\nset5$ the elements $x_i,x_j,x_k,y_i,y_j,y_k$
form a triad for $K$ with $T_0=P_{a_i}+P_{a_j}+P_{a_k}$, which fixes $P_v$ on both sides when $v$
lies on the axes $\{i,j,k\}$. So if $v$ lies on the line through $u,w$ in the axes $i,j,k$ with
normal $n$, then $P_v$ is collinear with every column carried by $P_u$ and every column carried by
$P_w$, with $N=P_n$. The same holds for rows in the opposite ring $R^{\mathrm{op}}$, where $\delta$
is again a dimension function, products are reversed and $y_i,y_j,y_k,x_i,x_j,x_k$ form a triad.
For $\alpha,\beta\in KRK$ write $\operatorname{col}(\alpha,\beta)=x_0\alpha+x_1\beta+K$ and
$\operatorname{row}(\alpha,\beta)=\alpha y_0+\beta y_1+K$. For $P_u$ carrying the first column named
and $v\in\ell(u,w)$, \cref{lem:axes} for the axes $0,1,2$ gives: (1) if $w=a_1$ and $P_u$ carries
$\operatorname{col}(\alpha,0)$, then $y_0P_v=\alpha KP_v$, and symmetrically $y_1P_v=\beta KP_v$ for
$\operatorname{col}(0,\beta)$ and $w=a_0$; if both hold, $P_v$ carries $\operatorname{col}(\alpha,\beta)$;
(2) if $P_u,P_w$ carry $\operatorname{col}(\alpha,0)$, $\operatorname{col}(0,K)$ and $KP_v=0$, then
$P_v$ carries $x_0\alpha-x_1$; (3) if $P_u,P_w$ carry $x_0\gamma-x_1$ and $\operatorname{col}(\alpha,\beta)$
and $y_1P_v=0$, then $y_0P_v+\gamma y_1P_v=(\alpha+\gamma\beta)KP_v$, so $P_v$ carries
$\operatorname{col}(\alpha+\gamma\beta,0)$, and if instead $\gamma=K$, $\beta=0$ and $y_0P_v=0$, it
carries $\operatorname{col}(0,\alpha)$; (4) if $P_u$ carries $\operatorname{col}(\alpha,0)$, $w=a_1$ and
$P_v$ carries $\operatorname{col}(\beta,0)$, then $\alpha=\beta$. Statements (1) to (4) are parts (a), (c), (d)
with (e), and (b) of \cref{lem:axes}; in $R^{\mathrm{op}}$ the same statements hold for the rows
$\operatorname{row}(\alpha,\beta)$ and $\gamma y_0-y_1$. Moreover (5) if $v$ lies on the axes
$\{i,j\}$ and $D(v,w)$ or $D(w,v)$, where $P_w$ carries $(x_i\alpha+x_j,\beta y_i+y_j)$, then
$(\beta y_i+y_j)P_v=0$, so $P_v=(x_iy_i+x_jy_j)P_v=(x_i-x_j\beta)y_iP_v$, and $P_v$ carries
$(x_i-x_j\beta,\,y_i-\alpha y_j)$ by \cref{lem:frame}(c) and its row version.

By (2), $P_\omega$ carries $(x_0-x_1,y_0-y_1)$. The inputs $0$ and $1$ are carried as
$\operatorname{col}(0,0)=K$ and $\operatorname{col}(K,0)$, and $-1$ as $\operatorname{col}(-K,0)$ by
(5) in the axes $0,2$. For a variable $j$, \cref{lem:square} for $(a_0,a_2,v_j)$ gives $X,Y$; with
$\xi_j=y_0XK$ and $\xi'_j=KYx_0$ we have $\xi_j\xi'_j=\xi'_j\xi_j=K$, and $P_{v_j}$ carries
$(\operatorname{col}(\xi_j,0),\operatorname{row}(\xi'_j,0))$ by the argument of \cref{lem:frame}(a).
Following the definition of representation with (1), (2) and (3), a name representing $\alpha$
carries $(\operatorname{col}(\alpha(\xi),0),\operatorname{row}(\alpha^{\mathrm r}(\xi'),0))$, where
$\xi,\xi'$ evaluate $0,1,-1$ as $0,K,-K$; in a product the rows come in reversed order. By (4)
every imposed equation $\alpha=\beta$ gives $\alpha(\xi)=\beta(\xi)$ and
$\alpha^{\mathrm r}(\xi')=\beta^{\mathrm r}(\xi')$. Put $\theta_j=\xi_{\sigma_j}$ and $U=\xi_\star$.
Then $\theta_j^2=K$, so $\xi'_{\sigma_j}=\theta_j$ and $p_j=\frac12(K-\theta_j)$ is an idempotent
in $KRK$; and $U^2+K=6U$, so $\xi'_\star=6K-U$. Thus $\xi,\xi',(p_j)$ is an assignment in $K$,
and $\kappa(\xi)=2U-13K$ and $\kappa^{\mathrm r}(\xi')=-2U-K$.

\paragraph{Moving pairs between axes.} Let $\alpha,\beta,\alpha',\beta'\in KRK$ with
$\lambda_1\alpha+\lambda_2\beta=K=\alpha'\lambda'_1+\beta'\lambda'_2$ for some
$\lambda_1,\lambda_2,\lambda'_1,\lambda'_2\in R$. If $P_v$ carries
$(x_i\alpha+x_j\beta,\alpha'y_i+\beta'y_j)$ and $(i,j,v)\to(k,l,w)$, then $P_w$ carries
$(x_k\alpha+x_l\beta,\alpha'y_k+\beta'y_l)$. Indeed a direction $(i,j,\epsilon,v)$ gives that
$P_v$ carries $(x_i+\epsilon x_j,y_i+\epsilon y_j)$: the first clause is the frame, the second is
trivial, the third is (5), and the fourth is (2) in the axes $i,j,2$. In the elementary axis
change, $P_n$ carries $(x_i-x_k,y_i-y_k)$, so the normal $N$ of the line through $v,n$ has
$N(x_i-x_k)=0$, and $y_iP_w=0$; \cref{lem:transport} for the triad $x_i,x_j,x_k,y_i,y_j,y_k$ with
$A=x_i\alpha+x_j\beta$ and $\lambda_1y_i+\lambda_2y_j$ in place of $U$ shows that $P_w$ fixes
$A-(x_i-x_k)y_iA=x_k\alpha+x_j\beta$. Rows are dual, and the other clauses are formal. A neighbour
test $(i,j;v,w)$ with $P_v$ carrying $(x_i\alpha+x_j,\beta y_i+y_j)$ carries
$(x_i-x_j\beta,y_i-\alpha y_j)$ by (5), so $(y_i-\alpha y_j)P_w=0=P_w(x_i-x_j\beta)$.

Let $Z_i=P_{z_i}$. Since $P_c$ carries $(x_0\kappa(\xi)+x_2,\kappa^{\mathrm r}(\xi')y_0+y_2)$,
clause~(C1) gives $(y_i-(2U-13K)y_{k_i})Z_i=0=Z_i(x_i+x_{k_i}(2U+K))$, and clause~(C2) gives
$(y_j-y_{k_i})Z_i=0=Z_i(x_j-x_{k_i})$ for $j\in\nset4\setminus\{i,k_i\}$; this is (N1). For
clause~(C3) let $p=p_{\rho_i}$: $P_{a'}$ and $P_{b'}$ carry $\operatorname{col}(2p,0)$ and
$\operatorname{col}(2(K-p),0)$ on both sides, $P_{u'}$ carries $\operatorname{col}(0,2(K-p))$ by
moving pairs, $P_t$ carries $\operatorname{col}(2p,2(K-p))$ by (1), and since $u\in\ell(a_2,t)$ and
$KP_u=0$, \cref{lem:frame}(d) for the columns $K$ and $\operatorname{col}(2p,2(K-p))$, retracted by
$K$ and $\frac12(y_0+y_1)$, and \cref{lem:frame}(c) show that $P_u$ carries
$(x_0p+x_1(K-p),py_0+(K-p)y_1)$. Moving it to the axes $k_i,4$ and using $D(v,z_i)$ gives (N2)
with $\Pi_i=p$:
\[
(p\,y_{k_i}+(K-p)y_4)Z_i=0=Z_i(x_{k_i}p+x_4(K-p)).
\]
Finally $X=P_x$ is a point for $K$ with $x_4y_4X=P_{a_4}X=0=Xx_4y_4$ by $D(a_4,x)$ and
$XZ_i=Z_iX=0$ by $D(x,z_i)$, and the $Z_i$ are points for $K$. Since $\delta(1)=5\delta(K)$ and
$\delta(K)=1>0$, this contradicts \cref{lem:tetrahedron}.
\end{proof}

%% file: sections/rows.tex

We realise the configuration excluded by \cref{prop:exceptional} with measurements on $\C^6$: each
name becomes a row of effects carrying, per outcome, two vectors of $\C^5$ in the role of the column
and row carried by $P_v$ (\cref{def:configuration}), and one row has the four effects of $\Ffour GH$. The
rows discharge the hypotheses of \cref{lem:construction}; the cost tables are in \cref{app:tables}.

\begin{definition}\label{def:row}
Write $x\cdot y=\sum_kx_ky_k$ on $\C^5$, with standard basis $e_0,\dots,e_4$. A \emph{row} $t$ consists
of $n_t\in\N$, positive semidefinite $E^t_0,\dots,E^t_{n_t-1}\in\Mat6\C$ with $\sum_iE^t_i=1$, and
$X^t_i,Y^t_i\in\C^5$ with $X^t_i\cdot Y^t_i\ne0$. It is \emph{projective} if every $E^t_i$ is
idempotent, and has \emph{four outcomes} if $n_t=4$ and every $E^t_i$ is nonzero with
$(E^t_i)^2=\frac34E^t_i$. Rows $t,u$ are \emph{disjoint} if $X^t_i\cdot Y^u_j=X^u_j\cdot Y^t_i=0$
whenever $E^t_iE^u_j\ne0$. A finite set $s$ of rows has \emph{bounds} $(k,l)$ if $\card s\le k$ and
its \emph{excess} $\sum_{t\in s}(n_t-1)$ is at most $l$. The \emph{deterministic row}
$\langle a,b\rangle$ ($a\cdot b\ne0$) has the single effect $1$ and vectors $a,b$; the \emph{axis rows}
are $a_i=\langle e_i,e_i\rangle$. A \emph{projective resolution} of size $n$ is a family of positive
semidefinite idempotents $p_0,\dots,p_{n-1}\in\Mat6\C$ with sum $1$ and $p_lp_m=0$ for $l\ne m$; a row
$t$ is \emph{represented on $p$ by} $(X_l,Y_l)_{l<n}$ if $p_lE^t_j\ne0$ implies $X^t_j\in\C X_l$ and
$Y^t_j\in\C Y_l$. A \emph{scalar} over $p$ is a pair $a=(a',a'')$ of maps $\nset n\to\C$, with
componentwise operations and $\widehat a=(a'',a')$; it is \emph{nonnegative} if every $a'_la''_l$ is a
nonnegative real. A row is the \emph{point} $(a,b,c)$ on $p$ if it is represented on $p$ by
$\bigl((a'_l,b'_l,c'_l,0,0),(a''_l,b''_l,c''_l,0,0)\bigr)_l$.
\end{definition}

A \emph{square datum} $(\sigma,p,z,w)$ consists of a permutation $\sigma$ of $\nset5$, a projective
resolution $p$ of size $n$ and $z,w\colon\nset n\to\C$ with $z_lw_l=1$. Its $24$ outcomes $o$ are the
members, indexed by two signs, of the contexts $R_0,R_1,R_2$ (the rows $r_i$) and $C_0,C_1,C_2$
(the columns $q_j$) of \cref{def:configuration}, and $A_o\in\Z^4$ is the
amplitude of $o$ in \cref{tab:square-amplitudes}; put
$\Phi_\zeta(o)=\zeta A_o(0)e_{\sigma0}+\sum_{k=1}^3A_o(k)e_{\sigma k}$. The outcomes $R_0(+,+)$ and
$R_0(-,+)$ give the rows $a_{\sigma0}$ and $a_{\sigma1}$, every other outcome the row with effects
$p_l$ and vectors $\Phi_{z_l}(o),\Phi_{w_l}(o)$. The \emph{value} is the row of $C_1(+,+)$, with
vectors $z_le_{\sigma0}+e_{\sigma1}$, $w_le_{\sigma0}+e_{\sigma1}$. Let $\sigma_i=(0\ i)\circ(1\ 2)$,
$\mathsf u=3+2\sqrt2$ (so $\mathsf u^2+1=6\mathsf u$), and $(1)$ the resolution of size one. The
\emph{unit squares} are $U_i=(\sigma_i,(1),1,1)$, the \emph{scalar square} is
$(\sigma_0,(1),6-\mathsf u,\mathsf u)$, and the \emph{sign square} of a positive semidefinite idempotent
$P$ is $(\sigma_0,(P,1-P),(-1,1),(-1,1))$. The \emph{frame rows} $F$ are the axis rows, the rows of
$U_0,\dots,U_4$ and $\langle d,d\rangle$ for $d=e_0-e_1,\,-e_0+e_2,\,e_0+e_1-e_2$. For finite
$s\supseteq F$ the \emph{plane configuration of $s$} is disjointness on $s$ with axes
$a_0,\dots,a_4$, direction $\langle e_0-e_1,e_0-e_1\rangle$ and unit the value of $U_1$;
lines, representation of expressions, directions, axis changes and neighbour tests in it are
those of \cref{sec:incidence}.

\begin{table}[ht]
\centering
\caption{Square rows: amplitudes in slots $0,\dots,3$ for the outcome $(a,b)\in\{\pm1\}^2$, and the squares used; $(\sigma_i(0),\dots,\sigma_i(4))$ is $(0,2,1,3,4)$, $(1,2,0,3,4)$, $(2,0,1,3,4)$, $(3,2,1,0,4)$, $(4,2,1,3,0)$ for $i=0,\dots,4$, and $\tau_c(1,2,3)$ is $(2,1,3)$, $(1,2,3)$, $(3,1,2)$ for $c=0,1,2$.}
\label{tab:square-amplitudes}
\begin{tabular}{@{}lll@{}}
\toprule
context & amplitude & $\lVert\cdot\rVert^2$\\
\midrule
$R_0$ & $e_{[a=-1]+2[b=-1]}$ & $1$\\
$R_1$, $R_2$ & $(1,b,a,ab)$, $(1,b,a,-ab)$ & $4$\\
$C_c$ & $e_0+be_{\tau_c(1)}$ if $a=1$, $e_{\tau_c(2)}+be_{\tau_c(3)}$ if $a=-1$ & $2$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}llllrr@{}}
\toprule
rows & $\sigma$ & resolution & $(z,w)$ & rows & excess\\
\midrule
squares $U_i$, $i\in\nset5$ & $\sigma_i$ & $(1)$ & $(1,1)$ & $5\cdot24$ & $0$\\
axes $a_0,\dots,a_4$; $e_0-e_1$, $-e_0+e_2$, $e_0+e_1-e_2$ & & $(1)$ & & $5+3$ & $0$\\
scalar square & $\sigma_0$ & $(1)$ & $(6-\mathsf u,\mathsf u)$ & $24$ & $0$\\
sign squares, $\iota\in J$ & $\sigma_0$ & $(P_\iota,1-P_\iota)$ & $((-1,1),(-1,1))$ & $24\card J$ & $24\card J$\\
\midrule
total & & & & $152+24\card J$ & $24\card J$\\
\bottomrule
\end{tabular}
\end{table}

The frame $F$ is the first two lines of the second part of \cref{tab:square-amplitudes} (at most
$128$ rows). The value of $U_1$ is the unit $(0,1,1)$, that of $U_0$ the constant $1=(1,0,1)$, that
of the scalar square the point $(\upsilon,0,1)$ with $\upsilon=(6-\mathsf u,\mathsf u)$, and that
of the sign square of $P_\iota$ the sign $(\mathsf s,0,1)$ with $\mathsf s'=\mathsf s''=(-1,1)$;
further $0=e_2$, $-1=-e_0+e_2$ and $d=e_0-e_1$.

\begin{lemma}\label{lem:row-calculus}
\begin{enumerate}[label=(\alph*)]
\item If rows $t,t'$ are disjoint, so are $t',t$; no row is disjoint from itself.
\item Let rows $t,t'$ be represented on a projective resolution $p$ by $(X_l,Y_l)_l$
and $(U_l,V_l)_l$. If $X_l\cdot V_l=U_l\cdot Y_l=0$ whenever $p_l\ne0$, then $t,t'$ are disjoint.
\item Let $p$ have size $n>0$ and let $v_j$ ($j\in J$) be rows. A scalar $a$ is an
\emph{evaluation} of an expression $u$ in the variables $J$ if $a$ is nonnegative and either $u=j$ and
$v_j$ is the point $(a,0,1)$ on $p$, or $u=u_1+u_2$ and $a=a_1+a_2$, or $u=u_1u_2$ and $a=a_1a_2$, with
$a_k$ an evaluation of $u_k$. Put $\operatorname{len}(j)=0$, $\operatorname{len}(u_1+u_2)=\operatorname{len}(u_1)+\operatorname{len}(u_2)+7$,
$\operatorname{len}(u_1u_2)=\operatorname{len}(u_1)+\operatorname{len}(u_2)+6$. If $a$ evaluates $u$, some finite set $r$ of projective rows
with bounds $(\operatorname{len}(u),\operatorname{len}(u)(n-1))$ has the property: for every finite set $s\supseteq F\cup r$ of rows
and $V\colon J\to s$ with $V_j=v_j$, some $M\in s$ represents $u$ with inputs $V$ in the plane
configuration of $s$ and is the point $(a,0,1)$ on $p$.
\item If moreover $b$ evaluates $w$ and $a'_l=b'_l$, $a''_l=b''_l$ whenever
$p_l\ne0$, then for $k=\operatorname{len}(u)+\operatorname{len}(w)+1$ some finite set $r$ of projective rows with bounds
$(k,k(n-1))$ has the property: for all $s,V$ as in (c), some $A,B\in s$ represent $u,w$
with inputs $V$ and $B\in\ell(A,a_1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $E^{t'}_iE^t_j\ne0$, its adjoint $E^t_jE^{t'}_i$ is nonzero, which gives both equalities. Self-disjointness and $X^t_i\cdot Y^t_i\ne0$
would give $(E^t_i)^*E^t_i=(E^t_i)^2=0$, so $E^t_i=0$ for all $i$, against $\sum_iE^t_i=1$.
(b) If $E^t_jE^{t'}_k\ne0$, inserting $\sum_lp_l=1$ gives $l$ with $E^t_jp_lE^{t'}_k\ne0$, so
$p_lE^t_j\ne0\ne p_lE^{t'}_k$ and the four vectors are multiples of $X_l,Y_l,U_l,V_l$.
(c) Induct on the evaluation; a variable needs no rows. For scalars $x,y,z$ let
$\rho(x,y,z)$ be the row with effects $p_l$ and vectors $(x'_l,y'_l,z'_l,0,0)$,
$(x''_l,y''_l,z''_l,0,0)$ if these pair to nonzero numbers, and $a_0$ otherwise; it is projective with
at most $n$ outcomes. For a sum with values $a,b$ add the seven rows, for a product the six rows $\rho$
of the triples in \cref{tab:arith-rows}. Each triple has nonnegative coordinates, one of them $\pm1$, so
its diagonal is positive and $\rho$ is its point. The first three triples are the names $Y,T,M$ in the representation of sums and products
(\cref{sec:incidence}), with the required zero slot; the others are the normals of its lines (four
for a sum, three for a product), and by (b) each is disjoint from
$a_3,a_4$ and from its three points by a substitution in each component: for instance
$(1,\widehat a,-\widehat{ab})$ pairs with $(0,b,1)$, $(a,-1,0)$, $(ab,0,1)$ to $ab-ab$, $a-a$,
$ab-ab$ on both sides. (d) Add the normal $\rho(1,0,-\widehat a)$, which pairs with
$(a,0,1)$, $(b,0,1)$ and $a_1$ to $a-a$, $b-a$, $0$ wherever $p_l\ne0$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Arithmetic rows for inputs $A=(a,0,1)$, $B=(b,0,1)$ on a common resolution; a triple is the row $\rho$ of the proof of \cref{lem:row-calculus}, a vector $d$ the row $\langle d,d\rangle$, the output is $M$, and each normal is disjoint from the three rows listed after it.}
\label{tab:arith-rows}
\begin{tabular}{@{}lll@{}}
\toprule
 & $Y,T,M$ & normals\\
\midrule
$+$ & $(0,b,1)$, $(a,b,1)$, $(a+b,0,1)$ & $(1,1,-\widehat b)$: $d,B,Y$;\quad $(1,0,-\widehat a)$: $A,a_1,T$;\\
 & & $(0,1,-\widehat b)$: $Y,a_0,T$;\quad $(1,1,-\widehat{a+b})$: $d,T,M$\\
$\times$ & $(0,b,1)$, $(a,-1,0)$, $(ab,0,1)$ & $(1,1,-\widehat b)$: $d,B,Y$;\quad $(1,\widehat a,-\widehat a)$: $A,(0,1,1),T$;\\
 & & $(1,\widehat a,-\widehat{ab})$: $T,Y,M$\\
$=$ & & $(1,0,-\widehat a)$: $A,a_1,B$\\
\bottomrule
\end{tabular}
\end{table}

Let $T$ be the matrix of \eqref{eq:tetrahedron} with rows $T_i$, identify $\C^6=\C^3\otimes\C^2$ by
$e_{2a+b}=e_a\otimes e_b$, let
$C,R\in\Mat4\C$ have off-diagonal entries $1$ and diagonals $2\mathsf u-13$ and $2(6-\mathsf u)-13$,
and let $N$ have diagonal entries $\frac1{128}$ and off-diagonal entries $-\frac3{128}$. The \emph{exceptional row} $x$ has the effects
$E_i=\frac14T_i\tp T_i\otimes I_2$ ($i\in\nset4$), with $X_i$ the row $i$ of $NR$ and $Y_i$ the column
$i$ of $CN$, followed by a coordinate $0$.

\begin{proposition}\label{prop:finite-rows}
There is a finite set $s$ of rows with $F\subseteq s$, $\card s\le7487$, excess at most $15541$ and
$x\in s$, whose rows other than $x$ are projective, such that the plane configuration of $s$ carries a
configuration (\cref{sec:incidence}) with $J=I$, where
$I=\nset3\sqcup\nset4\sqcup\nset2\sqcup\bigl((\nset2\sqcup\nset4)\times\nset9\bigr)$.
\end{proposition}

\begin{proof}
Square rows. For a square datum with $n>0$, $z_lw_l=1$ gives
$\Phi_{z_l}(o)\cdot\Phi_{w_l}(o')=\sum_kA_o(k)A_{o'}(k)$: this is nonzero for $o=o'$ and $0$ for distinct outcomes of a context and for a row and a column
outcome whose readings at their common cell disagree (a finite check on \cref{tab:square-amplitudes}). The rows $a_{\sigma0},a_{\sigma1}$ are represented on $p$ by
$z_le_{\sigma0}$ and $e_{\sigma1}$, and slot $\sigma4$ is unused. By
\cref{lem:row-calculus}(b) the $24$ rows, of bounds $(24,24(n-1))$, form a square
triple $(a_{\sigma0},a_{\sigma1},\text{value})$ of \cref{def:configuration} with $a_{\sigma4}$ as its name $F$.
So $F$ has bounds $(128,0)$, $U_i$ is a square on $a_i,a_2$ ($i\ne2$), and $e_0+e_1-e_2$ is a normal
through the direction and the units. For positive semidefinite idempotents $(P_\iota)_{\iota\in J}$ the
rows of $F$, the scalar square and the sign squares have bounds $(152+24\card J,24\card J)$.

Realising the equations. Number the four slots of $\C^4$ as $(0,0),(1,0),(0,1),(1,1)$ in this
order. For orthogonal unit columns $y_0,y_1\in\C^3$ the isometry $V=[y_0\ y_1]\otimes I_2$ maps the
slot $(a,b)$ to $y_a\otimes e_b$. For an outcome $o$ put $\pi_o=\lVert A_o\rVert^{-2}A_oA_o\tp$; the
$\pi_o$ of one context are projections with sum $1$. The \emph{cell projection} at $(i,j)$ is
$V\bigl(\sum_o\pi_o\bigr)V^*$, summed over the outcomes $o$ of $R_i$ whose reading at the cell $(i,j)$
(\cref{def:configuration}) is $-$, and the \emph{support} is $VV^*=(y_0y_0^*+y_1y_1^*)\otimes I_2$. With
$y_0y_0^*\otimes I_2$, the nine cell projections and the support satisfy the square equations
(context relations, commutations and outside equation); the cell $(0,0)$ is $y_1y_1^*\otimes I_2$
and the cell $(1,1)$ is $\frac12(y_0-y_1)(y_0-y_1)^*\otimes I_2$. The $63$ projections $P_\iota$,
$\iota\in I$, are $e_ie_i^*\otimes I_2$ ($i\in\nset3$), $t_it_i^*\otimes I_2=\frac43E_i$ with
$t_i=T_i\tp/\sqrt3$ ($i\in\nset4$), $\frac12(e_0+e_j)(e_0+e_j)^*\otimes I_2$ ($j=1,2$), and, for each
of the six pairs $(y_0,y_1)=(e_0,e_1),(e_0,e_2),(t_i,o_i)$, the eight cell projections other than
$(0,0)$ and the support, where $o_i=(e_0-T_{i0}T_{i1}e_1)/\sqrt2$. With
$o'_i=(e_0-T_{i0}T_{i2}e_2)/\sqrt2$, the dot product with $T_i$ shows $t_i\perp o_i$ and
$t_i\perp o'_i$. The square equations of ray $i$ in the tetrahedron equations are those of the pair
$(t_i,o_i)$, and its zero products are those of $t_it_i^*\otimes I_2$ and $o'_io'^*_i\otimes I_2$;
each $o_io_i^*\otimes I_2$ and $o'_io'^*_i\otimes I_2$ is the cell $(1,1)$ of the pair $(e_0,e_1)$ or
$(e_0,e_2)$ or one of the $\frac12(e_0+e_j)(e_0+e_j)^*\otimes I_2$. Each equation is realised by
\cref{lem:row-calculus}(d) on the products of the commuting $P_\iota$ of its test and their
complements, a projective resolution (orthogonal by the first differing factor, of sum $1$ by
distributivity) on which each sign is $\mp1$ on both sides; a sign-square outcome meets a
component only where the bits agree, so the sign values serve every test, with equal real values on
both sides of each operator identity. With the costs of
\cref{tab:test-costs} (a zero product $(1-\mathsf s)(1-\mathsf s')=0$ of two signs takes $2(7+6)+6+1=33$ rows of
four outcomes), the tetrahedron system takes $2279$ rows of excess
$11081$, the sign and scalar equations $63\cdot7+55$ of excess $441$, and the inputs $1664$ of excess
$1512$: projective rows $r_1\supseteq F$ with bounds $(4439,13034)$ such that the sign and tetrahedron
equations hold in every $s\supseteq r_1$.

The coefficient. The expression $\kappa=(2\cdot1)\upsilon+13\cdot(-1)$ of \cref{sec:incidence}, built by sums
and one product from the inputs $\upsilon$, $1$ and $-1$ (the values of the scalar square and of
$U_0$, and $\langle-e_0+e_2,-e_0+e_2\rangle$), has on $(1)$ the evaluation
$(2(6-\mathsf u)-13,\,2\mathsf u-13)$ of product $17-4(\mathsf u^2+1-6\mathsf u)=17$; by
\cref{lem:row-calculus}(c) its rows $r_2$ have bounds $(104,0)$.

Transport. For nonnegative scalars $a,b$ with every $a'_la''_l+b'_lb''_l>0$ take the $25$ rows $\rho$
with vectors $a e_i+b e_j$ and the $125$ normals $b(e_i+e_k)-ae_j$ with sides exchanged, and the same for
$(b,a)$: $300$ rows of excess $300(n-1)$. For pairwise distinct $i,j,k$ the normal is disjoint from
$ae_i+be_j$, $ae_k+be_j$ and $e_i-e_k$ by \cref{lem:row-calculus}(b). With the $75$ directions
$\langle d,d\rangle$, $d=e_i+e_j,\,e_i-e_j,\,e_i+e_j-e_2$ ($a_0$ where degenerate), these rows move
a pair $(a,b)$ on axes $(i,j)$, $i\ne j$, to the axes $(k,l)$ for any $k\ne l$: choose $r$ outside
$\{i,j,k,l\}$ and move $(i,j)\to(r,j)\to(r,l)\to(k,l)$, the middle move being made on the swapped
pair $(b,a)$ on $(j,r)$ and omitted if $j=l$.

Complements and neighbours. For $i\in\nset4$ let $\mathsf s$ be the sign on $(P_i,1-P_i)$,
$P_i=t_it_i^*\otimes I_2$, and $a=1-\mathsf s$, $b=1+\mathsf s$ ($2,0$ and $0,2$ on the two
components). Realising $a,b$ ($13+7$ rows), transporting $(b,1)$ to the vertical axis ($300$), adding
the rows $\rho$ of $(a,b,1),(a,b,0),(1,0,-\widehat a),(0,1,-\widehat b),(\widehat b,-\widehat a,0)$
and transporting
$(a,b)$ to the axes $(k,4)$ ($300$) cost $625$ rows of excess $625$; so $r_3$ has bounds
$(2500,2500)$. The resulting point $v$ uses only slot $k$ on the first component and slot $4$ on the
second. The neighbour $z_i$ has effects $P_i,1-P_i$ with vectors $(e_4,e_4)$ and (row $i$ of $R$,
column $i$ of $C$), padded by $0$, of second diagonal $(RC)_{ii}=20$, the off-diagonal entries of $RC$ being $-12$; by
\cref{lem:row-calculus}(b) it is disjoint from $v$. For $j\ne k$ in $\nset4$ the normal
$\nu_{ijk}=\langle e_j-C_{ji}e_k,\ e_j-R_{ij}e_k\rangle$ has diagonal $1+C_{ji}R_{ij}\in\{18,2\}$; for
$i\ne k$ it is disjoint from $z_i$, since slot $4$ is absent and $C_{ji}-C_{ji}C_{ki}=0$, and likewise
for $R$. It is disjoint from the direction $e_j+e_k$ if $i\ne j$, and $\nu_{iik}$ from the coefficient
moved to $(i,k)$, as $C_{ii}=2\mathsf u-13$, $R_{ii}=2(6-\mathsf u)-13$. With $a_4$ for $j=k$ these
$64$ normals and the four $z_i$ have bounds $(68,4)$.

The exceptional row. As $T\tp T=4I_3$ and $T_iT_i\tp=3$, $\sum_iE_i=1$, $E_i\ne0$,
$E_i^2=\frac34E_i$, and $X_i\cdot Y_i=(NRCN)_{ii}=N_{ii}=\frac1{128}$ since $N(RC)=I$. Slot $4$ vanishes,
so $x$ is disjoint from $a_4$. Against $z_j$, the first outcome pairs with $e_4$ to $0$, the second
gives $(NRC)_{ij}=(RCN)_{ji}=\delta_{ij}$, zero for $i\ne j$, while $E_i(1-P_i)=E_i-\frac43E_i^2=0$.

The union. Bounds add: $4439+2500+104+300+75+68+1=7487$ and $13034+2500+4+3=15541$
(\cref{tab:final-counts}), and all rows but $x$ are projective. The configuration consists of the objects built above, with $k_i=i+1\bmod4$; its neighbour
tests use $\nu_{iik_i}$, the directions $e_j+e_{k_i}$ with $\nu_{ijk_i}$, and the points $v$.
\end{proof}

%% file: sections/packing.tex

This section completes the proof of \cref{lem:construction}, bounds partial tracial resolutions by
the relative capacity, and derives \cref{thm:gap}(a), \cref{thm:spectrum} and \cref{thm:oneshot}
from \cref{lem:construction} and the rows of \cref{prop:finite-rows}.

\subsection*{The spectral separation}

\begin{proof}[Proof of \cref{lem:construction}(a)]
Let $G,H,P$ be the graphs and the family of the construction in \cref{sec:graphs}, so that
$\Ffour GH$, $h(H)\le5$ and $\Ed5\coh\rcl H$.

A degeneration above five. Suppose that $G$ has an idempotent representation $(Q_v)$ in dimension
$5$ (\cref{def:rank-sets}). As names required to be disjoint are separated in the symmetric
relation $\sep G$, the $Q_r$, $r\in s$, represent $s$ with the relation of disjointness, contrary
to \cref{prop:exceptional}. As $\card G=p+1>0$, \cref{thm:regular-minimum}(a) gives $b(G)\in\Ur G$,
and an element of $\Ur G$ at most $5$ would give such a representation by
\cref{thm:regular-minimum}(b) with the five axes of the configuration, which are pairwise separated.
So $b(G)>5$, and some $n>0$, $m>5n$ and $t$ have $\Dg Gnmt$.

The rates. By \cref{thm:transfer} and the definition of $b$, $5<m/n\le c(G)$ and
$5<m/n\le b(G)$, and \cref{prop:rate-chain} gives $b(G)\le c(G)\le f(G)$. By
\cref{prop:spectral-point}(a) and \cref{lem:facts}\ref{facts:upper}, $f\in\Spec\rqu\subseteq\Spec\rcl$;
with $f(\Ed m)=m$ a code of size $m$ on a graph $D$ has $m\le f(D)$. From $\Ed5\coh\rcl H$,
$5=f(\Ed5)\le f(H)\le h(H)\le5$ (\cref{lem:facts}\ref{facts:bounds}) and $5\le\al{}(H)\le f(H)$; so
$f(H)=h(H)=\al{}(H)=5$.

Comparisons. The family~\eqref{eq:labelling} is a family of the relation $\ras$ of
\cref{def:models} with $W=I_6$, so $G\coh\ras H$. As $f\in\Spec\rqu$ and $f(H)=5<f(G)$,
$G\ncoh\rqu H$.

The power cost. If $G^\ell\coh\rI H^\ell\sprod\Ed j$, then $f\in\Spec\rI$
(\cref{prop:spectral-point}(a)) gives $f(G)^\ell\le f(H)^\ell f(\Ed j)=5^\ell j$.
\end{proof}

\subsection*{The capacity gap}

\begin{proof}[Proof of \cref{thm:gap}(a)]
Let $s_0$ be the set of rows of \cref{prop:finite-rows}. It contains the frame rows, hence
$a_0,\dots,a_4$, and the exceptional row $x$, which has four outcomes (proof of
\cref{prop:finite-rows}); all its other rows are projective, $\card{s_0}\le7487$, its excess is at
most $15541=23028-7487$, and it carries a configuration with $J=I$. \Cref{lem:construction}(a)
with $p=7486$ and $q=23028$ gives graphs $G,H$ with $\card H=23028>0$, $\Ffour GH$, hence
$G\MEd6H$, and $h(H)=5<c(G)$. By the definition of $c(G)$ there are $k>0$ and a graph $C$ with
$\card C>0$ and $(s/h(C))^{1/k}>h(H)$, where $s=\al{}(T)$ and $T=G^k\sprod C$. Code sizes on $T$ are
at most $f(T)$, so $s$ is attained: $\Ed s\coh\rcl T$. The identity gives $C\MEd1C$; tensoring with
$G^k\MEd{6^k}H^k$ and precomposing with $\Ed s\coh\rcl T$ gives $\Ed s\MEd{6^k}Z$ for $Z=H^k\sprod C$
(\cref{cor:code-powers}(a)), and $\card Z>0$. As $h(C)\ge1$, $h(Z)\le h(H)^kh(C)<s$
(\cref{lem:facts}\ref{facts:minrank}). Then $\Th\rqu(Z)\le\Th\rqc(Z)\le f(Z)$ by
\cref{thm:qc-bound}(b), $f(Z)\le h(Z)$ by \cref{lem:facts}\ref{facts:bounds}, and
$s\le\al\rME(Z)$ by \cref{cor:code-powers}(b). By \cref{cor:code-powers}(a), $\Ed s\MEd{6^k}Z^1$,
so $s\le\al\rME(Z^1)\le\Th\rME(Z)$ by \cref{cor:code-powers}(b) and the term with exponent $1$ in
\cref{def:counts}. For every $n>0$, $\al\rME(Z^n)^{1/n}\le\al\ras(Z^n)^{1/n}\le\Th\ras(Z)$ by
\cref{cor:code-powers}(b), these numbers being bounded by $\xif(Z)$ (proof of
\cref{cor:code-powers}(b)); so $\Th\rME(Z)\le\Th\ras(Z)$, and \eqref{eq:gap-chain} holds. As
$\card Z>0$, $h(Z)\ge1$ (\cref{lem:facts}\ref{facts:minrank}), so $s/h(Z)>1$ and for every
$B\in\R$ some $\ell>0$ has $B<(s/h(Z))^\ell$; \cref{cor:code-powers}(c) then gives
$B<\al\rME(Z^\ell)/h(Z^\ell)$ and $B<\Th\ras(Z^\ell)/\Th\rqc(Z^\ell)$.
\end{proof}

\subsection*{Partial resolutions}

\begin{definition}\label{def:packing}
The \emph{tracial packing number} $\ptr(G)$ is the supremum of the real numbers
$\sum_v\Re\tau(P_v)$, where $A$ is a unital C*-algebra, $\tau$ a tracial state on $A$, and
$P_v\in A$, $v\in\nset{\card G}$, are self-adjoint idempotents with $P_vP_w=0$ whenever $v\ne w$
and $v\cf Gw$. The numbers $\sum_v\Re\tau(P_v)$ are the \emph{packing values} of $G$.
\end{definition}

Gao, Gribling and Li \cite[Definition~5.1]{GGL} define this number, written $\alpha_{\mathrm{tr}}$
there, and state after it that it bounds $\al\rqc$ from above.

\begin{definition}\label{def:partial}
Let $r\in\R$. A \emph{partial resolution} from $G$ to $H$ of value $r$ is a unital C*-algebra $A$
with a tracial state $\tau$ and self-adjoint idempotents $P_{vy}\in A$ with the forbidden
products~\eqref{eq:forbidden}, $P_{vy}P_{vz}=0$ for $y\ne z$, and $\sum_y\Re\tau(P_{vy})\ge r$ for
every $v$.
\end{definition}

\begin{lemma}\label{lem:partial}
Let $G,G',H,H'$ be graphs, $m\in\N$ and $r,s\in\R$.
\begin{enumerate}[label=(\alph*)]
\item\label{partial:edgeless} If there is a partial resolution from $\Ed m$ to $H$ of value $r$,
then $mr\le h(H)$.
\item\label{partial:tensor} If there are partial resolutions from $G$ to $H$ of value $r$ and from
$G'$ to $H'$ of value $s$, and $r,s\ge0$, then there is a partial resolution from $G\sprod G'$ to
$H\sprod H'$ of value $rs$.
\item\label{partial:bound} If there is a partial resolution from $G$ to $H$ of value $r>0$, then
$r\,c(G)\le h(H)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{partial:edgeless} Let $A,\tau,P$ be the partial resolution. It suffices to show $mr\le d$ for
every $1$-fit $M$ of $H$ of rank $d$. By \cref{lem:facts}\ref{facts:factor} there are
$U_y\in\C^{1\times d}$ and $V_y\in\C^{d\times1}$ with $U_yV_y=1$ and $U_yV_z=0$ for $y\sep Hz$.
Define $X\in A^{m\times d}$ and $Y\in A^{d\times m}$ by $X_{ik}=\sum_y(U_y)_kP_{iy}$ and
$Y_{ki}=\sum_z(V_z)_kP_{iz}$, so that
\[
(XY)_{ij}=\sum_{y,z}(U_yV_z)\,P_{iy}P_{jz}.
\]
For $i\ne j$ every term vanishes: if $y\cf Hz$ by~\eqref{eq:forbidden}, since $i\sep{\Ed m}j$, and
otherwise because $U_yV_z=0$. For $i=j$ the terms with $y\ne z$ vanish by row orthogonality, so
$(XY)_{ii}=\sum_yP_{iy}$, an idempotent. Hence $XY$ is an idempotent matrix, and with $Z=Y(XY)$ the
matrix $ZX\in\Mat dA$ is idempotent and $XZ=XY$. An idempotent $E\in\Mat dA$ has
$\Re\sum_k\tau(E_{kk})\le d$ (\cref{lem:trace}(a)), and
$\tau(ab)=\tau(ba)$ gives $\sum_k\tau((ZX)_{kk})=\sum_i\tau((XZ)_{ii})$. Therefore
\[
mr\le\sum_i\sum_y\Re\tau(P_{iy})=\Re\sum_i\tau((XY)_{ii})\le d .
\]

\ref{partial:tensor} Let $(A,\tau,P)$ and $(B,\sigma,Q)$ be the two partial resolutions. The
functional $\tau\otimes\sigma$ on the algebraic tensor product $A\otimes B$ is normalised,
nonnegative on every $a^*a$ and tracial. Its GNS construction gives a unit vector $\Omega$ and a
unital $*$-homomorphism $\pi$ of $A\otimes B$ into the C*-algebra $\mathcal C$ of bounded operators
commuting with the right action, with $\langle\Omega,\pi(a)\Omega\rangle=(\tau\otimes\sigma)(a)$, and
$\omega(T)=\langle\Omega,T\Omega\rangle$ is a tracial state on $\mathcal C$ (the declaration
\path{commutantState} in \path{B0189/TracialRank/Commutant.lean}). The elements
$D_{(v,v')(y,y')}=\pi(P_{vy}\otimes Q_{v'y'})$, with the vertices of the strong products identified
with pairs, are projections, and a product of two of them vanishes when one of the two tensor factors
vanishes: in a row, as $(y,y')\ne(z,z')$ gives $y\ne z$ or $y'\ne z'$; and for separated $(v,v')$,
$(w,w')$ and confusable $(y,y')$, $(z,z')$, as $v\sep Gw$ or $v'\sep{G'}w'$ while $y\cf Hz$ and
$y'\cf{H'}z'$. A self-adjoint idempotent has real trace under a tracial state, so
$\omega(D_{(v,v')(y,y')})=\Re\tau(P_{vy})\,\Re\sigma(Q_{v'y'})$, and the value of the row $(v,v')$ is
the product of the values of the rows $v$ and $v'$, which are at least $r\ge0$ and $s\ge0$.

\ref{partial:bound} For every graph $C$, $P_{vy}=\delta_{vy}$ in $\C$ with the identity state is a
partial resolution from $C$ to $C$ of value $1$, since $P_{vy}P_{wz}\ne0$ forces $y=v$, $z=w$. From
it at $G^0=\Ed1$, \ref{partial:tensor} and induction on $k$ give a partial resolution from $G^k$ to
$H^k$ of value $r^k$, and tensoring with the family of $C$ one from $G^k\sprod C$ to
$H^k\sprod C$. If $\phi$ maps separated pairs of $\Ed m$ to separated pairs of $G^k\sprod C$, the
rows $P_{\phi(i)\,\cdot}$ form a partial resolution from $\Ed m$ of the same value. Suppose
$h(H)<r\,c(G)$ and put $t=h(H)/r$, so $0\le t<c(G)$. For all $k$ and $C$, classical code sizes
on $G^k\sprod C$ are bounded by $f(G^k\sprod C)$ by \cref{prop:spectral-point}(a) and the inclusion of classical
comparisons in $\rI$, so $\al{}(G^k\sprod C)$ is attained; by the definition of $c(G)$, as
$h(C)\ge1$ for $\card C>0$ (\cref{lem:facts}\ref{facts:minrank}), there are $k>0$, a graph $C$
with $\card C>0$ and $m$ with $\Ed m\coh\rcl G^k\sprod C$ and $t^kh(C)<m$. Then
\ref{partial:edgeless} and \cref{lem:facts}\ref{facts:minrank} give
\[
mr^k\le h(H^k\sprod C)\le h(H)^kh(C)=t^kh(C)\,r^k<mr^k ,
\]
a contradiction.
\end{proof}

\subsection*{The label graph}

\begin{proof}[Proof of \cref{lem:construction}(b)]
Let $G,H,\lambda$, the measurement family $P$ in dimension six and the exceptional row $x$ be those
of the construction in \cref{sec:graphs}; by the proof of (a), $h(H)=5<c(G)$. Let $L$ be the graph
on the outcomes of $H$ with
\begin{equation}\label{eq:label-relation}
y\cf Lz\iff\lambda(y)=\lambda(z)\ \text{ or }\
\bigl(\lambda(y)\sep G\lambda(z)\ \text{ and }\ y\cf Hz\bigr),
\end{equation}
a reflexive symmetric relation; $\card L=q$ and $\card G=p+1$.
Mančinska and Roberson \cite[Lemmas~4.4 and~4.5]{MancinskaRoberson2016} characterise homomorphisms
and quantum homomorphisms by independent sets in the homomorphic product, and Mančinska
\cite[Section~4.1 and Theorem~6]{Mancinska2026} builds a graph whose answer blocks are cliques and
matches its one-shot assisted codes with perfect strategies of a game, preserving maximal
entanglement. For a graph $D$ let $\bar D$ be the graph on $\nset{\card D}$ with $v\cf{\bar D}w$ if
and only if $v=w$ or $v\sep Dw$, and for graphs $D,D'$ let $D\ltimes D'$ be the graph on
$\nset{\card D}\times\nset{\card{D'}}$ in which $(a,y)\sim(b,z)$ if and only if $(a,y)=(b,z)$, or
$a=b$ and $y\ne z$, or $a\ne b$, $a\cf Db$ and $y\sep{D'}z$. For distinct outcomes $y,z$,
$y\cf Lz$ holds if and only if $(\lambda(y),y)$ and $(\lambda(z),z)$ are related in
$\bar G\ltimes\bar H$.

Codes. The family $P$, read from $\Ed{p+1}$ to $L$, is a measurement family. Let $i\ne j$,
$y\cf Lz$ and $P_{iy}P_{jz}\ne0$. Then $\lambda(y)=i$ and $\lambda(z)=j$, so the first alternative
of~\eqref{eq:label-relation} fails, and the second gives $i\sep Gj$ and $y\cf Hz$, where the product
vanishes because $P$ is a family from $G$ to $H$. Hence $\Ffour{\Ed{p+1}}L$, and also $\Ffour GH$.
Separated outcomes of $L$ have different values of $\lambda$, so $\lambda$ gives
$L\coh\rcl\Ed{p+1}$.

The packing bound. Let $u$ be a packing value of $L$, through $A,\tau$ and projections $P'_y$, and
put $Q_{iy}=P'_y$ if $\lambda(y)=i$ and $Q_{iy}=0$ otherwise. This is a partial resolution from $G$
to $H$: in a row, $y\ne z$ with $\lambda(y)=\lambda(z)$ gives $y\cf Lz$; and if $i\sep Gj$, $y\cf Hz$,
$\lambda(y)=i$, $\lambda(z)=j$, then $y\ne z$ and $y\cf Lz$. The row sum $\sum_yQ_{iy}$ is
idempotent, so $a_i=\sum_y\Re\tau(Q_{iy})\le1$, while $\sum_ia_i=u$. Hence
$1-a_i\le\sum_j(1-a_j)=p+1-u$, and $Q$ has value $1-(p+1-u)$. If $u>p+h(H)/c(G)$, this value
exceeds $h(H)/c(G)\ge0$, and \cref{lem:partial}\ref{partial:bound} gives
$(1-(p+1-u))c(G)\le h(H)$, a contradiction. The value $0$ is a packing value, so
\[
\ptr(L)\le p+5/c(G)<p+1 .
\]

Counts. If $\Ed m\coh\rqc L$ through $A,\tau,P''$, then $R_y=\sum_iP''_{iy}$ satisfies
$R_yR_z=\delta_{yz}R_y$ for $y\cf Lz$, by the forbidden products for $i\ne j$ and row orthogonality
for $i=j$, so the $R_y$ are projections forming a packing of value
$\sum_i\Re\tau(\sum_yP''_{iy})=m$. As $\Re\tau(e)\le1$ for a projection $e$, packing values are at
most $q$, and $\al\rqc(L)\le\ptr(L)<p+1$. Deleting the row $x$ of $P$ leaves $p$ rows of positive
semidefinite idempotents summing to $I_6$, which are self-adjoint and mutually orthogonal in each
row (proof of \cref{thm:qc-bound}(a)); so $\Ed p\coh\rqu L$, and as $\rqu$ implies $\rqc$,
$\al\rqu(L)=\al\rqc(L)=p$ and $p\le\ptr(L)$. The family $P$ gives $\Ed{p+1}\coh\rME L$, and with
$W=I_6$ also $\Ed{p+1}\coh\ras L$. If $\Ed m\coh\ras L$, then $m\le\xif(L)\le\xif(\Ed{p+1})=p+1$, as
$\xif\in\Spec\ras$ (\cref{lem:facts}\ref{facts:xi}), $\Spec\ras\subseteq\Spec\rqu\subseteq\Spec\rcl$
(\cref{prop:spectral-point}(b), \cref{lem:facts}\ref{facts:upper}) and $L\coh\rcl\Ed{p+1}$. Hence
$\al\rME(L)=\al\ras(L)=p+1$.

The fractional Haemers number. As $f\in\Spec\rcl$ and $L\coh\rcl\Ed{p+1}$, $f(L)\le p+1$;
\cref{thm:qc-bound}(a), applied to $P$ with the exceptional row $x$, gives $p+1\le f(L)$. Together
with $\Ffour GH$, $h(H)=5<c(G)$ and the packing bound this is (b).
\end{proof}

\subsection*{The main theorems}

\begin{proof}[Proof of \cref{thm:spectrum}]
Let $s_0$ be the set of rows of \cref{prop:finite-rows}, as in the proof of \cref{thm:gap}(a), and
let $G,H,P,x,X,Y$ be the graphs, the family, the exceptional row and the vectors of the construction
in \cref{sec:graphs} for $s_0$, $p=7486$ and $q=23028$. By the proof of \cref{lem:construction}(a),
$\card G=7487$, $\card H=23028$, $\Ffour GH$, $5<c(G)$, $G\coh\ras H$, $G\ncoh\rqu H$,
$5<b(G)\le f(G)$, $f(H)=h(H)=\al{}(H)=5$ and $(f(G)/5)^\ell\le j$ whenever
$G^\ell\coh\rI H^\ell\sprod\Ed j$. The
equality $\fK\R=f$ is in the paragraph before \cref{prop:spectral-point}, and $f\in\Spec\rqu$ is
\cref{prop:spectral-point}(a). As $G\coh\ras H$ and $f(H)=5<f(G)$, $f\notin\Spec\ras$; by
\cref{prop:spectral-point}(b) $\Spec\ras\subseteq\Spec\rqu$, strictly as $f$ is in the difference.

Suppose $G\coh\rqc H$ through $A,\tau,P''$. Each $P''_{vy}$ is self-adjoint and $(P''_{vy})^2=P''_{vy}$, the
rows are orthogonal, and $\sum_y\Re\tau(P''_{vy})=\Re\tau(1)=1$, so $P''$ is a partial resolution of
value $1$, and \cref{lem:partial}\ref{partial:bound} gives $c(G)\le h(H)=5$, a contradiction. Hence
$G\ncoh\rqc H$. Classical codes are idempotent codes, and idempotent code sizes on $H$ are at most $f(H)$ as
$f\in\Spec\rI$ (\cref{prop:spectral-point}(a)), so $5=\al{}(H)\le\al\rI(H)$. For nonempty
$E\subseteq\N$, \cref{prop:rate-chain}(c),(a) give $\al\rI(H)\le\bE E(H)\le b(H)\le c(H)\le f(H)=5$.
Thus $\al\rI(H)=\bE E(H)=b(H)=c(H)=5$.

It remains to show $f(G)\le17/3$. The four nonzero effects $E_y$ of the row $x$ sum to $I_6$, so
their ranks sum to at least $6$ and some $E_{y_0}$ has rank at least $2$. Then $Q=\frac43E_{y_0}$ is
idempotent of rank at least $2$, so $I_6-Q$ has rank at most $4$ and $I_6-Q=RS$ with
$R\in\C^{6\times4}$, $S\in\C^{4\times6}$. Put $P'_{vy}=P_{vy}$ for $v\ne x$, $P'_{xy_0}=Q$ and
$P'_{xy}=0$ for $y\ne y_0$. Each row of $P'$ consists of idempotents with pairwise products zero
(for $v\ne x$ by the proof of \cref{thm:qc-bound}(a)), and $P'_{vy}P'_{wz}=0$ whenever $v\sep Gw$
and $y\cf Hz$, as $P'_{vy}$ is a multiple of $P_{vy}$. With $U_y=(X_y\cdot Y_y)^{-1}X_y$, so that
$U_y\cdot Y_y=1$ and $U_y\cdot Y_z=0$ for $y\sep Hz$ (\cref{sec:graphs}), put
\[
A_v=\begin{pmatrix}\sum_yP'_{vy}(I_6\otimes U_y\tp)&\delta_{vx}R\end{pmatrix}\in\C^{6\times34},\qquad
B_v=\begin{pmatrix}\sum_z(I_6\otimes Y_z)P'_{vz}\\\delta_{vx}S\end{pmatrix}\in\C^{34\times6}.
\]
Then $A_vB_w=\sum_{y,z}(U_y\cdot Y_z)P'_{vy}P'_{wz}+\delta_{vx}\delta_{wx}RS$. For $v=w$ this is
$\sum_yP'_{vy}=I_6$ if $v\ne x$ and $Q+I_6-Q=I_6$ if $v=x$; for $v\sep Gw$ every term vanishes, by
$U_y\cdot Y_z=0$ if $y\sep Hz$ and by the forbidden products if $y\cf Hz$. So
\cref{lem:facts}\ref{facts:factor} gives $f(G)\le34/6=17/3$.
\end{proof}

\begin{proof}[Proof of \cref{thm:oneshot}]
This is \cref{lem:construction}(b) for the set $s_0$ of rows of \cref{prop:finite-rows}, with
$p=7486$ and $q=23028$ (the hypotheses are checked in the proof of \cref{thm:gap}(a)), except for
the values $\Th\rME(L)$, $\Th\ras(L)$, $\xif(L)$, $h(L)$ and the bound $p+1/3\le\ptr(L)$, which we
prove for the graph $L$ of the proof of \cref{lem:construction}(b), with its family $P$, exceptional
row $x$ and labelling $\lambda$.

The matrix with entry $1$ at $(y,z)$ if $\lambda(y)=\lambda(z)$ and $0$ otherwise is a $1$-fit of
$L$, as separated outcomes of $L$ have different labels, and has rank at most $p+1$; so
$h(L)\le p+1$. As $\xif\in\Spec\ras\subseteq\Spec\rcl$ and $L\coh\rcl\Ed{p+1}$,
$\xif(L)\le p+1$. \Cref{lem:facts}\ref{facts:bounds} and $f(L)=p+1$ give $p+1\le h(L)$ and
$p+1\le\xif(L)$. Then $p+1=\al\rME(L)\le\Th\rME(L)\le\Th\ras(L)\le\xif(L)=p+1$, by the term with
exponent $1$ in \cref{def:counts}, the argument of the proof of \cref{thm:gap}(a) and
\cref{lem:facts}\ref{facts:upper} with $\phi=\xif$.

For the packing bound let $\tau$ be the normalised trace on $\Mat6\C$, a tracial state. The four
nonzero effects of $x$ sum to $I_6$, so some outcome $y_0$ of $x$ has $\tau(P_{xy_0})\ge1/4$. Put
$R_{y_0}=\frac43P_{xy_0}$, $R_y=0$ for the other $y$ with $\lambda(y)=x$, and $R_y=P_{\lambda(y)y}$
if $\lambda(y)\ne x$. These are self-adjoint idempotents, and $R_yR_z=0$ for $y\ne z$ with
$y\cf Lz$: if $\lambda(y)=\lambda(z)$, the row is orthogonal or has only one nonzero $R$, and
otherwise $\lambda(y)\sep G\lambda(z)$ and $y\cf Hz$, so the product is forbidden. Each of the $p$
rows other than $x$ contributes $\tau(I_6)=1$, so the packing value is
$p+\frac43\tau(P_{xy_0})\ge p+1/3$.
\end{proof}

%% file: sections/relative.tex

Write $\Rel x$ for the relation $G\coh xH$ read as a set of pairs of graphs, $R\subseteq R'$ if
$G\coh RH$ implies $G\coh{R'}H$ for all graphs, and $\phi\le g$ if $\phi(D)\le g(D)$ for all graphs
$D$; maps from graphs to $\R$ carry the topology of pointwise convergence. For
$\Rel\rcl\subseteq R\subseteq\Rel\rI$ and $f\le g\le h$ the relative capacity $\crel RgG$ of
\cref{def:relcap} equals $c(G)$ (\cref{thm:relative-equality}). For $R=\Rel\rcl,\Rel\rqu$ and
$g\in\Spec R$, a separate formula identifies $\crel RgG$ with the least dominated spectral value
(\cref{thm:relative-minimum}). For nonempty $G$, \cref{prop:limits} identifies the regularised
fitting rates with $c(G)$.

\begin{definition}\label{def:dominated}
For a relation $R$ between graphs, a map $g$ from graphs to $\R$ and a graph $G$, the set of
\emph{dominated values} is $\Dom RgG=\{\phi(G):\phi\in\Spec R,\ \phi\le g\}$.
\end{definition}

\begin{theorem}\label{thm:relative-equality}
\begin{enumerate}[label=(\alph*)]
\item For every graph $G$, every relation $R$ with $\Rel\rcl\subseteq R\subseteq\Rel\rI$ and every
map $g$ from graphs to $\R$ with $f\le g\le h$, $\crel RgG=c(G)$.
\item For every graph $G$, $\bE{\{0\}}(G)=\sup\{\al{}(G\sprod H)/h(H):\card H>0\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use the steps ``Spectral points'', ``Upper bound by a spectral point'' and ``Constant fits'' of
the proof of \cref{prop:rate-chain}.

Codes for intermediate relations. Let $\Rel\rcl\subseteq R\subseteq\Rel\rI$. The set of $n$ with
$\Ed n\coh RD$ contains $0$ and is bounded by $f(D)$ as $f\in\Spec\rI$; so
$\Ed{\al R(D)}\coh RD$ and $\al{}(D)\le\al R(D)$. For $f\le g$, as $f\in\Spec R\cap\Spec\rcl$,
the upper bound gives $0\le\crel RgG\le f(G)$.

Proof of (a). Let $k>0$, $\card C>0$ and $m=\al R(G^k\sprod C)$, so that
$\Ed m\coh{\rI}G^k\sprod C$. We show $m\le c(G)^kf(C)$; for $m=0$ this holds as $0\le c(G)$. Let
$m>0$. For a $t$-fit of $C$ of rank $r$, $t>0$, we have $r>0$, constant fits on $G^k$ give
$\Dg{G^k}{rd}{mtd}0$ for some $d\ge1$, and \cref{thm:transfer} with $k=1$ gives a graph $D$ with
$\card D=mtd$, $h(D)\le rd$ and $\Ed{mtd}\coh{\rcl}G^k\sprod D$, where $(G^k)^1$ is identified with
$G^k$. The definition of $c(G)$ and $h(D)\ge1$ give $mtd\le c(G)^krd$; the infimum over fits gives
$m\le c(G)^kf(C)$, and $g(C)\ge f(C)\ge1$ gives $(m/g(C))^{1/k}\le c(G)$, whence
$\crel RgG\le c(G)$. Conversely $\al{}(G^k\sprod C)\le\al R(G^k\sprod C)$ and $h(C)\ge g(C)>0$,
so every term of the supremum defining $c(G)$ is bounded by a term of the bounded supremum
defining $\crel RgG$.

Proof of (b). Let $S$ be the set of the quotients $\al{}(G\sprod H)/h(H)$ with $\card H>0$.
Constant fits with $E=\{0\}$, applied to a classical code of size $\al{}(G\sprod H)$, give
$\al{}(G\sprod H)\le\bE{\{0\}}(G)f(H)\le\bE{\{0\}}(G)h(H)$ with $h(H)\ge1$; so $\bE{\{0\}}(G)$
bounds $S$ and $\sup S\le\bE{\{0\}}(G)$. Conversely $0\le\sup S$, and for $\Dg Gnm0$ with $n,m>0$,
\cref{thm:transfer} with $k=1$ gives $C$ with $\card C=m$, $h(C)\le n$ and
$\Ed m\coh{\rcl}G\sprod C$; hence $m/n\le\al{}(G\sprod C)/h(C)\le\sup S$.
\end{proof}

Okechukwu \cite[Proposition~8.1]{Okechukwu2026} states that, for nonempty $U,V$,
$\sup_Z\Th{\rcl}(U\sprod Z)/\Th{\rcl}(V\sprod Z)$ over nonempty $Z$ is the supremum of
$\phi(U)/\phi(V)$ over minimal classical points. Below, the auxiliary graph is priced by a spectral
point $g$, the supremum over auxiliary graphs and powers comes first, and the minimum, for each $G$
separately, is over the points below $g$; part (b) of \cref{thm:relative-minimum} gives, below a
given classical point under $f$, one quantum point for all graphs.

\begin{theorem}\label{thm:relative-minimum}
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be $\Rel\rcl$ or $\Rel\rqu$, $g\in\Spec R$ and $G$ a graph. Then $\Dom RgG$ is
compact and $\crel RgG$ is its least element.
\item For every $\phi\in\Spec\rcl$ with $\phi\le f$ there is $\psi\in\Spec\rqu$ with $\psi\le\phi$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use the steps of the proof of \cref{prop:rate-chain} named above,
$\Spec\rqu\subseteq\Spec\rcl$ (\cref{lem:facts}\ref{facts:upper}) and $\phi(D^k)=\phi(D)^k$.

One test for a compact set. Let $\phi\in\Spec\rcl$ and let $K\subseteq\Spec\rcl$ be compact
with no $\psi\in K$ such that $\psi\le\phi$. Then for every $T\ge0$ there are a graph $C$ and
an integer $n>0$ with $\phi(C)\le n$ and $Tn<\psi(C)$ for all $\psi\in K$. For $\psi\in K$
pick $D$ with $\phi(D)<\psi(D)$; then $0<\psi(D)\le\card D$, so $\phi(D)\ge1$, and a power
$D^k$ with $(\psi(D)/\phi(D))^k>4$ satisfies $4\phi(D^k)<\psi(D^k)$. The open sets
$\{\psi:4\phi(D')<\psi(D')\}$, $D'$ a graph, cover $K$, so finitely many graphs $D'$, forming a set
$s$, suffice.
Put $T'=T(\card s+1)$. For $D\in s$ choose $k$ with $4^k>2T'$, let $a=\phi(D)^k$ and
$n_D=\lfloor a\rfloor+1$; then $\phi(D^k)\le n_D$, and if $4\phi(D)<\psi(D)$ for some
$\psi\in\Spec\rcl$, then $a\ge1$, $n_D\le2a$ and $T'n_D\le2T'a<(4\phi(D))^k\le\psi(D^k)$.
Combine these tests by induction over $s$: the empty set gives $\Ed0$ at scale $1$, and tests
$(A,a)$ and $(B,b)$ give $\Ed b\sprod A+\Ed a\sprod B$ at scale $ab$, whose value at $\psi$ is
$b\psi(A)+a\psi(B)$. This yields $C'$ and $n'>0$ with $\phi(C')\le\card s\,n'$ and
$T'n'<\psi(C')$ whenever $4\phi(D)<\psi(D)$ for some $D\in s$; take $C=C'$ and
$n=(\card s+1)n'$. With $T=1$: if every graph $D$ has some $\psi\in K$ with $\psi(D)\le\phi(D)$,
then some $\psi\in K$ satisfies $\psi\le\phi$, since otherwise the test gives $C$ with
$\phi(C)<\psi(C)$ for all $\psi\in K$. The proof of Okechukwu's Proposition~8.1
\cite[pp.~13--14]{Okechukwu2026} covers a compact set of points by finitely many graph evaluations,
raises the graphs to a power and combines integer multiples of them by disjoint union.

Proof of (a). The set $\Spec R$ is closed, being defined by equalities and inequalities of
evaluations, and lies in $\prod_D[0,\card D]$; so it is compact. Its intersection with the closed
set $\{\phi\le g\}$ is compact, and $\Dom RgG$ is its image under evaluation at $G$, compact and
nonempty as it contains $g(G)$. Its least element $\ell=\phi(G)$, with $\phi\in\Spec R$,
$\phi\le g$, satisfies $r=\crel RgG\le\ell$ by the upper bound. Suppose $r<\ell$. As $r\ge0$ (the
terms are nonnegative and bounded by $g(G)$) and $\ell\le g(G)\le\card G$, the graph $G$ is
nonempty. Choose $r<t<\ell$ and an integer $l>r/(t-r)$. The set
$K=\{\psi\in\Spec R:\psi(G)\le t\}$ is compact and contains no point below $g$, so the test above
with $\phi=g$ and $T=r(l+1)$ gives $A$ and $n$. Put $C=A+\Ed{ln}$; then $\card C>0$ and
$rg(C)\le r(l+1)n$. Let $\psi\in\Spec R$. If $\psi(G)\le t$, then
$\psi(G\sprod C)\ge\psi(C)\ge\psi(A)>r(l+1)n$, using $\psi(G)\ge1$; otherwise
$\psi(G)l>tl>r(l+1)$ and $\psi(G\sprod C)\ge\psi(G)ln>r(l+1)n$. So $rg(C)<\psi(G\sprod C)$ for
every $\psi\in\Spec R$. A bijection preserving the relation in both directions identifies
$(G\sprod C)^k$ with $G^k\sprod C^k$, so $\al R((G\sprod C)^k)\le\al R(G^k\sprod C^k)\le r^kg(C)^k$
by the definition of $r$ with the auxiliary graph $C^k$, and $\Th R(G\sprod C)\le rg(C)$. By
\cref{lem:facts}\ref{facts:min} some $\psi\in\Spec R$ has
$\psi(G\sprod C)\le\Th R(G\sprod C)\le rg(C)$, a contradiction. Hence $r=\ell$.

Proof of (b). For each graph $D$, part (a) with $R=\Rel\rqu$ and $g=f\in\Spec\rqu$ gives
$\psi_D\in\Spec\rqu$ with $\psi_D\le f$ and $\psi_D(D)=\crel{\rqu}fD$, which equals
$\crel{\rcl}fD$ by \cref{thm:relative-equality}(a), and this is at most $\phi(D)$ by the upper
bound. The set $K=\Spec\rqu$ is compact (proof of (a)) and lies in $\Spec\rcl$, so the test with
$T=1$ gives $\psi\in\Spec\rqu$ with $\psi\le\phi$.
\end{proof}

\begin{proposition}\label{prop:limits}
Let $G$ be a graph.
\begin{enumerate}[label=(\alph*)]
\item $c(G)$ is the least element of $\Dom{\rcl}fG$ and of $\Dom{\rqu}fG$, and $c(G^k)=c(G)^k$ for
every $k\in\N$.
\item If $\card G>0$, then for every nonempty $E\subseteq\N$,
$\lim_{k\to\infty}\bE E(G^k)^{1/k}=c(G)$, and $c(G)$ is the least upper bound of the numbers
$\bE E(G^k)^{1/k}$ with $k>0$.
\item If $\card G>0$, then for every relation $R$ with $\Rel\rcl\subseteq R\subseteq\Rel\rI$ and
every map $g$ from graphs to $\R$ with $f\le g\le h$,
\[
\lim_{k\to\infty}\Bigl(\sup\Bigl\{\frac{\al R(G^k\sprod H)}{g(H)}:\card H>0\Bigr\}\Bigr)^{1/k}=c(G).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) As $f\in\Spec\rqu\subseteq\Spec\rcl$, \cref{thm:relative-minimum}(a) with $g=f$ gives
$\crel{\rcl}fG$ and $\crel{\rqu}fG$ as the least elements, and both equal $c(G)$ by
\cref{thm:relative-equality}(a). For the powers, \cref{thm:relative-minimum}(a) with $R=\Rel\rcl$,
$g=f$ gives $\phi,\psi\in\Spec\rcl$ below $f$ with $\phi(G)=c(G)$ and $\psi(G^k)=c(G^k)$. As
$c(D)=\crel{\rcl}fD$ for every $D$ by \cref{thm:relative-equality}(a), the upper bound of the proof
of \cref{prop:rate-chain} gives $c(G^k)\le\phi(G^k)=c(G)^k$ and
$c(G)\le\psi(G)$, so $c(G)^k\le\psi(G)^k=c(G^k)$, as $c(G)=\phi(G)\ge0$.

(b), (c) Let $u$ map graphs to $\R$ with $u\le c$ and $m/h(H)\le u(D)$ for every classical code of
size $m$ on $D\sprod H$, $\card H>0$. Then $u(G^k)\ge1$, by the code of size $1$ on $G^k\sprod\Ed1$
and $h(\Ed1)=h(G^0)\le h(G)^0=1$ (\cref{lem:facts}\ref{facts:minrank}). Choose a point $\phi$ in
$\Spec\rcl$ below $f$ attaining the minimum at $G$ (part (a)); then $c(G)=\phi(G)\ge1$, as
$\card G>0$. By (a), $u(G^k)^{1/k}\le c(G^k)^{1/k}=c(G)$ for $k>0$. For $1\le t<c(G)$ take $a>0$,
$\card H>0$ and a classical code of size $m>t^ah(H)$ on $G^a\sprod H$. Repeating it
$j=\lfloor k/a\rfloor$ times and filling the other coordinates with a fixed vertex of $G$ gives a
code of size $m^j$ on $G^k\sprod H^j$; as $h(H^j)\le h(H)^j$,
$u(G^k)\ge(m/h(H))^j>t^{aj+a}\ge t^k$ once $j\ge j_0$ with $(m/(t^ah(H)))^{j_0}>t^a$. So
$u(G^k)^{1/k}\to c(G)$. For $u=\bE E$ the code bound is the step ``Constant fits'' of the proof of
\cref{prop:rate-chain}, and $u\le c$ is \cref{prop:rate-chain}(a); for the supremum in (c) use
$\al{}\le\al R$, $g\le h$ and $u\le\bE{\{0\}}\le c$ by \cref{prop:rate-chain}(c),(a). An upper
bound of the numbers $\bE E(G^k)^{1/k}\le c(G)$, $k>0$, bounds their limit.
\end{proof}

Two consequences. Every $\phi\in\Spec\rcl$ with $\phi\le f$ such that every $\psi\in\Spec\rcl$ with
$\psi\le\phi$ equals $\phi$ lies in $\Spec\rqu$ (\path{cor_minimalPoint_quantum} in
\path{P0068/Relative.lean}): \cref{thm:relative-minimum}(b) gives $\psi\in\Spec\rqu$ with
$\psi\le\phi$, and $\psi=\phi$ as $\psi\in\Spec\rcl$. If $\card G>0$ and $E\subseteq\N$ is
nonempty, then $c(G)$ is the least upper bound of the numbers $(m/n)^{1/k}$ with $k,n,m>0$, $t\in E$
and $\Dg{G^k}nmt$ (\path{cor_rootedConversions_nonempty} in the same file): each is at most
$c(G^k)^{1/k}=c(G)$ by \cref{thm:transfer} and \cref{prop:limits}(a). If $\beta$ bounds these
numbers and $t_0\in E$, then $\beta$ bounds those with $t=0$, as $\Dg{G^k}nm0$ implies
$\Dg{G^k}nm{t_0}$ (multiply each $U_v$ by $X^{t_0}$); and constant fits on a classical code of size
$m=\al{}(G^k\sprod C)>0$ and an $s$-fit of $C$ of rank $r$, $s>0$, give $(ms/r)^{1/k}\le\beta$,
hence $m\le\beta^kf(C)$ and $c(G)=\crel{\rcl}fG\le\beta$ by \cref{thm:relative-equality}(a).

%% file: sections/separation.tex
This appendix proves \cref{thm:rank-minimum}(a).

\begin{proof}[Proof of \cref{thm:rank-minimum}(a)] The proof has three stages.
\paragraph{Stage 1: a separating functional.} Let $P,Q$ be as in (a). Pencils that degenerate to each other are
equivalent; by \cref{lem:pencil-rank}(a)--(c) this is an equivalence relation compatible with
$\oplus$, and on classes $\oplus$ is commutative and associative with the empty pencil as zero, as
rearrangements are permutations; $kP$ is the $k$-fold sum. Write $x\le y$ if
$y\oplus z\dgn x\oplus z$ for some class $z$. This relation is reflexive and transitive (use the
witness $z\oplus w$), compatible with $\oplus$, cancellative (absorb the cancelled summand into the
witness), and $0\le x$ for all $x$, as every pencil degenerates to the empty one.
(i) For every pencil $Q'$ there is $n$ with $nP\dgn Q'$. Since $P$ spans, every entry of $Q'_a$ is a
combination of entries of $P_a$ with coefficients independent of $a$, so
$Q'_a=\sum_\kappa L_\kappa P_aR_\kappa$ with complex $L_\kappa,R_\kappa$ and finitely many $\kappa$,
which is a constant compression of the block diagonal of copies of $P_a$. In particular
$(n+1)P\dgn nP\dgn Q$, so the first set of (a) is nonempty.
(ii) $P\not\le0$. If $Z\dgn P\oplus Z$, then \cref{lem:pencil-rank}(e) over $\C$ with $\rank_\C$ at
the unit vectors $x=e_a$ gives $\rank_\C Z_a\ge\rank_\C P_a+\rank_\C Z_a$, so $P_a=0$ for every $a$,
which contradicts spanning as $s\ge1$.
(iii) Let $\gamma$ be the infimum of the second set of (a). If $\beta Q\le mP$ with $\beta>0$, then $\gamma\beta\le m$:
$t$ copies and $0\le P$ give $(t\beta)Q\le(tm+1)P$, so $\gamma\le m/\beta+1/(t\beta)$ for all $t\ge1$.

Define the extended preorder
\[
x\preceq y\iff x\oplus jQ\le y\oplus mP\ \text{for some }j,m\in\N\text{ with }m=j=0\text{, or }j>0\text{ and }m<\gamma j.
\]
Witnesses add, so
$\preceq$ has the five laws above and contains $\le$, and $P\not\preceq0$ by (ii) and (iii). Among the
relations with these laws that contain $\preceq$ and do not relate $P$ to $0$, chains have unions, so
Zorn's lemma gives a maximal one, $T$. It is total: if $x\,T\,y$ fails, the relation ``$a\oplus ky\,T\,
b\oplus kx$ for some $k$'' has the five laws, contains $T$ and relates $x$ to $y$, so by maximality it
relates $P$ to $0$, that is $P\oplus ky\,T\,kx$ for some $k$, and $k>0$. If both orientations fail,
then $P\oplus ky\,T\,kx$ and $P\oplus lx\,T\,ly$ with $k,l>0$; take $l$ and $k$ copies, add and cancel
$kl(x\oplus y)$ to get $(k+l)P\,T\,0$, hence $P\,T\,0$, a contradiction. Let $F(a)$ be the infimum of
$m/\beta$ over $\beta>0$ and $m$ with $\beta a\,T\,mP$; the set is nonempty by (i) and $F\ge0$. As
$mP\,T\,nP$ forces $m\le n$ (otherwise cancelling $nP$ gives $P\,T\,0$), for $\beta>0$ let $m_\beta(a)$ be
the least natural number $m$ with $\beta a\,T\,mP$, so $F(a)\le m_\beta(a)/\beta$. If $m=m_\beta(a)>0$, totality gives
$(m-1)P\,T\,\beta a$; if $m=0$, then $0\,T\,\beta a$ as $0\le \beta a$. Comparing arbitrary multiples of
$\max(m-1,0)P\,T\,\beta a$ with $na\,T\,qP$ gives $(m-1)/\beta\le q/n$, so $(m-1)/\beta\le F(a)$. Adding
$\beta a\,T\,m_\beta(a)P$ and $\beta a'\,T\,m_\beta(a')P$, and adding $\max(m_\beta(a)-1,0)P\,T\,\beta a$ and
$\max(m_\beta(a')-1,0)P\,T\,\beta a'$ and comparing multiples in the same way, gives
$(m_\beta(a)+m_\beta(a')-2)/\beta\le F(a\oplus a')\le(m_\beta(a)+m_\beta(a'))/\beta$. Together with
$(m_\beta(a)-1)/\beta\le F(a)\le m_\beta(a)/\beta$ and the same for $a'$, this gives
$\lvert F(a\oplus a')-F(a)-F(a')\rvert\le2/\beta$ for every $\beta>0$, so $F$ is additive, $F(P)=1$, and $F$ is
monotone for $T$ and hence decreasing under $\dgn$. If $\beta Q\,T\,mP$ with $m/\beta<\gamma$, choose $N$ with
$N(\gamma\beta-m)>1$; then $(Nm+1)P\preceq(N\beta)Q\,T\,(Nm)P$, which forces $Nm+1\le Nm$. Hence $F(Q)\ge \gamma$.

\paragraph{Stage 2: extension to a Sylvester rank.} Let $F$ be a real function on pencils in $s$ variables that
decreases under $\dgn$ and is additive on $\oplus$. Then $F\ge0$, $F(UP_aV)\le F(P)$ for constant
$U,V$ by \cref{lem:pencil-rank}(a), $F(P+P')\le F(P)+F(P')$ since $P_a+P'_a$ is a constant compression
of $\diag(P_a,P'_a)$, and $F$ of a block upper triangular pencil is at least the sum of $F$ of its two
diagonal pencils by \cref{lem:pencil-rank}(d). Let $R_0=F(r)$ and $C_0=F(r\tp)$ for the row pencil
$r_a=e_a\tp$ of size $1\times s$, and $\kappa=(1+R_0+C_0)^{-1}$. Each pencil with one row is a
constant image of $r$, so by subadditivity a pencil with $k$ rows has $F\le kR_0$; factoring a
complex $B$ through its rank gives $F(BP_a)\le\rank(B)R_0$, and the analogous column argument, using
$r\tp$, gives $F(P_aB)\le\rank(B)C_0$.

Every matrix $A$ over $A_s$ is $A=D+\sum_aN_az_a$ with unique complex $D$ and $N_a$, and $AB$ has
the parts $D(A)D(B)$ and $D(A)N_a(B)+N_a(A)D(B)$; $P(z)$ has $D=0$ and $N=P$. For a complex $D$ choose $E$ with $DED=D$ and put
$K(D,N)=F\bigl(((1-DE)N_a(1-ED))_a\bigr)$. If $YD=0$ and $DZ=0$, then $Y=Y(1-DE)$ and $Z=(1-ED)Z$, so
$F((YN_aZ)_a)\le K(D,N)$; applied to the projectors of a second inverse this shows that $K(D,N)$ does
not depend on $E$. Define
\begin{equation}\label{eq:kernel-part}
\rho(A)=\rank D+\kappa K(D,N).
\end{equation}
Then $\rho(0)=0$ and $\rho(1)=1$, as $N=0$ gives $K=0$; block inverses $\diag(E_1,E_2)$ give additivity
on block diagonals, and permutations preserve $\rho$. For $\rho(AB)\le\rho(A)$ let $A,B$ have parts
$D,N$ and $D',N'$, let $J$ satisfy $DD'JDD'=DD'$, and put $C=1-DD'J$, $L=1-JDD'$. As $DD'L=0$,
\[
C(DN'_a+N_aD')L=C\bigl((1-DE)N_a(1-ED)\bigr)D'L+CD\,(N'_aL+EN_aD'L).
\]
Subadditivity, constant compression and the bound for $BP_a$ give
$K(DD',DN'+ND')\le K(D,N)+\rank(CD)R_0$. As $CDD'=0$, the Frobenius inequality
$\rank(CD)+\rank(DD')\le\rank D+\rank(CDD')$ gives $\rank(CD)+\rank(DD')\le\rank D$, and $\kappa R_0\le1$,
so $\rho(AB)\le\rank(DD')+\kappa K(D,N)+\rank(CD)\le\rho(A)$. The function $P\mapsto F((P_a\tp)_a)$ has
the same properties with $R_0,C_0$ exchanged and the same $\kappa$, and the rank it defines is
$A\mapsto\rho(A\tp)$; this gives $\rho(AB)\le\rho(B)$.

For the triangular axiom consider $\bigl(\begin{smallmatrix}A_1&A_3\\0&A_2\end{smallmatrix}\bigr)$, let
$A_i$ have the constant part $D_i$, and let $D_iE_iD_i=D_i$ for $i=1,2$. With the constant matrices
$S=(1-D_1E_1)D_3E_2$ and $S'=E_1D_3$,
\[
\begin{pmatrix}1&-S\\0&1\end{pmatrix}\begin{pmatrix}A_1&A_3\\0&A_2\end{pmatrix}\begin{pmatrix}1&-S'\\0&1\end{pmatrix}
=\begin{pmatrix}A_1&A_3-SA_2-A_1S'\\0&A_2\end{pmatrix},
\]
of rank at most that of the original by the product bounds, whose upper block has the constant part $\Delta=(1-D_1E_1)D_3(1-E_2D_2)$ with $D_1E_1\Delta=0$ and $\Delta E_2D_2=0$. First, $\rank\bigl(\begin{smallmatrix}D_1&\Delta\\0&D_2\end{smallmatrix}\bigr)
\ge\rank D_1+\rank\Delta+\rank D_2$: left multiplication by the matrix whose first block row is
$(D_1E_1,0)$ and whose second block row stacks $(1-D_1E_1,0)$ over $(0,1)$ yields $\diag\bigl(D_1,
\bigl(\begin{smallmatrix}\Delta\\D_2\end{smallmatrix}\bigr)\bigr)$, and
$\bigl(\begin{smallmatrix}\Delta\\D_2\end{smallmatrix}\bigr)(1-E_2D_2,\ E_2D_2)=\diag(\Delta,D_2)$.
Next let $\Delta J\Delta=\Delta$, $K_i=(1-D_iE_i)N_i(1-E_iD_i)$ for the linear parts $N_i$ of
$A_i$, and
\[
Y'=\diag\bigl((1-\Delta J)(1-D_1E_1),\,1-D_2E_2\bigr),\qquad
Z'=\diag\bigl(1-E_1D_1,\,(1-E_2D_2)(1-J\Delta)\bigr).
\]
They annihilate the constant part $\bigl(\begin{smallmatrix}D_1&\Delta\\0&D_2\end{smallmatrix}\bigr)$ on
the left and on the right, so $F$ of the compressed linear part, a block upper triangular pencil with
diagonal blocks $(1-\Delta J)K_{1,a}$ and $K_{2,a}(1-J\Delta)$, is at most the value $K$ of the
whole matrix and at least $F((1-\Delta J)K_1)+F(K_2(1-J\Delta))$. Splitting
$K_1=(1-\Delta J)K_1+\Delta JK_1$ and $K_2=K_2(1-J\Delta)+K_2J\Delta$ costs at most
$\rank(\Delta)R_0$ and $\rank(\Delta)C_0$. Hence
$\kappa(K(D_1,N_1)+K(D_2,N_2))\le\kappa K+\kappa\rank(\Delta)(R_0+C_0)\le\kappa K+\rank\Delta$, and with
the rank inequality $\rho(A_1)+\rho(A_2)$ is at most $\rho$ of the reduced matrix. Thus $\rho$ is a
Sylvester rank on $A_s$, and $\rho(P(z))=\kappa F(P)$ for every pencil $P$.

\paragraph{Stage 3: the duality.} The second set of (a) contains the first ($Z$ empty). Every lower bound $d$ of the first set is at most
every element $m/\beta$ of the second: if $mP\oplus Z\dgn \beta Q\oplus Z$, choose $h$ with $hP\dgn Z$ by (i);
induction on $t$ gives $tmP\oplus Z\dgn t\beta Q\oplus Z$, hence $(tm+h)P\dgn tmP\oplus Z\dgn t\beta Q\oplus Z\dgn
t\beta Q$ and $d\le m/\beta+h/(\beta t)$ for all $t\ge1$. So $\gamma$ is the greatest lower bound of both sets. If $\rho'$
is a Sylvester rank on $A_s$ with $\rho'(P(z))>0$ and $mP\oplus Z\dgn \beta Q\oplus Z$, then
\cref{lem:pencil-rank}(e) at $x=z$ and additivity on block diagonals give
$\beta\rho'(Q(z))\le m\rho'(P(z))$, so $\rho'(Q(z))/\rho'(P(z))\le \gamma$. The rank $\rho$ built from the
functional $F$ of Stage~1 has $\rho(P(z))=\kappa F(P)=\kappa>0$ and
$\rho(Q(z))/\rho(P(z))=F(Q)\ge \gamma$, so this ratio equals $\gamma$ and is the greatest.
\end{proof}

%% file: sections/tables.tex

This appendix lists the rows of \cref{prop:finite-rows} and their counts in the notation of \cref{def:row}, with the indexing used in the accompanying Lean constructions. Omitted coordinates are zero; a vector $d$ alone is the row $\langle d,d\rangle$, and a triple $(a,b,c)$ of scalars is the row $\rho(a,b,c)$ of the proof of \cref{lem:row-calculus}. A row whose vectors pair to $0$ at some $l$ is replaced by $a_0$, and the neighbour normals with $j=k$ by $a_4$. All counts are upper bounds.

\begin{table}[ht]
\centering
\caption{Costs of the tests on the $63$ projections; $\mathsf s_i=1-2P_i$, $h_i=1-\mathsf s_i$, and $n$ is the size of the joint resolution.}
\label{tab:test-costs}
\begin{tabular}{@{}lrrr@{}}
\toprule
test & $n$ & rows & excess\\
\midrule
involution $\mathsf s_i\mathsf s_i=1$ & $2$ & $7$ & $7$\\
quadratic $\upsilon\upsilon+1=(6\cdot1)\upsilon$ & $1$ & $55$ & $0$\\
zero product $h_ih_j=0$ & $4$ & $33$ & $99$\\
commutation $\mathsf s_i\mathsf s_j=\mathsf s_j\mathsf s_i$ & $4$ & $13$ & $39$\\
triple $\mathsf s_a\mathsf s_b\mathsf s_c=1$ & $8$ & $13$ & $91$\\
last triple $\mathsf s_a\mathsf s_b\mathsf s_c=\mathsf s_l$ & $16$ & $13$ & $195$\\
outside $(1+\mathsf s_i)\mathsf s_j=1+\mathsf s_i$ & $4$ & $21$ & $63$\\
sum $h_i+h_j=h_k$ & $8$ & $47$ & $329$\\
coordinate sum $h_0+h_1+h_2=1+1$ & $8$ & $61$ & $427$\\
\midrule
split & & $113$ & $527$\\
conditional square & & $277$ & $1435$\\
ray $i$ & & $343$ & $1633$\\
tetrahedron system & & $2279$ & $11081$\\
$63$ involutions and the quadratic & & $496$ & $441$\\
input rows of \cref{tab:square-amplitudes}, $\card J=63$ & & $1664$ & $1512$\\
\midrule
total & & $4439$ & $13034$\\
\bottomrule
\end{tabular}
\end{table}

A split consists of two zero products and a sum; a conditional square of a split, five triples, the last triple, five commutations and the outside equation; the ray $i$ of the conditional square on the pair $(t_i,o_i)$ and two zero products; the tetrahedron system of the squares on the pairs $(e_0,e_1)$, $(e_0,e_2)$, two splits, the coordinate sum, two zero products and the four rays.

The $63$ projections are indexed in the order of the proof of \cref{prop:finite-rows}: $e_ie_i^*\otimes I_2$, $t_it_i^*\otimes I_2$, $\frac12(e_0+e_j)(e_0+e_j)^*\otimes I_2$, then for each of the pairs $(e_0,e_1)$, $(e_0,e_2)$, $(t_0,o_0),\dots,(t_3,o_3)$ its eight cells other than $(0,0)$ in row order and its support; the cell $(1,1)$ is the fourth of these.

\begin{table}[ht]
\centering
\caption{The final union; $C$, $R$, $N$ and $E_i$ are those defined before \cref{prop:finite-rows}, $P_i=\frac43E_i$, and vectors in $\C^4$ get a fifth coordinate $0$.}
\label{tab:final-counts}
\begin{tabular}{@{}lp{0.55\textwidth}rr@{}}
\toprule
part & list & rows & excess\\
\midrule
tests & \cref{tab:test-costs} & $4439$ & $13034$\\
complements & ray $i$ on $(P_i,1-P_i)$: $h_i$, $1+\mathsf s_i$, $\mathcal T(1+\mathsf s_i,1)$, $\mathcal I(h_i,1+\mathsf s_i)$, $\mathcal T(h_i,1+\mathsf s_i)$ & $4\cdot625$ & $4\cdot625$\\
coefficient & $\kappa=(2(6-\mathsf u)-13,2\mathsf u-13)=2\upsilon+13\cdot(-1)$; $\mathcal T(\kappa,1)$ & $104+300$ & $0$\\
directions & $e_j+e_k$, $e_j-e_k$, $e_j+e_k-e_2$, $(j,k)\in\nset5^2$ & $75$ & $0$\\
neighbours & $(e_j-C_{ji}e_k,\ e_j-R_{ij}e_k)$, $(i,j,k)\in\nset4^3$ & $64$ & $0$\\
 & $P_i$: $(e_4,e_4)$; $1-P_i$: (row $i$ of $R$, column $i$ of $C$) & $4$ & $4$\\
exceptional & $E_i$: (row $i$ of $NR$, column $i$ of $CN$) & $1$ & $3$\\
\midrule
total & & $7487$ & $15541$\\
\bottomrule
\end{tabular}
\end{table}

The list $\mathcal T(a,b)$ has the $25$ rows $X=a'e_j+b'e_k$, $Y=a''e_j+b''e_k$ and the $125$ rows $X=b''(e_j+e_l)-a''e_k$, $Y=b'(e_j+e_l)-a'e_k$ over $j,k,l\in\nset5$, and the same $150$ rows for $(b,a)$. The list $\mathcal I(a,b)$ consists of the triples $(a,b,1)$, $(a,b,0)$, $(1,0,-\widehat a)$, $(0,1,-\widehat b)$, $(\widehat b,-\widehat a,0)$. A complement test costs $13+7+300+5+300=625$ rows, and $\kappa$ costs $13$ rows for $2\upsilon$, $84$ for $13\cdot(-1)$ and $7$ for the sum.

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:gap}] \path{cor_capacityWitness}, \path{le_maximallyEntangledCapacity}, \path{maximallyEntangledCapacity_le}, \path{CapacitySeparation}, \path{CodeRatios}, \path{CapacityGap}, \path{R0500}, \path{thm_capacityGap}, in \path{P0068/Capacity.lean}, \path{B0189/Statements/Main.lean}, \path{B0189/Verify.lean}, \path{P0068/Theorems.lean}
\item[\cref{thm:spectrum}] \path{SpectrumSeparation}, \path{StrictSpectrumInclusion}, \path{R0501}, \path{thm_strictSpectrumInclusion}, \path{cor_spectrumValues}, \path{SpectrumValues}, \path{OrderedHaemersSeparation}, in \path{B0189/Statements/Main.lean}, \path{B0189/Verify.lean}, \path{P0068/Theorems.lean}, \path{P0068/Values.lean}, \path{P0068/SmallerOrders.lean}
\item[\cref{thm:oneshot}] \path{cor_oneShotValues}, \path{OneShotValues}, \path{OneShotWitness}, \path{tracialPackingNumber}, \path{complementProjectiveRank}, in \path{P0068/Values.lean}, \path{P0068/OneShot.lean}, \path{B0189/Statements/Main.lean}
\item[\cref{def:graph}] \path{Graph}, \path{edgeless}, \path{ofRelation}, \path{sumRel}, \path{disjointUnion}, \path{strongProduct}, \path{strongPower}, \path{ClassicalCohomomorphism}, in \path{B0189/Statements/Main.lean}
\item[\cref{def:models}] \path{IsResolution}, \path{IdempotentCohomomorphism}, \path{QuantumCohomomorphism}, \path{TracialState}, \path{CommutingQuantumCohomomorphism}, \path{IsMeasurementFamily}, \path{MaximallyEntangledInDimension}, \path{MaximallyEntangled}, \path{EntanglementAssisted}, in \path{B0189/Statements/Main.lean}
\item[\cref{def:fouroutcome}] \path{HasFourOutcomeMeasurement}, in \path{B0189/Statements/Main.lean}
\item[\cref{def:counts}] \path{independenceNumber}, \path{shannonCapacity}, \path{asymptoticSpectrum}, in \path{B0189/Statements/Main.lean}
\item[\cref{def:fits}] \path{IsFittingMatrix}, \path{fractionalHaemersBound}, \path{haemersBound}, \path{complementProjectiveRank}, in \path{B0189/Statements/Main.lean}
\item[\cref{lem:facts}] \path{exists_factorization_of_fit}, \path{fractionalHaemersBound_le_of_factorization}, \path{fractionalHaemersBound_disjointUnion}, \path{fractionalHaemersBound_strongProduct}, \path{fractionalHaemersBounds}, \path{haemersBound_strongProduct_le}, \path{haemersBound_strongPower_le}, \path{one_le_haemersBound}, \path{complementProjectiveRank_mem_asymptoticSpectrum}, \path{complementProjectiveRankSpectrum}, \path{capacity_minimum}, \path{shannonCapacity_le_spectralPoint}, \path{quantumSpectrum_subset_classicalSpectrum}, in \path{B0189/Haemers/Factorization.lean}, \path{B0189/Haemers/Additivity.lean}, \path{B0189/Haemers/Multiplicativity.lean}, \path{B0189/Haemers/Bounds.lean}, \path{B0189/Haemers/Ordinary.lean}, \path{B0189/ProjectiveRank/Spectrum.lean}, \path{B0189/Spectrum/CapacityMinimum.lean}, \path{B0189/Spectrum/RelativeCapacity.lean}, \path{B0189/Spectrum/Order.lean}
\item[\cref{prop:spectral-point}] \path{FractionalHaemersMonotone}, \path{fractionalHaemersBound_le_of_blocks}, \path{fractionalHaemersMonotone}, \path{matrixSum}, \path{resolution_factorization}, \path{fractionalHaemersBound_edgeless}, \path{fractionalHaemersBound_mem_spectrum}, \path{fractionalHaemersBound_mem_quantumSpectrum}, \path{entanglementAssisted_of_quantum}, \path{entanglementAssistedSpectrum_subset_quantumSpectrum}, in \path{B0189/Bounds.lean}, \path{B0189/Haemers/Monotone.lean}, \path{B0189/Haemers/Resolution.lean}, \path{B0189/Haemers/Spectrum.lean}
\item[\cref{lem:trace}] \path{ExceptionalRowBound}, \path{CommutingQuantumCapacityBounds}, \path{exists_isStarProjection_of_isIdempotentElem}, \path{matrixAlgebra}, \path{matrixTracialState}, \path{matrixTracialState_apply}, \path{TracialState.re_le_one}, \path{TracialState.re_le_one_of_idempotent}, \path{trace_idempotent_le}, \path{card_le_of_matrix_rightInverse}, \path{card_le_of_exceptional_row}, \path{fractionalHaemersBound_of_exceptional_row}, \path{matrixSum_mul}, \path{resolution_size_le}, \path{le_fractionalHaemersBound_of_resolution}, \path{R0500}, in \path{B0189/Statements/Main.lean}, \path{B0189/TracialRank/Basic.lean}, \path{B0189/TracialRank/Values.lean}, \path{B0189/Haemers/Tracial.lean}, \path{B0189/Haemers/ExceptionalRow.lean}, \path{B0189/Haemers/Resolution.lean}, \path{B0189/Verify.lean}
\item[\cref{thm:qc-bound}] \path{SingleMeasurementBound}, \path{CommutingQuantumCapacityBounds}, \path{singleMeasurementBound}, \path{exists_idempotents_of_sum_one}, \path{projection_measurement_mul}, \path{exists_basis_fin}, \path{isUnit_of_linearIndependent}, \path{re_trace_mul_nonneg}, \path{trace_mul_eq_trace_conjTranspose_mul_self}, \path{eq_zero_of_re_trace_eq_zero}, \path{scalarState}, \path{commutingQuantumIndependenceNumber_le}, \path{fractionalHaemersBound_strongPower_le}, \path{commutingQuantumCohomomorphism_of_quantum}, \path{quantumIndependenceNumber_le}, \path{capacityValues}, \path{le_fractionalHaemersBound_of_capacityValues}, \path{commutingQuantumCapacity_le}, \path{quantumCapacity_le_commutingQuantumCapacity}, \path{R0500}, \path{R0502}, in \path{B0189/Statements/Main.lean}, \path{B0189/Haemers/SingleMeasurement.lean}, \path{B0189/Haemers/Measurement.lean}, \path{B0189/TracialRank/Monotone.lean}, \path{B0189/Petz/SpectralResolution.lean}, \path{B0189/ApproximateRank/Basic.lean}, \path{B0189/Petz/ShortedOperator.lean}, \path{B0189/Matching/Ranks.lean}, \path{B0189/Haemers/Resolution.lean}, \path{B0189/Haemers/Product.lean}, \path{B0189/Haemers/Capacity.lean}, \path{B0189/Verify.lean}
\item[\cref{cor:code-powers}] \path{CodeRatios}, \path{MaximallyEntangledInDimension.comp_classical}, \path{maximallyEntangledInDimension_of_classical}, \path{MaximallyEntangledInDimension.tensor}, \path{MaximallyEntangledInDimension.power}, \path{classicalCohomomorphism_edgeless_power}, \path{kronecker_sum_right}, \path{kronecker_sum_left}, \path{entanglementAssisted_of_maximallyEntangled}, \path{order_strongPower}, \path{entanglementAssisted_classical_spectrum}, \path{bddAbove_entanglementAssisted}, \path{maximallyEntangledIndependenceNumber_le}, \path{le_maximallyEntangledIndependenceNumber}, \path{entanglementAssistedIndependenceNumber_le_capacity}, \path{one_le_commutingQuantumCapacity}, \path{complementProjectiveRankSpectrum}, \path{independenceNumber_le_spectralPoint}, \path{spectralPoint_le_order}, \path{spectralPoint_edgeless}, \path{spectralPoint_strongPower}, \path{power_ratios_of_code}, \path{R0500}, in \path{B0189/Statements/Main.lean}, \path{B0189/Haemers/TensorCode.lean}, \path{B0189/Petz/KroneckerInequality.lean}, \path{B0189/Haemers/Codes.lean}, \path{B0189/Haemers/Amplification.lean}, \path{B0189/ProjectiveRank/Spectrum.lean}, \path{B0189/Spectrum/RelativeCapacity.lean}, \path{B0189/Spectrum/Order.lean}, \path{B0189/Matching/ApproximateRank.lean}, \path{B0189/Haemers/PowerBounds.lean}, \path{B0189/Verify.lean}
\item[\cref{def:degeneration}] \path{IsFittingPencilDegeneration}, \path{fittingRate}, in \path{B0189/Statements/Main.lean}
\item[\cref{def:relcap}] \path{relativeCapacity}, in \path{B0189/Statements/Main.lean}
\item[\cref{thm:transfer}] \path{AuxiliaryGraphs}, \path{IsFittingPencilDegeneration}, \path{auxiliaryGraphs}, \path{le_relativeCapacity_of_code}, \path{linear_le_pow}, \path{rank_lower}, \path{exists_entry}, \path{exists_pivot}, \path{HasDecomposition.step}, \path{eliminate_decomposition}, \path{OrthogonalFamily.extend}, \path{OrthogonalFamily.complete}, \path{PolynomialRank.OrthogonalFamily.normalize}, \path{exists_orthogonalFamily}, \path{auxiliaryGraph_of_degeneration}, \path{exists_map_words}, \path{exists_auxiliaryGraph}, \path{haemersBound_le_of_coefficient}, \path{coeff_prod_sum_mul}, \path{haemersBound_le_of_matrices}, \path{le_of_pow_le_mul_pow}, \path{R0506}, in \path{B0189/Statements/Main.lean}, \path{B0189/Haemers/Rate.lean}, \path{B0189/Haemers/PolynomialRank.lean}, \path{B0189/Haemers/Elimination.lean}, \path{B0189/Haemers/Pivots.lean}, \path{B0189/Haemers/Degeneration.lean}, \path{B0189/Haemers/AuxiliaryGraph.lean}, \path{B0189/Haemers/Coefficient.lean}, \path{B0189/Haemers/Ordinary.lean}, \path{B0189/Petz/TensorPower.lean}, \path{B0189/Verify.lean}
\item[\cref{prop:rate-chain}] \path{FittingProductBounds}, \path{cor_rateChain}, \path{fittingRate_nonneg}, \path{fittingRate_mono}, \path{relativeCapacity_le_fractional}, \path{exists_product_resolution}, \path{exists_code_matrices}, \path{fittingPencilDegeneration_of_matrices}, \path{fittingPencilDegeneration_of_code}, \path{conversionValues_bdd}, \path{conversionRate_le}, \path{shift_degeneration}, \path{code_le_conversionRate}, \path{rank_pos_of_fit}, \path{degeneration_of_pairings}, \path{product_degeneration}, \path{fittingRate_mul_le}, \path{fittingRate_le_fractional}, \path{idempotent_product_le}, \path{idempotent_le_fittingRate}, \path{relativeCapacity_le_spectralPoint}, \path{spectralPoint_edgeless}, \path{spectralPoint_nonneg}, \path{one_le_spectralPoint}, \path{spectralPoint_le_order}, \path{R0506}, in \path{B0189/Statements/Main.lean}, \path{P0068/Relative.lean}, \path{B0189/Haemers/CodeMatrices.lean}, \path{B0189/Haemers/ConstantPencil.lean}, \path{B0189/Haemers/ConversionRate.lean}, \path{B0189/Haemers/Compression.lean}, \path{B0189/Haemers/RateProduct.lean}, \path{B0189/Spectrum/RelativeCapacity.lean}, \path{B0189/Spectrum/Order.lean}, \path{B0189/Verify.lean}
\item[\cref{def:pencil}] \path{copies}, \path{directSum}, \path{Degenerates}, \path{SpansLinearForms}, \path{SquareZeroAlgebra}, \path{pencilMatrix}, \path{ev}, in \path{B0189/Pencil/Basic.lean}, \path{B0189/Pencil/Toeplitz.lean}
\item[\cref{def:sylvester}] \path{SylvesterMatrixRank}, \path{SylvesterRankFunction}, \path{rankOf}, in \path{B0189/Statements/Main.lean}, \path{B0189/Pencil/Basic.lean}, \path{B0189/Pencil/Sylvester.lean}
\item[\cref{def:rank-sets}] \path{fittingRankRatios}, \path{fittingVariableCount}, \path{fittingAlgebra}, \path{regularFittingRanks}, \path{IdempotentDimension}, \path{HasIdempotentRepresentation}, in \path{B0189/Statements/Main.lean}, \path{B0189/MagicSquare/Dimension.lean}, \path{B0189/Haemers/IdempotentRepresentation.lean}
\item[\cref{lem:pencil-rank}] \path{degenerates_of_eq}, \path{degenerates_trans}, \path{degenerates_fromBlocks}, \path{degenerates_triangular}, \path{rankOf_ev_le_of_degenerates}, \path{toeplitz_mul}, \path{toeplitz_C}, \path{toeplitz_degeneration_lt}, \path{toeplitz_degeneration_eq}, \path{ev_mul}, \path{blockDiagonal_ev}, \path{le_rankOf_of_lower}, \path{rankOf_blockDiagonal}, in \path{B0189/Pencil/Degeneration.lean}, \path{B0189/Pencil/Toeplitz.lean}, \path{B0189/Pencil/Sylvester.lean}
\item[\cref{thm:rank-minimum}] \path{PencilDualityDegeneration}, \path{pencil_duality_degeneration}, \path{ratioSet_nonempty}, \path{exists_degeneratesTo_nsmul}, \path{not_degeneratesTo_add_self}, \path{sInf_mul_le}, \path{le_of_mem_catalyticRatioSet}, \path{ratio_le_of_mem}, \path{mul_rankOf_le_of_degenerates}, \path{toPencilRank}, \path{exists_eq_sum_of_spans}, \path{catalyticLE_preorder}, \path{exists_total_admissible}, \path{exists_approx}, \path{value_add}, \path{exists_monotone_hom}, \path{add_le}, \path{le_rank_mul}, \path{le_mul_rank}, \path{le_triangular}, \path{linMatrix_mul}, \path{rank_mul_add_rank_mul_le}, \path{kernelPart_eq}, \path{kappa_mul_row_le_one}, \path{kernel_mul_le}, \path{rankValue_transpose}, \path{rank_triangular_ge}, \path{rankValue_fromBlocks}, \path{kernel_triangular_ge}, \path{rankValue_le_triangular}, \path{sylvester_pencilMatrix}, \path{FittingRankMinimum}, \path{AttainedFittingRatio}, \path{spans}, \path{exists_evaluation}, \path{exists_degeneration}, \path{degenerates}, \path{rank_bound}, \path{order_mem}, \path{rate_le}, \path{ratio_le}, \path{rate_pos}, \path{reciprocal_le}, \path{product_zero}, \path{minimum}, in \path{B0189/Pencil/Basic.lean}, \path{B0189/Pencil/Duality.lean}, \path{B0189/Pencil/Class.lean}, \path{B0189/Pencil/Monoid.lean}, \path{B0189/Pencil/Functional.lean}, \path{B0189/Pencil/SquareZero.lean}, \path{B0189/Pencil/Rank.lean}, \path{B0189/Pencil/Extension.lean}, \path{B0189/Pencil/Triangular.lean}, \path{B0189/Pencil/RankFunction.lean}, \path{B0189/Statements/Main.lean}, \path{B0189/Haemers/FittingPencil.lean}, \path{B0189/Haemers/PencilDegeneration.lean}, \path{B0189/Haemers/RankRatios.lean}, \path{B0189/Haemers/RankMinimum.lean}
\item[\cref{thm:regular-minimum}] \path{RegularFittingRankMinimum}, \path{regular_le_of_ratio}, \path{regular_subset}, \path{regularMinimum}, \path{regular_corner}, \path{compress_rank}, \path{regular_fit}, \path{rank_nonneg}, \path{HasIdempotentRepresentation}, \path{representation_of_rank}, \path{rank_schur_complement}, \path{independent_submatrix}, \path{independent_factorization}, \path{cyclic_rank}, \path{orthogonal_rank}, \path{matrixDimension}, \path{dimension_one}, \path{rank_of_retraction}, \path{AlgebraRankRegular}, \path{algebraRankRegular}, \path{cornerAlgebra}, \path{comapScaled_isFaithful}, in \path{B0189/Statements/Main.lean}, \path{B0189/Haemers/RegularMinimum.lean}, \path{B0189/Haemers/RegularCorner.lean}, \path{B0189/Haemers/RankRatios.lean}, \path{B0189/Haemers/IdempotentRepresentation.lean}, \path{B0189/Haemers/IndependentSet.lean}, \path{B0189/Haemers/MatrixDimension.lean}, \path{B0177/Criteria.lean}, \path{B0177/Realization/Field.lean}, \path{B0177/Rank/Corner.lean}
\item[\cref{lem:construction}] \path{ordered_of_rows}, \path{OrderedHaemersSeparation}, \path{OrderedIndependenceSeparation}, \path{ordered_of_finite_rows}, \path{ordered_of_family}, \path{ordered_of_le}, \path{ordered_of_table}, \path{ordered_of_configuration}, \path{ordered_of_pairings}, \path{ordered_of_labelledMeasurement}, \path{orderedHaemers_of_degeneration}, \path{orderedIndependence_of_relativeCapacity}, \path{pad}, \path{pad_disjoint}, \path{MeasurementTable.graph}, \path{MeasurementTable.compatible}, \path{pairingGraph}, \path{haemersBound_pairingGraph}, \path{classical_pairingGraph}, \path{labelledMeasurement_pairingGraph}, \path{Configuration.degeneration}, \path{Configuration.not_representable}, \path{degeneration_of_nonexistence}, \path{auxiliaryGraphs}, \path{not_quantum_of_lt}, \path{power_le_of_idempotent}, \path{entanglementAssisted_of_maximallyEntangled}, \path{independenceNumbers_of_packing}, \path{HasLabelledMeasurement}, \path{code_on_labelGraph}, \path{labelGraph}, \path{partialResolution_of_packing}, \path{tracialPackingNumber_le_of_relativeCapacity}, \path{tracialPackingNumber_lt_of_relativeCapacity}, \path{commutingQuantumIndependenceNumber_le_tracialPackingNumber}, \path{singleMeasurementBound}, \path{complementProjectiveRankSpectrum}, in \path{P0068/SmallerOrders.lean}, \path{B0189/Incidence/Padding.lean}, \path{B0189/Incidence/MeasurementTable.lean}, \path{B0189/Haemers/PairingGraph.lean}, \path{B0189/Incidence/Separation.lean}, \path{B0189/Haemers/IdempotentRepresentation.lean}, \path{B0189/Haemers/Rate.lean}, \path{B0189/Haemers/Spectrum.lean}, \path{B0189/Haemers/Codes.lean}, \path{B0189/Haemers/LabelGraph.lean}, \path{B0189/Haemers/PartialCapacity.lean}, \path{B0189/Haemers/Packing.lean}, \path{B0189/Haemers/SingleMeasurement.lean}, \path{B0189/ProjectiveRank/Spectrum.lean}
\item[\cref{def:configuration}] \path{IsPair}, \path{Representation}, \path{SquareConfiguration}, \path{rowBit}, \path{columnBit}, in \path{B0189/Incidence/Dual.lean}, \path{B0189/Incidence/SquareConfiguration.lean}, \path{B0189/MagicSquare/Relations.lean}
\item[\cref{lem:square}] \path{Representation.square}, \path{isSquare_of_cliques}, \path{IsClique.context}, \path{isGraphIdempotent_of_swap}, \path{IsSquare.graph}, \path{IsContext.part_eq}, \path{IsContext.sign_mul}, \path{IsContext.sign_total}, \path{IsSquare.agree}, \path{IsSquare.central_relation}, \path{magicSquare_commutation}, \path{IsSquare.restricted_relation}, \path{IsSquare.interchange}, \path{IsSquare.joint}, \path{IdempotentDimension.eq_one}, in \path{B0189/Incidence/SquareConfiguration.lean}, \path{B0189/MagicSquare/Clique.lean}, \path{B0189/MagicSquare/Context.lean}, \path{B0189/MagicSquare/Relations.lean}, \path{B0189/MagicSquare/Involutions.lean}, \path{B0189/MagicSquare/Coordinates.lean}, \path{B0189/MagicSquare/Dimension.lean}
\item[\cref{lem:frame}] \path{Representation.frame}, \path{Frame.exists_frame}, \path{MagicSquare.IsGraphIdempotent.pair}, \path{PlaneConfiguration.total}, \path{IsPoint.contains}, \path{IsLine.span}, \path{IdempotentDimension.eq_image}, \path{IdempotentDimension.image_of_factorization}, \path{IdempotentDimension.dim_sub}, \path{IdempotentDimension.sum_image}, \path{IdempotentDimension.collinear}, \path{IdempotentDimension.eq_of_mul}, \path{IdempotentDimension.eq_one}, \path{IdempotentDimension.sum}, in \path{B0189/Incidence/SquareConfiguration.lean}, \path{B0189/Incidence/Frame.lean}, \path{B0189/Incidence/Isomorphism.lean}, \path{B0189/Incidence/PlaneConfiguration.lean}, \path{B0189/Incidence/Coordinates.lean}, \path{B0189/Incidence/Line.lean}, \path{B0189/MagicSquare/Dimension.lean}
\item[\cref{lem:axes}] \path{Axes.vertical}, \path{Axes.horizontal}, \path{Axes.intersection}, \path{Axes.eq_of_collinear}, \path{Axes.direction_of_collinear}, \path{Axes.line_direction}, \path{Axes.affine_combination}, \path{Axes.change_axis}, \path{Axes}, \path{IsCoordinate}, \path{IsPoint}, \path{IsLine}, \path{IsPoint.contains}, \path{IsLine.span}, \path{Axes.total}, \path{Axes.idempotent}, \path{Axes.dimension}, \path{Axes.affine}, \path{Axes.direction}, \path{Axes.Collinear}, \path{Axes.Collinear.span}, \path{Axes.contains_affine}, in \path{B0189/Incidence/Arithmetic.lean}, \path{B0189/Incidence/Coordinates.lean}, \path{B0189/Incidence/Affine.lean}
\item[\cref{lem:transport}] \path{Axes.transport}, in \path{B0189/Incidence/Transport.lean}
\item[\cref{lem:exceptional-point}] \path{exceptional_point}, \path{FourCoordinates}, \path{IsPair}, \path{Axes.signed}, \path{Axes.secondSign}, \path{Axes.thirdSign}, \path{Axes.projection}, \path{Axes.pairing}, \path{signedSum_product}, \path{FourCoordinates.rank_bound}, \path{tetrahedron_rank_bound}, \path{tetrahedron_product}, \path{FourCoordinates.column_form}, \path{FourCoordinates.row_form}, \path{FourCoordinates.gram}, \path{FourCoordinates.quadratic}, \path{Axes.diagonal_of_orthogonal}, \path{tetrahedronMatrix_mul_transpose}, \path{tetrahedron_pairing}, \path{support_column}, \path{support_row}, \path{resolution}, \path{gram_resolution}, \path{inverseGram_mul}, \path{inverseGram_pairing}, in \path{B0189/Incidence/ExceptionalPoint.lean}, \path{B0189/Incidence/FourCoordinates.lean}, \path{B0189/Incidence/Dual.lean}, \path{B0189/Incidence/Signs.lean}, \path{B0189/Incidence/CoordinateFrame.lean}, \path{B0189/Incidence/CoordinateBound.lean}, \path{B0189/Incidence/TetrahedronRank.lean}, \path{B0189/Incidence/CoordinateGram.lean}, \path{B0189/Incidence/Diagonal.lean}, \path{B0189/MagicSquare/Tetrahedron.lean}, \path{B0189/Incidence/Support.lean}, \path{B0189/Incidence/Resolution.lean}, \path{B0189/Incidence/Pairing.lean}
\item[\cref{lem:tetrahedron}] \path{TetrahedronEquations}, \path{TetrahedronEquations.obstruction}, \path{SumEquation}, \path{Assignment.sum}, \path{EquationSystem.Solution}, \path{Assignment}, \path{Assignment.zero_product}, \path{Assignment.split}, \path{ZeroProduct}, \path{Split}, \path{SquareEquations}, \path{Assignment.conditional}, \path{Assignment.dimension}, \path{Assignment.directions}, \path{extend_mul}, \path{extend_triple}, \path{ConditionalSquare.extension}, \path{ConditionalSquare.dimensions}, \path{ConditionalSquare.swap}, \path{ConditionalSquare.support_eq}, \path{magicSquare_commutation}, \path{magicSquare_interchange}, \path{conjugate_involution}, \path{conjugate_idempotent}, \path{complementary_idempotents_of_involution}, \path{GraphPair}, \path{ConditionalSquare.graphPair}, \path{GraphPair.axes}, \path{GraphPair.total}, \path{GraphPair.normalize}, \path{Orthogonal}, \path{graph_obstruction}, in \path{B0189/Incidence/TetrahedronEquations.lean}, \path{B0189/Incidence/EquationSystem.lean}, \path{B0189/Incidence/SignEquations.lean}, \path{B0189/Incidence/SquareEquations.lean}, \path{B0189/Incidence/Extension.lean}, \path{B0189/Incidence/ConditionalSquare.lean}, \path{B0189/MagicSquare/Conditional.lean}, \path{B0189/MagicSquare/Involutions.lean}, \path{B0189/MagicSquare/Idempotents.lean}, \path{B0189/Incidence/GraphPair.lean}, \path{B0189/Incidence/GraphObstruction.lean}
\item[\cref{prop:exceptional}] \path{Configuration}, \path{Configuration.impossible}, \path{fourCoordinates}, \path{PlaneConfiguration}, \path{PlaneConfiguration.Collinear}, \path{OnAxes}, \path{OnLine}, \path{FrameData}, \path{FrameData.plane}, \path{Direction}, \path{Direction.pair}, \path{AxisChange}, \path{AxisChange.pair}, \path{Neighbour}, \path{Neighbour.equations}, \path{quadratic_pair}, \path{complementary_neighbour}, \path{Represents}, \path{Equality}, \path{Represents.realize}, \path{Equality.eval}, \path{exists_evaluation}, \path{EquationSystem}, \path{constantTerm}, \path{EquationSystem.Solution.involution}, \path{EquationSystem.Solution.quadratic}, \path{SignEquations}, \path{SignEquations.assignment}, \path{exists_idempotent}, \path{quadraticCoefficient}, \path{Assignment.coefficient}, \path{ComplementDirection}, \path{ComplementDirection.pair}, \path{evaluation_constants}, \path{Coordinates.negative_pair}, \path{Axes.graph}, \path{Plane.Represents.eval}, \path{Plane.Represents.eq}, \path{Axes.dual}, \path{Axes.Incident.rows}, \path{Axes.orthogonal}, \path{Axes.negative}, \path{Axes.positive}, \path{Axes.transport_pair}, \path{Axes.Incident.double}, \path{Axes.double_column}, in \path{B0189/Incidence/Configuration.lean}, \path{B0189/Incidence/PlaneConfiguration.lean}, \path{B0189/Incidence/AxisSupport.lean}, \path{B0189/Incidence/FrameData.lean}, \path{B0189/Incidence/Directions.lean}, \path{B0189/Incidence/AxisChange.lean}, \path{B0189/Incidence/NeighbourEquations.lean}, \path{B0189/Incidence/ExpressionConfiguration.lean}, \path{B0189/Incidence/EquationSystem.lean}, \path{B0189/Incidence/SignEquations.lean}, \path{B0189/Incidence/Involution.lean}, \path{B0189/Incidence/QuadraticCoefficient.lean}, \path{B0189/Incidence/ComplementDirection.lean}, \path{B0189/Incidence/Constants.lean}, \path{B0189/Incidence/Isomorphism.lean}, \path{B0189/Incidence/Expression.lean}, \path{B0189/Incidence/Dual.lean}, \path{B0189/Incidence/Orthogonality.lean}, \path{B0189/Incidence/Transport.lean}, \path{B0189/Incidence/Double.lean}
\item[\cref{def:row}] \path{MeasurementRow}, \path{Projective}, \path{FourOutcomes}, \path{Disjoint}, \path{excess}, \path{Bounds}, \path{ProjectiveRows}, \path{deterministic}, \path{axis}, \path{Resolution}, \path{Represents}, \path{Scalar}, \path{Nonnegative}, \path{triple}, \path{Point}, in \path{B0189/Incidence/MeasurementRow.lean}, \path{B0189/Incidence/FiniteRows.lean}, \path{B0189/Incidence/Cardinality.lean}, \path{B0189/Incidence/PlaneLines.lean}, \path{B0189/Incidence/AxisMeasurement.lean}, \path{B0189/Incidence/MeasurementResolution.lean}, \path{B0189/Incidence/PlaneRows.lean}
\item[\cref{lem:row-calculus}] \path{Disjoint.symm}, \path{not_disjoint}, \path{Represents.disjoint}, \path{Evaluation}, \path{length}, \path{Evaluation.realize}, \path{Evaluation.equation}, \path{additionRows}, \path{addition}, \path{multiplicationRows}, \path{multiplication}, \path{equalityRows}, \path{equality}, \path{rows_bounds}, \path{rowOf}, \path{point_rowOf}, in \path{B0189/Incidence/MeasurementRow.lean}, \path{B0189/Incidence/MeasurementResolution.lean}, \path{B0189/Incidence/ExpressionRows.lean}, \path{B0189/Incidence/AdditionRows.lean}, \path{B0189/Incidence/MultiplicationRows.lean}, \path{B0189/Incidence/PlaneLines.lean}, \path{B0189/Incidence/PlaneRows.lean}
\item[\cref{prop:finite-rows}] \path{configuration}, \path{next}, \path{different}, \path{Index}, \path{card}, \path{family}, \path{conditional}, \path{split}, \path{equations}, \path{tetrahedron_rows}, \path{ray_tests}, \path{axes_sum}, \path{axes_zero}, \path{conditional_rows}, \path{zero_product_rows}, \path{split_rows}, \path{commutation_rows}, \path{context_rows}, \path{last_column_rows}, \path{support_rows}, \path{sum_rows}, \path{pair}, \path{three}, \path{four}, \path{refine}, \path{sign_rows}, \path{involution}, \path{quadratic_rows}, \path{coefficient_rows}, \path{squareVector_pairing}, \path{amplitude}, \path{pairing_context}, \path{pairing_cross}, \path{bounds}, \path{restrict}, \path{frameDataRows}, \path{frameData_bounds}, \path{plane}, \path{frameData}, \path{SignMeasurements}, \path{rows}, \path{system}, \path{conditions}, \path{middle}, \path{sum}, \path{complements}, \path{complement_test}, \path{complement_disjoint}, \path{infinity}, \path{transport}, \path{transport_bounds}, \path{direction_bounds}, \path{neighbour_bounds}, \path{quadratic_point}, \path{unit_point}, \path{normal_neighbour}, \path{neighbour}, \path{rayProjection_complement}, \path{exceptional_neighbour}, \path{rows_columns}, \path{dualRows_columns}, \path{rows_dualColumns}, \path{exceptional}, \path{exceptional_four}, \path{exceptional_fifth}, \path{tetrahedronEffect_square}, \path{amplified_total}, \path{amplified_ne_zero}, \path{union}, in \path{B0189/Incidence/FiniteConfiguration.lean}, \path{B0189/Incidence/ProjectionFamily.lean}, \path{B0189/Incidence/TetrahedronRows.lean}, \path{B0189/Incidence/ConditionalRows.lean}, \path{B0189/Incidence/EquationRows.lean}, \path{B0189/Incidence/ContextRows.lean}, \path{B0189/Incidence/CommutingSigns.lean}, \path{B0189/Incidence/InvolutionRows.lean}, \path{B0189/Incidence/QuadraticRows.lean}, \path{B0189/Incidence/SquareVectors.lean}, \path{B0189/MagicSquare/Vectors.lean}, \path{B0189/Incidence/SquareMeasurement.lean}, \path{B0189/Incidence/FiniteSquare.lean}, \path{B0189/Incidence/FrameDataRows.lean}, \path{B0189/Incidence/SignMeasurements.lean}, \path{B0189/Incidence/OrthogonalPair.lean}, \path{B0189/Incidence/ComplementTransport.lean}, \path{B0189/Incidence/ComplementRows.lean}, \path{B0189/Incidence/InfinityRows.lean}, \path{B0189/Incidence/AxisTransport.lean}, \path{B0189/Incidence/DirectionRows.lean}, \path{B0189/Incidence/NeighbourRows.lean}, \path{B0189/Incidence/NeighbourMeasurement.lean}, \path{B0189/Incidence/BinaryMeasurement.lean}, \path{B0189/Incidence/DualBasis.lean}, \path{B0189/Incidence/TetrahedronMeasurement.lean}, \path{B0189/Incidence/Cardinality.lean}
\item[\cref{def:packing}] \path{tracialPackingNumber}, \path{tracialPackingValues}, in \path{B0189/Statements/Main.lean}, \path{B0189/Haemers/Packing.lean}
\item[\cref{def:partial}] \path{PartialResolution}, \path{HasPartialResolution}, in \path{B0189/Haemers/PartialResolution.lean}
\item[\cref{lem:partial}] \path{trace_le_haemersBound}, \path{trace_le_of_diagonal}, \path{HasPartialResolution.tensor}, \path{HasPartialResolution.comp_classical}, \path{partialResolution_id}, \path{HasPartialResolution.power}, \path{HasPartialResolution.bound}, \path{matrixSum_mul}, \path{trace_idempotent_le}, \path{exists_classicalCode_of_lt}, \path{tensorTracialFunctional}, \path{inner_cyclicVector_leftRep}, \path{inner_cyclicVector_mul_comm}, \path{leftRep_mem_centralizer}, \path{commutantState}, \path{isStarProjection_leftRep}, \path{Statements.TracialState.apply_eq_re}, \path{productEquiv}, in \path{B0189/Haemers/PartialResolution.lean}, \path{B0189/Haemers/PartialTensor.lean}, \path{B0189/Haemers/PartialCapacity.lean}, \path{B0189/Haemers/Resolution.lean}, \path{B0189/Haemers/Tracial.lean}, \path{B0189/Haemers/CodePower.lean}, \path{B0189/TracialRank/Tensor.lean}, \path{B0189/TracialRank/Representation.lean}, \path{B0189/TracialRank/Commutant.lean}, \path{B0189/TracialRank/Spectrum.lean}, \path{B0189/TracialRank/Values.lean}, \path{B0189/Spectrum/PowerProduct.lean}
\item[\cref{def:dominated}] \path{dominatedValues}, in \path{B0189/Statements/Main.lean}
\item[\cref{thm:relative-equality}] \path{RelativeCapacityFormula}, \path{ZeroExponentRate}, \path{R0506}, \path{zeroExponentRate}, \path{relativeCapacity_eq_of_bounds}, \path{classical_le_quantum}, \path{quantum_le_idempotent}, \path{independenceNumber_mem_of_bounds}, \path{independenceNumber_le_of_bounds}, \path{relativeValues_bddAbove}, \path{relativeCapacity_nonneg}, \path{exists_product_resolution}, \path{exists_code_matrices}, \path{fittingPencilDegeneration_of_matrices}, \path{fittingPencilDegeneration_of_code}, \path{conversionValues_bdd}, \path{conversionRate_le}, \path{code_le_conversionRate}, \path{rank_pos_of_fit}, \path{classicalCode_of_power_one}, \path{relativeCode_of_resolution}, \path{le_relativeCapacity_of_code}, \path{classicalCode_le_independenceNumber}, \path{auxiliaryValues_bound}, \path{independenceNumber_le_spectralPoint}, \path{relativeCapacity_le_spectralPoint}, \path{spectralPoint_edgeless}, \path{spectralPoint_nonneg}, \path{one_le_spectralPoint}, \path{spectralPoint_le_order}, in \path{B0189/Statements/Main.lean}, \path{B0189/Verify.lean}, \path{B0189/Haemers/RelativeEquality.lean}, \path{B0189/Haemers/RelativeBounds.lean}, \path{B0189/Haemers/CodeMatrices.lean}, \path{B0189/Haemers/ConstantPencil.lean}, \path{B0189/Haemers/ConversionRate.lean}, \path{B0189/Haemers/Compression.lean}, \path{B0189/Haemers/RelativeCode.lean}, \path{B0189/Haemers/Rate.lean}, \path{B0189/Haemers/RelativeLimit.lean}, \path{B0189/Spectrum/RelativeCapacity.lean}, \path{B0189/Spectrum/Order.lean}
\item[\cref{thm:relative-minimum}] \path{RelativeCapacityFormula}, \path{RelativeSpectrum}, \path{RelativeCapacityBounds}, \path{relativeCapacityBounds}, \path{R0506}, \path{RelativeHaemers}, \path{isClosed_asymptoticSpectrum}, \path{isCompact_asymptoticSpectrum}, \path{isCompact_dominatedValues}, \path{exists_least_dominatedValue}, \path{order_pos_of_spectralPoint_lt}, \path{exists_graph_of_not_le}, \path{exists_finite_cover}, \path{exists_scale}, \path{exists_graph_of_finset}, \path{exists_graph_of_compact}, \path{exists_dominated_of_compact}, \path{exists_graph_of_lt_minimum}, \path{relativeSpectrum_of_minima}, \path{classicalSpectrum_of_order}, \path{relativeValues_bdd_of_spectralPoint}, \path{shannonCapacity_le_mul_relativeCapacity}, \path{relativeMinimum_of_capacity}, \path{relativeSpectrum_of_capacity}, \path{exists_equiv_power_product}, \path{independenceNumber_power_product}, \path{capacity_minimum}, \path{relativeSpectrum}, \path{relativeHaemers}, \path{relativeCapacity_le_spectralPoint}, \path{spectralPoint_strongPower}, \path{relativeCapacity_eq_classical}, in \path{B0189/Statements/Main.lean}, \path{B0189/Verify.lean}, \path{B0189/Bounds.lean}, \path{B0189/Spectrum/Compactness.lean}, \path{B0189/Spectrum/FiniteCover.lean}, \path{B0189/Spectrum/Domination.lean}, \path{B0189/Spectrum/Comparison.lean}, \path{B0189/Spectrum/RelativeMinimum.lean}, \path{B0189/Spectrum/PowerProduct.lean}, \path{B0189/Spectrum/CapacityMinimum.lean}, \path{B0189/Spectrum/RelativeCapacity.lean}, \path{B0189/Matching/ApproximateRank.lean}, \path{B0189/Haemers/RelativeEquality.lean}
\item[\cref{prop:limits}] \path{FittingRateLimit}, \path{RelativeCapacityFormula}, \path{R0506}, \path{cor_relativeMinima}, \path{quantumSpectrum_subset_classicalSpectrum}, \path{relativeCapacity_power}, \path{fittingRateLimit}, \path{eventually_lt_rate}, \path{rate_limit}, \path{classical_power_padding}, \path{one_le_relativeCapacity}, \path{exists_classicalCode_of_lt}, \path{eventually_pow_lt_div}, \path{conversionRate_le}, \path{code_le_conversionRate}, \path{conversionRate_limit}, \path{auxiliaryValues}, \path{auxiliaryValues_bound}, \path{relativeCapacity_limit}, \path{haemersBound_strongPower_le}, \path{one_le_haemersBound}, in \path{B0189/Statements/Main.lean}, \path{B0189/Verify.lean}, \path{P0068/Relative.lean}, \path{B0189/Spectrum/Order.lean}, \path{B0189/Haemers/Regularization.lean}, \path{B0189/Haemers/FittingRateLimit.lean}, \path{B0189/Haemers/RateLimit.lean}, \path{B0189/Haemers/CodePower.lean}, \path{B0189/Haemers/ConversionRate.lean}, \path{B0189/Haemers/RelativeLimit.lean}, \path{B0189/Haemers/Ordinary.lean}
\end{itemize}
\end{small}